\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{7890d0f63e91930938f377f50528187300080231dd3cb346c02ad2a809572fdf}
\newcommand{\revb}{5c812d40c26de4c81b53eb7fb50cafea65afde06e3b8009fcbd222638d15fe73}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\nset}[1]{[#1]}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\gam}[1]{\gamma_{#1}}
\newcommand{\sd}{\mathbin{\triangle}}
\newcommand{\Cst}{C_{*}}
\newcommand{\Dsc}{\mathcal D}
\newcommand{\tri}[3]{\mathcal C(#1,#2,#3)}
\newcommand{\Prop}[3]{P(#1,#2,#3)}
\newcommand{\Tr}[1]{T_{#1}}
\newcommand{\Sr}[1]{S_{#1}}
\newcommand{\Jr}[1]{J_{#1}}
\newcommand{\Ls}[1]{\mathcal L_{#1}}
\DeclareMathOperator{\Cell}{Cell}
\DeclareMathOperator{\Win}{Win}

\DeclareMathOperator{\diag}{diag}

\newcommand{\lettered}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{main.#1}}

\title{Three-label reduction for Gaussian kernel clustering near the identity and stability of
Gaussian propellers}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Three-label reduction and stability of Gaussian propellers}

\hypersetup{
  pdftitle={Three-label reduction for Gaussian kernel clustering near the identity and stability of Gaussian propellers},
  pdfauthor={Yifeng Li},
  pdfsubject={Let A be a measurable partition of standard Gaussian space R\string^n into k labelled cells, with first moments z\_i, and let F\_B(A) be the sum of B\_ij <z\_i,z\_j>. We prove that, throughout an absolute entrywise neighbourhood of the identity in the positive semidefinite cone, every maximiser in dimension at least two for at least three labels uses exactly three labels. Its value is the maximum of an explicit function of the three squared distances associated with a 3 x 3 principal submatrix. We also determine the value in dimension at least two for every positive semidefinite three-label kernel, including the transition to a two-cell optimum. Uniformly in dimension at least two and at least three labels, for the kernels of such a neighbourhood the deficit controls the loss in selecting a triple of labels, the squared Gaussian disagreement with its restricted maximisers and the 3/2 power of the mass placed outside the triple. All three exponents are optimal. For the identity kernel we prove the corresponding stability estimate for the centred Gaussian noise-stability slope at sufficiently small correlations of either sign. Further results include the sharp three-cell moment stability constant 5 and a pointwise kernel perturbation modulus bounded below by a constant times eps sqrt(min(n, log(1/eps))) and, under a hypercontractive inequality for Gaussian sets, above by such a multiple. The results are formalised in Lean 4.},
  pdfkeywords={Gaussian partitions, kernel clustering, propeller conjecture, noise stability, quantitative stability, Ornstein-Uhlenbeck semigroup, formal verification}
}

\AtBeginBibliography{\raggedright}
\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $A$ be a measurable partition of standard Gaussian space $\R^n$ into $k$ labelled cells, with
first moments $z_i$, and let $F_B(A)=\sum_{i,j}B_{ij}\ip{z_i}{z_j}$. We prove that, throughout an
absolute entrywise neighbourhood of the identity in the positive semidefinite cone, every maximiser
in dimension at least two for at least three labels uses exactly three labels. Its value is the
maximum of an explicit function of the three squared distances associated with a $3\times3$
principal submatrix. We also determine the value in dimension at least two for every positive
semidefinite three-label kernel, including the transition to a two-cell optimum.

Uniformly in dimension at least two and at least three labels, for the kernels of such a
neighbourhood the deficit controls the loss in selecting a triple of labels, the squared Gaussian
disagreement with its restricted maximisers and the $3/2$ power of the mass placed outside the triple. All three exponents are optimal. For the
identity kernel we prove the corresponding stability estimate for the centred Gaussian
noise-stability slope at sufficiently small correlations of either sign. Further results include
the sharp three-cell moment stability constant $5$ and a pointwise kernel perturbation modulus
bounded below by a constant times $\varepsilon\sqrt{\min(n,\log(1/\varepsilon))}$ and, under a
hypercontractive inequality for Gaussian sets, above by such a multiple. The results are formalised
in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}


Let $B$ be a real positive semidefinite $k\times k$ matrix. The Gaussian kernel clustering problem
asks for the supremum $C(n,B)$ of
\[
F_B(A)=\sum_{i,j}B_{ij}\ip{z_i}{z_j},\qquad z_i=\int_{A_i}x\,d\gam n(x),
\]
over partitions $A$ of $\R^n$ into $k$ labelled measurable cells, defined up to null sets and
possibly empty (\cref{sec:defs}). For $k\ge2$ and a symmetric positive semidefinite $k\times k$
matrix $B$, Khot and Naor proved that the supremum is attained \cite[Lemma~2.1, p.~6]{KN} and that $C(n,B)=C(k-1,B)$ for $n\ge k-1$
\cite[Lemma~2.2, p.~8]{KN}; for $k\ge2$ we write $C(B)=C(k-1,B)$. They also state that a
maximiser in $\R^{k-1}$ with the least number $q$ of cells of positive mass consists, up to null
sets and an orthogonal map, of cylinders over the winning cones in $\R^{q-1}$ of the scores
$w_j=\sum_{s\in J}B_{js}z_s$ of its set $J$ of labels of positive mass
\cite[Lemma~2.3, p.~9]{KN}. For $k\ge1$ and every real $k\times k$ matrix $B$, the partition with
$A_0=\R^n$ and all other cells empty has $F_B(A)=0$; so if $F_B\le0$ on all partitions of $\R^n$
into $k$ cells, it maximises $F_B$.
For $B=I$, $n\ge2$ and $k\ge3$ the value is $\Cst=9/(8\pi)$, and
the maximisers are exactly the labelled three-sector propellers of \cref{sec:defs}, up to null sets
(\cref{lem:facts}\,(ii) and (iii)). Heilman, Jagannath and Naor proved
the bound $9/(8\pi)$ for partitions of $\R^3$, with equality for the propeller, and remarked, without
proof, that their arguments give uniqueness of the equality case up to the obvious symmetries
\cite[Theorem~1.1, p.~2, and Remark~1.4, p.~3]{HJN}. Heilman asked
for a notion of closeness of $B$ to the identity under which $C(B)$ can be computed in lower
dimension \cite[\S1.2, p.~4]{HP}. \Cref{thm:A} answers this with an absolute entrywise
neighbourhood, on which every maximiser, not only one of least support, lives on three labels.

For a real $k\times k$ matrix $B$ and labels $i,j$, and for real numbers $s_1,s_2,s_3$ with
$S=s_1+s_2+s_3$, put
\begin{equation}\label{eq:sij}
s_{ij}=B_{ii}+B_{jj}-2B_{ij},
\end{equation}
\begin{equation}\label{eq:tri}
\tri{s_1}{s_2}{s_3}=\frac{\Dsc}{16\pi}\sum_{m=1}^3\frac1{S-2s_m},\qquad
\Dsc=2(s_1s_2+s_2s_3+s_3s_1)-s_1^2-s_2^2-s_3^2,
\end{equation}
where $1/0$ is read as $0$.

\begingroup\lettered{A}
\begin{theorem}\label{thm:A}
There is a real number $\varepsilon_0$ with $0<\varepsilon_0\le1/14$ such that the following hold.
\begin{enumerate}[label=(\arabic*)]
\item Let $k\ge3$, $n\ge2$, and let $B$ be a real $k\times k$ matrix with $B\succeq0$ and
$\abs{B_{ij}-\delta_{ij}}\le\varepsilon_0$ for all $i,j$. Let $M$ be the supremum of
$\tri{s_{ij}}{s_{j\ell}}{s_{\ell i}}$ over the ordered triples $(i,j,\ell)$ of pairwise distinct
labels. For all labels $i,j,\ell$ the value $\tri{s_{ij}}{s_{j\ell}}{s_{\ell i}}$ is unchanged under
every permutation of $(i,j,\ell)$, and it equals $M$ for some pairwise distinct $i,j,\ell$; thus $M$
is a maximum over the $\binom k3$ unordered triples of labels. Moreover $F_B(A)\le M$ for every
partition $A$ of $\R^n$ into $k$ cells, equality holds for some such partition, and for every such
partition $A$ with $F_B(A)=M$, writing $w_m=\sum_qB_{mq}z_q(A)$, there is a set
$J\subseteq\nset k$ with $\abs J=3$ such that $(w_j)_{j\in J}$ is affinely independent,
$A_m=\Cell_m(w,J)$ almost everywhere for every $m\in J$, and $\gam n(A_m)=0$ for every $m\notin J$.
\item In the situation of (1), let $i,j,\ell$ be pairwise distinct labels. Some partition $A$ of
$\R^n$ into $k$ cells with $F_B(A)=M$ has $\gam n(A_m)>0$ exactly for $m\in\{i,j,\ell\}$ if and
only if $\tri{s_{ij}}{s_{j\ell}}{s_{\ell i}}=M$.
\item Let $k\ge3$, $n\ge2$, let $B$ be a real $k\times k$ matrix with $B\succeq0$ and
$\abs{B_{ij}-\delta_{ij}}\le2^{-10}$ for all $i,j$, and let $i,j,\ell$ be pairwise distinct labels.
The supremum of $F_B(A)$ over the partitions $A$ of $\R^n$ into $k$ cells with $A_m=\emptyset$ for
every $m\notin\{i,j,\ell\}$ is attained and equals $\tri{s_{ij}}{s_{j\ell}}{s_{\ell i}}$.
\end{enumerate}
\end{theorem}
\endgroup

For a real $3\times3$ matrix $B$ let
$(s_1,s_2,s_3)=(s_{01},s_{12},s_{20})$ and $S=s_1+s_2+s_3$, and consider the condition
\begin{equation}\label{eq:H}
\begin{gathered}
S-2s_1>0,\qquad S-2s_2>0,\qquad S-2s_3>0,\\
\frac1{S-2s_1}\le\frac1{S-2s_2}+\frac1{S-2s_3},\quad
\frac1{S-2s_2}\le\frac1{S-2s_3}+\frac1{S-2s_1},\quad
\frac1{S-2s_3}\le\frac1{S-2s_1}+\frac1{S-2s_2}.
\end{gathered}
\end{equation}

\begingroup\lettered{B}
\begin{theorem}\label{thm:B}
Let $n\ge2$ and let $B$ be a real $3\times3$ matrix with $B\succeq0$. Put
$\kappa_0=(s_1+s_3-s_2)/2$, $\kappa_1=(s_1+s_2-s_3)/2$, $\kappa_2=(s_2+s_3-s_1)/2$ and
$\tau=\kappa_0\kappa_1+\kappa_1\kappa_2+\kappa_2\kappa_0$.
\begin{enumerate}[label=(\arabic*)]
\item If $12/7\le s_m\le16/7$ for $m=1,2,3$, then $B$ satisfies \eqref{eq:H}.
\item Every partition $A$ of $\R^n$ into three cells satisfies
$F_B(A)=\kappa_0\abs{z_0}^2+\kappa_1\abs{z_1}^2+\kappa_2\abs{z_2}^2$. If $B$ satisfies
\eqref{eq:H}, then $F_B(A)\le\tri{s_1}{s_2}{s_3}$ and $F_B(A)\le\tau^2/(8\pi\kappa_0\kappa_1\kappa_2)$
for every partition $A$ of $\R^n$ into three cells, and each of the two bounds is attained by some
such partition. Let $s_{\max}=\max(s_1,s_2,s_3)$ and, for a unit vector $e$ and labels $i\ne j$, let
$E^{e,i,j}$ be the partition with $E^{e,i,j}_i=\{x:\ip ex\ge0\}$, $E^{e,i,j}_j=\{x:\ip ex<0\}$ and
the third cell empty. If $B$ does not satisfy \eqref{eq:H}, then $F_B(A)\le s_{\max}/(2\pi)$ for
every partition $A$ of $\R^n$ into three cells, and
$F_B(E^{e,i,j})=s_{\max}/(2\pi)$ for some unit vector $e$ and labels $i\ne j$.
\end{enumerate}
\end{theorem}
\endgroup

Khot and Naor remark that the case of a general diagonal $3\times3$ matrix $B$ can be solved
explicitly and omit the formula, which they call complicated, and compute the value for
$B=\diag(1,1,c)$, $c>0$: $1/\pi$ for $c\le1/2$ and $(2c+1)^2/(8\pi c)$ for $c\ge1/2$
\cite[\S6, p.~27, after (41), and (43)--(45), pp.~27--28]{KN}. \Cref{thm:B} gives the value for
every positive semidefinite $3\times3$ matrix $B$ in symmetric form, with the criterion
\eqref{eq:H} for the passage to a two-cell optimum.

For $\rho\in\R$ let $\Tr\rho$ be the Ornstein--Uhlenbeck operator and
$\Sr\rho(A)=\sum_i\int\ind{A_i}\Tr\rho\ind{A_i}\,d\gam n$. For every partition $A$ and $\abs\rho\le1$,
$\abs{\Sr\rho(A)-\sum_i\gam n(A_i)^2-\rho F(A)}\le\rho^2$ (\cref{lem:firstchaos}), so near $\rho=0$
the relevant quantity is the centred slope $\Jr\rho(A)$, with $\Jr0=F$. Below $D(A)$
is the distance from $A$ to the labelled propellers and $\alpha(A)$ the mass outside the three
largest cells, all as in \cref{sec:defs}.

\begingroup\lettered{C}
\begin{theorem}\label{thm:C}
There are real numbers $c>0$ and $\rho_0>0$ such that for all $n\ge2$, $k\ge3$, every partition
$A$ of $\R^n$ into $k$ cells, every $\rho$ with $\abs\rho\le\rho_0$, every orthonormal pair $(u,v)$
in $\R^n$ and every injection $\sigma\colon\nset3\to\nset k$, with $P=\Prop uv\sigma$,
\[
c\bigl(D(A)^2+\alpha(A)^{3/2}\bigr)\le\Jr\rho(P)-\Jr\rho(A).
\]
\end{theorem}
\endgroup

Let $n\ge2$. Every real $c$ with $c(D(A)^2+\alpha(A)^{3/2})\le\Cst-F(A)$ for all $k\ge3$ and all
partitions $A$ of $\R^n$ into $k$ cells satisfies $c\le9/(16\pi)$, as $k$ cells of mass $1/k$
that are symmetric under $x\mapsto-x$, which have $F(A)=0$, show.

On each triple the maximisers of \cref{thm:A} have an explicit shape. Some real number
$\varepsilon_2$ with $0<\varepsilon_2\le1/14$ has the following property. Let $k\ge3$, $n\ge2$, $B\succeq0$ with $\abs{B_{ij}-\delta_{ij}}\le\varepsilon_2$
for all $i,j$, and let $A$ be a partition of $\R^n$ into $k$ cells with $F_B(A')\le F_B(A)$ for every
partition $A'$ of $\R^n$ into $k$ cells. Let $i,j,\ell$ be pairwise distinct labels with
$\gam n(A_m)=0$ for every other label $m$, let $\lambda_{01},\lambda_{12},\lambda_{20}$ be the numbers
of \cref{lem:perimeter} for the $3\times3$ matrix $(B_{\iota(p)\iota(q)})_{p,q}$, $\iota=(i,j,\ell)$,
and put $a=\phi(0)/2$ and $w_m=\sum_qB_{mq}z_q(A)$. Then $\abs{w_i-w_j}=a/\lambda_{01}$,
$\abs{w_j-w_\ell}=a/\lambda_{12}$, $\abs{w_\ell-w_i}=a/\lambda_{20}$, and
$A_m=\Cell_m(w,\{i,j,\ell\})$ almost everywhere for $m\in\{i,j,\ell\}$. Conversely, for all
$y_0,y_1,y_2\in\R^n$ with $\abs{y_0-y_1}=a/\lambda_{01}$, $\abs{y_1-y_2}=a/\lambda_{12}$ and
$\abs{y_2-y_0}=a/\lambda_{20}$, the family with the cell $\Cell_p(y,\nset3)$ at the label $\iota(p)$
for $p\in\nset3$ and empty cells elsewhere is a partition that maximises $F_B$. This follows from
\cref{thm:A}\,(1) and the gap identity in the proof of \cref{thm:B}\,(2).

Our fourth theorem bounds the
deficit of every partition from below through a triple of labels. Fix $n$ and a real
$k\times k$ matrix $B$, and write $M(B)=C(n,B)$ for the supremum of $F_B$ over partitions of $\R^n$ into $k$ cells. A partition $A$ is \emph{on} $J\subseteq\nset k$ if
$A_m=\emptyset$ for every $m\in\nset k\setminus J$. Put
\[
C_J(B)=\sup\{F_B(A):A\text{ a partition of }\R^n\text{ on }J\},\qquad g_J=M(B)-C_J(B),
\]
and, for a family $A=(A_i)_{i\in\nset k}$ of subsets of $\R^n$,
\[
D_{B,J}(A)=\inf\Bigl\{\sum_{i\in\nset k}\gam n(A_i\setminus P_i):P\text{ a partition of }\R^n
\text{ on }J\text{ with }F_B(P)=C_J(B)\Bigr\},\qquad \mu_J(A)=\sum_{m\in\nset k\setminus J}\gam n(A_m),
\]
with the conventions of \cref{sec:defs} for suprema and infima.

\begingroup\lettered{D}
\begin{theorem}\label{thm:uniform}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item There are real numbers $\varepsilon>0$ and $c>0$ such that for all $k\ge3$, $n\ge2$, every real
$k\times k$ matrix $B\succeq0$ with $\abs{B_{ij}-\delta_{ij}}\le\varepsilon$ for all $i,j$ and every
partition $A$ of $\R^n$ into $k$ cells there is a set $J\subseteq\nset k$ with $\abs J=3$ such that
$F_B(P)=C_J(B)$ for some partition $P$ of $\R^n$ on $J$ and
\[
c\bigl(g_J+D_{B,J}(A)^2+\mu_J(A)^{3/2}\bigr)\le M(B)-F_B(A).
\]
\item Let $c_4>0$ be a real number with $c_4D(A)^2\le\Cst-F(A)$ for all $d\ge2$, $k\ge3$ and every
partition $A$ of $\R^d$ into $k$ cells. Then for all $k\ge3$, $n\ge2$, every real $k\times k$ matrix
$B\succeq0$ with $\abs{B_{ij}-\delta_{ij}}\le\min(2^{-10},c_4^2/2^{144})$ for all $i,j$ and every
partition $A$ of $\R^n$ into $k$ cells, every set $J\subseteq\nset k$ with $\abs J=3$ carries a
partition $P$ of $\R^n$ on $J$ with $F_B(P)=C_J(B)$, and some $J_0\subseteq\nset k$ with
$\abs{J_0}=3$ minimises $g_J+D_{B,J}(A)^2+\mu_J(A)^{3/2}$ over all $J\subseteq\nset k$ with
$\abs J=3$ and satisfies
\[
\min(2^{-15},c_4/2^{71})\bigl(g_{J_0}+D_{B,J_0}(A)^2+\mu_{J_0}(A)^{3/2}\bigr)\le M(B)-F_B(A).
\]
\item Let $n\ge2$, let $B$ be a real $k\times k$ matrix with $B\succeq0$ and
$\abs{B_{ij}-\delta_{ij}}\le2^{-10}$ for all $i,j$, let $\sigma\colon\nset3\to\nset k$ be an
injection and $J=\sigma(\nset3)$. Every partition $A$ of $\R^n$ on $J$ satisfies
$2^{-14}D_{B,J}(A)^2\le C_J(B)-F_B(A)$. In particular, for $k=3$ every partition $A$ of $\R^n$ into
three cells satisfies $2^{-14}D_{B,\nset3}(A)^2\le C_{\nset3}(B)-F_B(A)$.
\item Let $a_1,a_2,a_3>0$ be real numbers with $a_1<1$ or $a_2<2$ or $a_3<3/2$. There are no real
numbers $\varepsilon>0$ and $c>0$ such that for all $k\ge4$, $n\ge2$, every real $k\times k$ matrix
$B\succeq0$ with $\abs{B_{ij}-\delta_{ij}}\le\varepsilon$ for all $i,j$ and every partition $A$ of
$\R^n$ into $k$ cells some $J\subseteq\nset k$ with $\abs J=3$ satisfies
$c\bigl(g_J^{a_1}+D_{B,J}(A)^{a_2}+\mu_J(A)^{a_3}\bigr)\le M(B)-F_B(A)$.
\end{enumerate}
\end{theorem}
\endgroup

In (ii) the radius and the constant are explicit in terms of any number $c_4$ with the stated
property; the proof of (i) takes for $c_4$ the constant $c$ of \cref{thm:C}.
Part (iii) gives numerical constants for a fixed triple. The witnesses for (iv) already occur in
dimension two with four labels; those for $a_2$ and $a_3$ have $B=I$, and the last paragraph of the
proof of (iv) shows with them that in \cref{thm:C} neither the power $2$ of $D(A)$ nor the power
$3/2$ of $\alpha(A)$ can be lowered, already at $\rho=0$. Each real $c_4$ with the property in (ii) has
$c_4\le\Cst$, and for every $n\ge2$ every real $c$ with $c\,D_{I,\nset3}(A)^2\le\Cst-F(A)$ for all
partitions $A$ of $\R^n$ into three cells satisfies $c\le\Cst$: two complementary half-spaces and an
empty third cell have $F=1/\pi$ and distance at least $1/3$ from every propeller.

For $n\ge1$ and $0<\varepsilon\le1/8$ the worst pointwise error $\abs{F_B(A)-F(A)}$ over positive semidefinite
$B$ with $\abs{B_{ij}-\delta_{ij}}\le\varepsilon$ for all $i,j$ and partitions $A$ of $\R^n$ is
bounded below by a constant times $\varepsilon\sqrt{\min(n,\log(1/\varepsilon))}$ and, under a
hypercontractive inequality for Gaussian sets, above by such a multiple (\cref{lem:comparison},
\cref{cor:modulus}), whereas near the identity the optimal value changes by at most
$2\Cst\varepsilon$, with sharp coefficient (\cref{cor:value}). We also establish the factor $5$ for
the alignment of three moments with a propeller (\cref{lem:prescribed}, \cref{lem:nullframe}); it
is sharp, since for two complementary half-spaces and an empty third cell the reverse inequality
holds in every frame.

\paragraph{Relation to earlier work.} For the centred slope at $\rho=0$, Kang proved
$\Cst-F(A)\ge c_PD(A)^2$ for $n\ge2$, $k\ge3$ assuming the propeller inequality and its equality
case in all finite dimensions and label numbers \cite[Assumption~1.1 and Theorem~1.2, p.~1]{KZero},
and under the same assumption he showed by three sectors that the exponent $2$ of the distance
cannot be lowered \cite[(5.4), p.~7]{KZero}; in his proof he bounds, for $F(A)>0$, the mean loss of assigning the
labels of $A$ to a closest score array by $(\Cst^{-1/2}+(2c_V)^{-1})(\Cst-F(A))$, with a constant
$c_V$ of his proof \cite[(5.1), p.~6]{KZero}. For three cells and $n\ge2$, Heilman bounded an
$L^2$ distance of the indicators to propellers by $6\varepsilon^{1/8}$ when $F(A)$ is within
$\varepsilon<1/100$ of its supremum \cite[Definition~2.3, p.~9, and Lemma~2.8, p.~10]{HE}. At positive correlation Kang proved that
there is an absolute $\rho_0>0$ such that $\Jr\rho(A)\le\Jr\rho(P)$, with equality exactly on the
labelled propeller orbit up to null sets, for all $n\ge2$, $k\ge3$ and $0<\rho\le\rho_0$
\cite[\texttt{FROZEN.md}, lines~15--23, and \texttt{proof.md}, \S1]{KPos}; in his proof the
inequality (26) is derived for partitions assumed at the outset to have noise stability at least
that of the propeller \cite[\texttt{proof.md}, \S5, (20)--(26)]{KPos}. \Cref{thm:C} gives a
deficit inequality for every partition, at both signs of $\rho$, for arbitrary cell masses and
any number of unused labels.

For raw noise stability, Heilman proved that for three labels, $n\ge2$ and $0<\rho<\rho_0(n)$ the
regular simplicial conical partition uniquely maximises, up to rotation, a derivative functional
$\psi_\rho$ of noise stability over simplex-valued functions \cite[Theorem~7.1, p.~31]{HE}, and
Heilman and Tarter proved that for fixed $\rho\in(0,1)$ maximisers of the noise stability problem
with $m$ positive prescribed volumes in $\R^{n+1}$, $2\le m\le n+2$, are cylinders over sets in
$\R^{m-1}$ \cite[Theorem~1.9, p.~7]{HTar}. Heilman proved $\Sr\rho(A)\le\Sr\rho(P)$ for balanced
$A$ and $0<\rho\le0.1082$ and the reverse inequality for all $A$ and $-0.0234\le\rho<0$
\cite[Theorem~1.5 and pp.~5--6]{HTenth}, and the inequalities at $-1/2\le\rho<0$ for all partitions and at $0<\rho\le2/5$ for balanced partitions
\cite[Theorems~7.1 and~A.1, pp.~21 and~38]{HThree}, with uniqueness at negative correlation
\cite[Remark~10.1, p.~38]{HThree}, and suggested stronger stability estimates
\cite[\S1.4, p.~8]{HThree}. The closest quantitative results compare raw stabilities with the
regular simplex partition $T$ on all $k$ labels, at the full distance $d_1$ (the infimum of
$\sum_i\gam n(A_i\sd T'_i)$ over copies $T'$ of $T$); write $p_i=\gam n(A_i)$. For fixed
$k$ and $n\ge k-1$, van Rijn proved $\Sr\rho(T)-\Sr\rho(A)\ge c_k\rho\,d_1^2$ for balanced $A$ and
small $\rho>0$ \cite[Theorem~1.1, p.~1]{VR}; for fixed $k\ge3$ and $n\ge k-1$, Kravatskiy proved
$\Sr{-r}(A)-\Sr{-r}(T)\ge\frac12\sum_i(p_i-1/k)^2+c_kr\,d_1^2$ for small $r>0$
\cite[Theorem~1, p.~1]{Kr}; and for three labels Heilman proved a bound of van Rijn's form for
balanced fractional partitions and one of Kravatskiy's form, with one constant in front of the
mass term $\sum_i(p_i-1/3)^2$ and of the distance term, for the joint stability $\ip f{\Tr{-r}g}$
of two fractional partitions with equal masses label by label, which for $g=f$ applies with
arbitrary masses \cite[Theorems~8.6 and~8.7, pp.~248--249]{HK}. A labelled propeller $P$ has
$\sum_i\gam n(P_i)^2=1/3$, while the regular simplex partitions of van Rijn and Kravatskiy have all
$k$ masses equal to $1/k$ \cite[pp.~1 and~6]{VR}, \cite[p.~1 and Lemma~3, p.~3]{Kr}.
For three labels the raw inequalities of \cref{cor:raw} have mass terms $-\sum_i(p_i-1/3)^2$ at
positive correlation and $+\sum_i(p_i-1/3)^2$ at negative correlation, with constants in the
distance term independent of the dimension.

The computation of $M$ as a maximum over the $\binom k3$ unordered triples (\cref{thm:A}\,(1))
concerns a fixed $B$ and is separate from the question of Khot and Naor on rounding for variable
inputs \cite[Question~1, pp.~5--6]{KN}.

\paragraph{Outline of the proofs.} \Cref{sec:defs} collects standard facts and proves
attainment for every $B\succeq0$ (\cref{prop:attain}); \cref{sec:triple} proves \cref{thm:B}; \cref{sec:compare} proves
\cref{lem:firstchaos} and \cref{lem:comparison}; \cref{sec:compact} reduces near-maximal sequences to finite configurations
(\cref{prop:concentration}); \cref{sec:align} proves \cref{lem:prescribed} and \cref{lem:nullframe}.
\Cref{sec:uniform} proves \cref{thm:uniform}\,(ii) to (iv) by the fixed-triple estimate and a
quantitative reassignment of the cells outside a triple (\cref{lem:reassign}). \Cref{sec:loss}
bounds the pointwise loss at both signs of $\rho$ by reflection, and \cref{sec:finish} truncates to
three labels, proves \cref{thm:C} and \cref{cor:raw}, deduces \cref{thm:uniform}\,(i) and
\cref{thm:A} from its case $\rho=0$, and proves \cref{cor:value}.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib, in
the batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0172}{\texttt{B0172}} at
commit \texttt{\StrLeft{\rev}{8}} and
\href{https://github.com/clareLab/math/tree/\revb/batches/B0210}{\texttt{B0210}} at commit
\texttt{\StrLeft{\revb}{8}} of \cite{clarelab2026math}, published by the author, and in two Lake
projects of \cite{li2026math}. Building on \texttt{B0172}, whose results are \texttt{R0433}, \texttt{R0432}
and \texttt{R0434}, the project
\href{https://github.com/yifen9/math/tree/main/papers/P0059/lean}{\texttt{papers/P0059/lean}} proves
\cref{thm:A}\,(1) and (2), \cref{thm:B}, \cref{thm:C}, \cref{lem:firstchaos} and the statements
derived from them; building on \texttt{B0210}, whose results are \texttt{R0571}, \texttt{R0572} and
\texttt{R0573}, the project
\href{https://github.com/yifen9/math/tree/main/papers/P0059/lean-uniform}{\texttt{papers/P0059/lean-uniform}},
which requires only \texttt{B0210}, proves \cref{thm:uniform}, \cref{lem:prescribed},
\cref{lem:nullframe}, \cref{lem:comparison}, \cref{thm:A}\,(3) and the statements derived from
them, among them the steps of the proof of \cref{thm:A} through \cref{thm:uniform}
(\cref{app:lean}).

\section{Gaussian partitions, duality and the propeller input}\label{sec:defs}


Dimensions and numbers of labels are natural numbers, $\nset k=\{0,\dots,k-1\}$, and $\R^n$ is the
space of maps $\nset n\to\R$ with its Euclidean inner product and the standard Gaussian measure
$\gam n$. For any $E\subseteq\R^n$, $\gam n(E)$ is the real value of the outer measure
of $E$ under $\gam n$, and $\int_E$ integrates against the restriction of $\gam n$ to $E$. Matrices
are real, and $B\succeq0$ means that $B$ is symmetric and positive semidefinite.
Integrals are Bochner integrals, so a function that is not integrable has integral $0$.
Infima and suprema are taken in $\R$, with value $0$ on the empty set, and $\sqrt t=0$ for $t<0$.

A family $A=(A_i)_{i\in\nset k}$ of subsets of $\R^n$ is a
\emph{partition} if every $A_i$ is measurable and $\gam n$-almost every $x$ lies in exactly one
$A_i$; cells may be empty. For $E\subseteq\R^n$ let $z(E)=\int_Ex\,d\gam n(x)$. Its masses are
$p_i=\gam n(A_i)$ and its moments $z_i=z_i(A)=z(A_i)$. We write $Z_A=(z_i)_i$, with
$\nrm{Y}^2=\sum_i\abs{Y_i}^2$ for $Y\in(\R^n)^k$. For a $k\times k$ matrix $B$,
$F_B(A)=\sum_{i,j}B_{ij}\ip{z_i}{z_j}$ and $F(A)=F_I(A)=\nrm{Z_A}^2$. For $w\colon\nset k\to\R^n$, a
finite set $J\subseteq\nset k$ and $m\in\nset k$ the \emph{score cell} is the closed set
$\Cell_m(w,J)=\{x:\ip{w_j}x\le\ip{w_m}x\text{ for all }j\in J\}$. For $k\ge1$ put
$W(w)=\int\max_{i\in\nset k}\ip{w_i}x\,d\gam n(x)$, and let the \emph{first-winner cell}
$\Win_i(w)$ be the set of $x$ with $\ip{w_j}x\le\ip{w_i}x$ for all $j$ and $\ip{w_j}x<\ip{w_i}x$
for all $j<i$.

For $u,v\in\R^n$ and $j\in\N$ put
$e_j=\cos(2\pi j/3)\,u+\sin(2\pi j/3)\,v$. For an injection $\sigma\colon\nset3\to\nset k$ let
$w^\sigma_{\sigma(j)}=e_j$ for $j\in\nset3$ and $w^\sigma_\ell=0$ for $\ell\notin\sigma(\nset3)$. The
\emph{propeller} $P=\Prop uv\sigma$ has cells $P_m=\Cell_m(w^\sigma,\sigma(\nset3))$ for
$m\in\sigma(\nset3)$ and $P_m=\emptyset$ otherwise; it is \emph{labelled} if $(u,v)$ is an
orthonormal pair. For a family $A$ of subsets of $\R^n$,
\[
D(A)=\inf_{(u,v)}\ \inf_{\sigma}\ \sum_{i\in\nset k}\gam n\bigl(A_i\setminus\Prop uv\sigma_i\bigr),
\qquad
\alpha(A)=\inf_{J\subseteq\nset k,\ \abs J=3}\ \sum_{i\notin J}\gam n(A_i),
\]
the first infimum over ordered orthonormal pairs and the second over injections
$\nset3\to\nset k$. For $\rho\in\R$ and $f\colon\R^n\to\R$ let
$\Tr\rho f(x)=\int f\bigl(\rho x+\sqrt{1-\rho^2}\,y\bigr)\,d\gam n(y)$, put
$\Sr\rho(A)=\sum_i\int\ind{A_i}\,\Tr\rho\ind{A_i}\,d\gam n$, and let
$\Jr\rho(A)=\rho^{-1}\bigl(\Sr\rho(A)-\sum_i\gam n(A_i)^2\bigr)$ for $\rho\ne0$ and $\Jr0(A)=F(A)$.

Let $\Cst=9/(8\pi)$, and let $\phi$ be the standard normal density.

\begin{lemma}\label{lem:facts}
Let $A$ be a partition of $\R^n$ with $k$ cells.
\begin{enumerate}[label=(\roman*)]
\item $\sum_ip_i=1$ and $\sum_iz_i=0$; for $S\subseteq\nset k$,
$\sum_{\ell\in S}p_\ell=\gam n\bigl(\bigcup_{\ell\in S}A_\ell\bigr)$ and
$\sum_{\ell\in S}z_\ell=z\bigl(\bigcup_{\ell\in S}A_\ell\bigr)$. If $k\ge1$ and
$w\colon\nset k\to\R^n$, then $\sum_i\ip{w_i}{z_i}\le W(w)$; $\Win(w)$ is a partition for which
equality holds; if equality holds for $A$, then for every $i$ almost every point of $A_i$ lies in
$\Cell_i(w,\nset k)$; and if $w$ is injective, then $\Cell(w,\nset k)$ is a partition for which
equality holds.
\item Let $(u,v)$ be orthonormal and $\sigma\colon\nset3\to\nset k$ an injection. Then
$P=\Prop uv\sigma$ is a partition with $F(P)=\Cst$, $\gam n(P_{\sigma(j)})=1/3$ and
$z_{\sigma(j)}(P)=(\sqrt3\,\phi(0)/2)\,e_j$ for $j\in\nset3$, and
$\Jr\rho(P)=\Jr\rho(\Prop{u'}{v'}{\sigma'})$ for every $\rho\in\R$, every orthonormal pair
$(u',v')$ and every injection $\sigma'$.
\item $F(A)\le\Cst$, and if $F(A)=\Cst$, then $n\ge2$ and there are an orthonormal pair $(u,v)$ and
an injection $\sigma\colon\nset3\to\nset k$ with $A_i=\Prop uv\sigma_i$ almost everywhere for every
$i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Integrate $\sum_{\ell\in S}\ind{A_\ell}=\ind{\bigcup_{\ell\in S}A_\ell}$, which holds almost
everywhere, against $1$ and $x$, and $\ip{w_i}x\le\max_j\ip{w_j}x$ over each $A_i$; the equality
cases follow, as the difference is nonnegative and ties lie on the null hyperplanes $\{x:\ip{w_i-w_j}x=0\}$.

(ii) $P$ is $\Cell(e,\nset3)$ relabelled by $\sigma$ with empty cells added, a partition by (i) as
the $e_j$ are distinct; the reflections exchanging two $e_j$ permute its cells and preserve $\gam n$,
so each has mass $1/3$. With $c=\sqrt3\,\phi(0)/2$, so that $\Cst=3c^2$, (i) and
\cref{lem:perimeter}\,(i) give $\sum_j\ip{e_j}{z_{\sigma(j)}}=W(e)=3c$, so by (iii)
$\sum_j\abs{z_{\sigma(j)}-c\,e_j}^2=F(P)-\Cst\le0$, whence $z_{\sigma(j)}=c\,e_j$ and $F(P)=\Cst$.
Finally $P$ is the preimage of one planar propeller, relabelled by $\sigma$, under
$x\mapsto(\ip ux,\ip vx)$, which carries $\gam n$ to $\gam2$.

(iii) is \cite[Theorem~1.1, p.~1]{OAI}, with \cite[Theorem~1.1 and Remark~1.2, p.~1]{HP} for the case of
equality; for $n=0$ all moments vanish.
\end{proof}

\begin{proposition}\label{prop:attain}
Let $k,n\ge1$ and let $B$ be a real $k\times k$ matrix with $B\succeq0$. There is a partition $A$ of
$\R^n$ into $k$ cells with $F_B(A')\le F_B(A)$ for every partition $A'$ of $\R^n$ into $k$ cells.
\end{proposition}

\begin{proof}
With the positive semidefinite square root $X$ of $B$ and $U_c(A)=\sum_\ell X_{c\ell}z_\ell(A)$,
$F_B(A)=\nrm{U(A)}^2$, and \cref{lem:facts}\,(i) gives $\sum_c\ip{y_c}{U_c(A)}\le W(L(y))$ for
$y\in(\R^n)^k$ and $L(y)_\ell=\sum_cX_{c\ell}y_c$, with equality for $A=\Win(L(y))$. The continuous
function $y\mapsto W(L(y))\ge\int\ip{L(y)_0}x\,d\gam n=0$ attains its maximum on the unit sphere of
$(\R^n)^k$, nonempty as $k,n\ge1$, at some $y^*$. For every partition $A'$, the choice
$y=U(A')/\nrm{U(A')}$ if $U(A')\ne0$ and the Cauchy--Schwarz inequality for $A^*=\Win(L(y^*))$ give
$\nrm{U(A')}\le W(L(y^*))\le\nrm{U(A^*)}$, hence $F_B(A')\le F_B(A^*)$.
\end{proof}

\section{The three-label value and the exact deficit identity}\label{sec:triple}


Throughout this section $a=\phi(0)/2$, so that
$a^2=1/(8\pi)$. For a real $3\times3$ matrix $B$ we write
$(s_1,s_2,s_3)=(s_{01},s_{12},s_{20})$ as in \eqref{eq:sij}, $S$ and $\Dsc$ as in \eqref{eq:tri}, $h_m=S-2s_m$, and sums over $ij$ run over
$01,12,20$. For families
$x,y\colon\nset3\to V$ in a real inner product space $V$ put
$[x,y]_B=\sum_{i,j}B_{ij}\ip{x_i}{y_j}$, so that $F_B(A)=[Z_A,Z_A]_B$. If $B$ is symmetric,
$z\colon\nset3\to V$ and $y_i=\sum_jB_{ij}z_j$ for every $i$, then expanding $y_i$ gives
$\sum_i\ip{y_i}{z_i}=[z,z]_B$.

\begin{lemma}\label{lem:perimeter}
\begin{enumerate}[label=(\roman*)]
\item For every $n$ and $w\colon\nset3\to\R^n$,
$W(w)=a\bigl(\abs{w_0-w_1}+\abs{w_1-w_2}+\abs{w_2-w_0}\bigr)$.
\item Let $V$ be a real inner product space and $B$ a real $3\times3$ matrix with
$B_{ij}=B_{ji}$ for all $i,j$ and $\Dsc\ne0$. Put $\lambda_{01}=\lambda_{10}=2h_1/\Dsc$,
$\lambda_{12}=\lambda_{21}=2h_2/\Dsc$, $\lambda_{20}=\lambda_{02}=2h_3/\Dsc$ and, for
$w\colon\nset3\to V$, $(Lw)_i=\sum_{j\ne i}\lambda_{ij}(w_i-w_j)$. Then for all
$w\colon\nset3\to V$
\[
[Lw,Lw]_B=\lambda_{01}\abs{w_0-w_1}^2+\lambda_{12}\abs{w_1-w_2}^2+\lambda_{20}\abs{w_2-w_0}^2,
\]
and for all $z\colon\nset3\to V$ with $z_0+z_1+z_2=0$, with $y_i=\sum_jB_{ij}z_j$,
\[
\textstyle\sum_i\ip{w_i}{z_i}=[Lw,z]_B,\qquad
\lambda_{01}\abs{y_0-y_1}^2+\lambda_{12}\abs{y_1-y_2}^2+\lambda_{20}\abs{y_2-y_0}^2=[z,z]_B.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For reals, the largest minus the smallest of three numbers is half the sum of their pairwise
distances, so $\max_i\ip{w_i}x+\max_i\ip{w_i}{-x}=\frac12\sum\abs{\ip{w_i-w_j}x}$, the sum over the
three edges. Since $\int\max(\ip vx,0)\,d\gam n=\phi(0)\abs v$, we have
$\int\abs{\ip vx}\,d\gam n=2\phi(0)\abs v$; as $x$ and $-x$ have the same law, integrating gives
$2W(w)=\phi(0)\sum\abs{w_i-w_j}$.

(ii) By symmetry, $[x,z]_B=\sum_j\ip{(Bx)_j}{z_j}$ with $(Bx)_j=\sum_\ell B_{j\ell}x_\ell$. If
$x_0+x_1+x_2=0$, substituting $x_2=-x_0-x_1$ and using $s_{ij}=B_{ii}+B_{jj}-2B_{ij}$ gives
\[
(Bx)_0-(Bx)_2=s_3x_0+\tfrac{h_1}2x_1,\qquad (Bx)_1-(Bx)_2=\tfrac{h_1}2x_0+s_2x_1 ,
\]
that is, $M(x_0,x_1)$ for $M=\bigl(\begin{smallmatrix}s_3&h_1/2\\h_1/2&s_2\end{smallmatrix}\bigr)$,
and then $[x,z]_B=\ip{(Bx)_0-(Bx)_2}{z_0}+\ip{(Bx)_1-(Bx)_2}{z_1}$ when also $z_0+z_1+z_2=0$.
Write $d=(w_0-w_2,w_1-w_2)$. Directly from the definition, $Lw$ sums to zero and
$((Lw)_0,(Lw)_1)=Nd$ with
$N=\bigl(\begin{smallmatrix}\lambda_{01}+\lambda_{20}&-\lambda_{01}\\-\lambda_{01}&\lambda_{01}+\lambda_{12}\end{smallmatrix}\bigr)$,
and the edge sum of $w$ equals $\ip d{Nd}$, where $\ip{(p,q)}{(p',q')}=\ip p{p'}+\ip q{q'}$. Since
$\det M=s_2s_3-h_1^2/4=\Dsc/4$, $h_1+h_3=2s_2$ and $h_1+h_2=2s_3$, we get $N=M^{-1}$. Hence, for
$z$ summing to zero, $[Lw,z]_B=\ip{MNd}{(z_0,z_1)}=\ip{w_0-w_2}{z_0}+\ip{w_1-w_2}{z_1}
=\sum_i\ip{w_i}{z_i}$. Applying this to $z=Lw$ gives
$[Lw,Lw]_B=\sum_i\ip{w_i}{(Lw)_i}=\ip d{Nd}$, the first display. Finally, for $y=Bz$ the pair
$(y_0-y_2,y_1-y_2)$ is $M(z_0,z_1)$, so the edge sum of $y$ is
$\ip{M(z_0,z_1)}{NM(z_0,z_1)}=\ip{(z_0,z_1)}{M(z_0,z_1)}=[z,z]_B$.
\end{proof}

For $B=I$, Khot and Naor computed the values $1/\pi$ for two cells and $9/(8\pi)$ for three cells
\cite[Corollary~3.4, p.~18]{KNApprox}.

\begin{proof}[Proof of \cref{thm:B}]
(1) If $c_1,c_2,c_3>0$, $c_2+c_3=2s$ and $s\le2c_1$, then $c_2c_3\le s^2\le2sc_1=c_1(c_2+c_3)$,
that is, $1/c_1\le1/c_2+1/c_3$. On the cube, $h_1=s_2+s_3-s_1\ge8/7>0$, and likewise
$h_2,h_3\ge8/7$; moreover $h_2+h_3=2s_1$ and $s_1\le16/7\le2h_1$, so the first reciprocal
inequality follows, and the other two likewise.

(2) Let $A$ be a partition of $\R^n$ into three cells, $z=Z_A$ and $y_i=\sum_\ell B_{i\ell}z_\ell$,
so that $z_0+z_1+z_2=0$ by \cref{lem:facts}\,(i). As $s_1=\kappa_0+\kappa_1$,
$s_2=\kappa_1+\kappa_2$ and $s_3=\kappa_2+\kappa_0$, substituting $z_2=-z_0-z_1$ in $F_B(A)$ and
using the symmetry of $B$ gives $F_B(A)=\kappa_0\abs{z_0}^2+\kappa_1\abs{z_1}^2+\kappa_2\abs{z_2}^2$.

Assume \eqref{eq:H}. Since $h_j+h_\ell=2s_m$ for $\{j,\ell,m\}=\{1,2,3\}$, every $s_m>0$, and
$\Dsc=s_1h_1+s_2h_2+s_3h_3>0$. So \cref{lem:perimeter}\,(ii) applies, every $\lambda_{ij}$ is
positive, $1/\lambda_{01}=(\Dsc/2)/h_1$ and cyclically, so that the reciprocal inequalities say
that the three lengths $1/\lambda_{ij}$ satisfy the triangle inequalities, and, with
$\Lambda=1/\lambda_{01}+1/\lambda_{12}+1/\lambda_{20}$, $a^2\Lambda=\tri{s_1}{s_2}{s_3}$ by
\eqref{eq:tri}. Moreover $(h_1,h_2,h_3)=(2\kappa_2,2\kappa_0,2\kappa_1)$, so every $\kappa_m>0$,
$\Dsc=4\tau$ and $\sum_m1/h_m=\tau/(2\kappa_0\kappa_1\kappa_2)$, whence
$\tri{s_1}{s_2}{s_3}=\tau^2/(8\pi\kappa_0\kappa_1\kappa_2)$.

Upper bound. Let $r_{ij}=\abs{y_i-y_j}$. By the identity before \cref{lem:perimeter},
\cref{lem:facts}\,(i) and \cref{lem:perimeter}\,(i),
$F_B(A)=\sum_i\ip{y_i}{z_i}\le W(y)=a(r_{01}+r_{12}+r_{20})$, while
$\sum_{ij}\lambda_{ij}r_{ij}^2=F_B(A)$ by \cref{lem:perimeter}\,(ii). Expanding
$\lambda(r-a/\lambda)^2=\lambda r^2-2ar+a^2/\lambda$ and summing over the edges gives
\[
\tri{s_1}{s_2}{s_3}-F_B(A)=\sum_{ij}\lambda_{ij}\Bigl(r_{ij}-\frac a{\lambda_{ij}}\Bigr)^2
+2\bigl(W(y)-F_B(A)\bigr),
\]
and both terms on the right are nonnegative, so $F_B(A)\le\tri{s_1}{s_2}{s_3}$. Consequently,
under \eqref{eq:H}, a partition $A$ into three cells attains the value if and only if its scores
form a triangle with sides $r_{ij}=a/\lambda_{ij}$ and its cells are almost everywhere the winning
cones of its scores, $A_m=\Cell_m(y,\nset3)$: if both terms vanish, the $y_i$ are distinct and
$\sum_i\ip{y_i}{z_i}=W(y)$, so by \cref{lem:facts}\,(i) almost every point of $A_m$ lies in
$\Cell_m(y,\nset3)$, and these cells form a partition; conversely \cref{lem:facts}\,(i) gives
$\sum_i\ip{y_i}{z_i}=W(y)$.

Attainment. Let $c_1=1/\lambda_{01}$, $c_2=1/\lambda_{12}$, $c_3=1/\lambda_{20}$, let $u,v$ be the
first two standard basis vectors of $\R^n$, which exist as $n\ge2$, put
$q=(c_1^2+c_3^2-c_2^2)/(2c_1)$ and $w_0=0$, $w_1=c_1u$, $w_2=qu+\sqrt{c_3^2-q^2}\,v$. Here
$4c_1^2(c_3^2-q^2)=\bigl(c_2^2-(c_1-c_3)^2\bigr)\bigl((c_1+c_3)^2-c_2^2\bigr)\ge0$ by the triangle
inequalities, and $\abs{w_0-w_1}=c_1$,
$\abs{w_1-w_2}=c_2$, $\abs{w_2-w_0}=c_3$. The three points are distinct, so by
\cref{lem:facts}\,(i) the cells $A_m=\Cell_m(w,\nset3)$ form a partition, and $z=Z_A$ satisfies
$\sum_i\ip{w_i}{z_i}=W(w)=a\Lambda$ by \cref{lem:perimeter}\,(i). By \cref{lem:perimeter}\,(ii),
$[Lw,z]_B=a\Lambda$ and $[Lw,Lw]_B=\lambda_{01}c_1^2+\lambda_{12}c_2^2+\lambda_{20}c_3^2=\Lambda$.
As $B\succeq0$, applied in each coordinate of $\R^n$, $[x,x]_B\ge0$
for every $x$, and expanding $[aLw-z,aLw-z]_B\ge0$ gives $2a[Lw,z]_B\le a^2[Lw,Lw]_B+[z,z]_B$,
that is, $2a^2\Lambda\le a^2\Lambda+F_B(A)$. Hence $F_B(A)\ge a^2\Lambda$, and equality holds by
the upper bound.

Suppose now that \eqref{eq:H} fails. Testing $B\succeq0$ on $(1,-1,0)$, $(0,1,-1)$ and $(-1,0,1)$
gives $s_1,s_2,s_3\ge0$, and $\abs{z_m}^2\le\phi(0)^2=1/(2\pi)$ for every measurable cell, since
$\ip e{z_m}\le\int\max(\ip ex,0)\,d\gam n=\phi(0)$ for every unit vector $e$. If some
$\kappa_\ell\le0$, say $\ell=2$, then $\kappa_0\ge-\kappa_2\ge0$ and $\kappa_1\ge0$ because
$s_3,s_2\ge0$, and the identity gives $F_B(A)\le(\kappa_0+\kappa_1)/(2\pi)=s_1/(2\pi)$. Otherwise
all $\kappa_m>0$ and some reciprocal inequality fails, say
$1/(2\kappa_\ell)>1/(2\kappa_i)+1/(2\kappa_j)$, which gives
$\kappa_\ell\le\omega=\kappa_i\kappa_j/(\kappa_i+\kappa_j)$. The diagonal matrix with entries
$\kappa_i,\kappa_j,\omega$ is positive semidefinite, has squared distances
$\kappa_i+\kappa_j,\kappa_j+\omega,\omega+\kappa_i$ and $h=(2\omega,2\kappa_i,2\kappa_j)$, satisfies
\eqref{eq:H} with $1/(2\omega)=1/(2\kappa_i)+1/(2\kappa_j)$, and, since
$\kappa_i\kappa_j+\kappa_j\omega+\omega\kappa_i=2\kappa_i\kappa_j$, its value under \eqref{eq:H} is
$(\kappa_i+\kappa_j)/(2\pi)$. Applying the identity and the value under \eqref{eq:H} to it and to
the relabelled partition $(A_i,A_j,A_\ell)$, and then $\kappa_\ell\abs{z_\ell}^2\le\omega\abs{z_\ell}^2$,
gives $F_B(A)\le(\kappa_i+\kappa_j)/(2\pi)=s_{ij}/(2\pi)$. In all cases
$F_B(A)\le s_{\max}/(2\pi)$. For a unit vector $e$ and $i\ne j$ with $s_{ij}=s_{\max}$ the
partition $E^{e,i,j}$ has moments $\pm\phi(0)e$ in the cells $i,j$, so by the identity
$F_B(E^{e,i,j})=(\kappa_i+\kappa_j)/(2\pi)=s_{\max}/(2\pi)$.
\end{proof}

\begin{remark}\label{rem:radius}
The largest entrywise radius around the identity that guarantees \eqref{eq:H} is $1/10$. This is a
statement about $3\times3$ matrices. It also gives an obstruction to the affine independence in
\cref{thm:A}\,(1) at that radius. Every real
$3\times3$ matrix $B\succeq0$ with $\abs{B_{ij}-\delta_{ij}}\le1/10$ for all $i,j$ satisfies
\eqref{eq:H}. For $0\le t\le1/2$ the matrix
$B_t=\Bigl(\begin{smallmatrix}1+t&-t&t\\-t&1+t&t\\t&t&1-t\end{smallmatrix}\Bigr)$ satisfies
$B_t\succeq0$, and for $1/10<t\le1/2$ moreover $\abs{(B_t)_{ij}-\delta_{ij}}=t$ for all $i,j$ and
$B_t$ does not satisfy \eqref{eq:H}; so for every $r>1/10$ some real $3\times3$ matrix $B\succeq0$
with $\abs{B_{ij}-\delta_{ij}}\le r$ for all $i,j$ does not satisfy \eqref{eq:H}. At the radius
itself, let $n\ge2$: the matrix $B_{1/10}$ has all entry errors equal to $1/10$, satisfies
\eqref{eq:H} with $1/(S-2s_1)=1/(S-2s_2)+1/(S-2s_3)$, and for every partition $A$ of $\R^n$ into
three cells that maximises $F_{B_{1/10}}$ the scores $w_i=\sum_\ell(B_{1/10})_{i\ell}z_\ell(A)$ lie on a
line, so that $(w_0,w_1,w_2)$ is not affinely independent. In the squared distances themselves, for
$0<L\le U$ every $(s_1,s_2,s_3)\in[L,U]^3$ satisfies the conditions \eqref{eq:H}, read with
$S=s_1+s_2+s_3$, if and only if $3U\le4L$; the cube of \cref{thm:B}\,(1) has $3U=4L$.
\end{remark}

\begin{proof}
With entry errors at most $\varepsilon=1/10$, each $s_{ij}$ lies in $[2-4\varepsilon,2+4\varepsilon]$
and $h_1=2(B_{22}-B_{12}-B_{20}+B_{01})\ge2(1-4\varepsilon)=6/5$, likewise $h_2,h_3$; then
$s_m\le12/5\le2h_m$, and the argument of (1) in the proof of \cref{thm:B} gives each reciprocal
inequality. For $B_t$, symmetry and the entry errors are read off, and
\[
x^\top B_tx=\tfrac{1+2t}2(x_0-x_1)^2+\tfrac12(x_0+x_1+2tx_2)^2+(1-2t)(1+t)x_2^2\ge0.
\]
Here $s_1=2+4t$, $s_2=s_3=2-2t$, $h_1=2-8t$ and $h_2=h_3=2+4t$; if \eqref{eq:H} held, then $h_1>0$ and
$1/h_1\le2/(2+4t)$ would give $t\le1/10$. For $r>1/10$ take $t=\min(r,1/5)$. At $t=1/10$,
$h_1=6/5$ and $h_2=h_3=12/5$, so \eqref{eq:H} holds with the stated equality. A maximiser $A$ has
$F_B(A)=\tri{s_1}{s_2}{s_3}$ by \cref{thm:B}\,(2), so both terms of the gap identity in the proof of
\cref{thm:B}\,(2) vanish and $r_{ij}=a/\lambda_{ij}$ for the scores $y=w$; since
$1/\lambda_{01}=(\Dsc/2)/h_1$ and cyclically, the equality gives $r_{01}=r_{12}+r_{20}$, and
equality in the triangle inequality puts $w_2$ on the segment from $w_0$ to $w_1$. Finally, if every
point of $[L,U]^3$ satisfies the conditions, then the point $(U,L,L)$ gives $2L-U>0$ and
$1/(2L-U)\le2/U$, that is, $3U\le4L$. Conversely, if $3U\le4L$, then $U<2L$, every
$h_m=S-2s_m\ge2L-U>0$ and $s_m\le U\le2(2L-U)\le2h_m$, and the argument of (1) in the proof of
\cref{thm:B} gives each reciprocal inequality.
\end{proof}

\section{Entrywise perturbations}\label{sec:compare}


\begin{lemma}\label{lem:firstchaos}
Let $h\colon\R^n\to\R$ be measurable with $\abs{h(x)}\le C(1+\abs x)$ for some $C$ and all $x$. Put
$a=\int h\,d\gam n$, $w=\int h(x)\,x\,d\gam n(x)$ and $r(x)=h(x)-a-\ip wx$.
\begin{enumerate}[label=(\roman*)]
\item For $t\in[-1,1]$,
$\int h\,\Tr t h\,d\gam n=a^2+t\abs w^2+\int r\,\Tr t r\,d\gam n$.
\item For $t\in[0,1]$,
$0\le\int h\,\Tr t h\,d\gam n-a^2-t\abs w^2\le t^2\int h^2\,d\gam n$.
\item If $g\colon\R^n\to\R$ satisfies the same hypothesis as $h$ and $s\in[0,1]$, then
$\abs{\int g\,\Tr{-s}g\,d\gam n}\le\int g\,\Tr s g\,d\gam n$.
\item For every measurable $E\subseteq\R^n$ and $\abs\rho\le1$,
\[
\Bigl\lvert\int\ind E\,\Tr\rho\ind E\,d\gam n-\gam n(E)^2-\rho\abs{z(E)}^2\Bigr\rvert
\le\rho^2\gam n(E).
\]
\item For every partition $A$ of $\R^n$ into $k$ cells and every $\rho$ with $\abs\rho\le1$,
\[
\Bigl\lvert\Sr\rho(A)-\sum_ip_i^2-\rho F(A)\Bigr\rvert\le\rho^2\Bigl(1-\sum_ip_i^2-F(A)\Bigr)
\quad\text{and}\quad
\abs{\Jr\rho(A)-F(A)}\le\abs\rho\Bigl(1-\sum_ip_i^2-F(A)\Bigr);
\]
in particular the left sides are at most $\rho^2$ and $\abs\rho$. Moreover
$\rho\mapsto\Sr\rho(A)$ is differentiable at $0$ with derivative $F(A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $\Tr t(a+\ip w\cdot)=a+t\ip w\cdot$ and $\int f\,\Tr t g=\int g\,\Tr t f$ for
$\abs t\le1$, expanding $h=(a+\ip w\cdot)+r$ gives (i); the cross terms vanish because $r$ is
orthogonal to constants and linear functions.

(ii) By (i) and the semigroup law the middle quantity is
$c(t)=\int r\,\Tr tr=\int(\Tr{\sqrt t}r)^2\ge0$, and (i) at $t=1$ gives
$\int h^2=a^2+\abs w^2+c(1)$, so it remains to show $c(t)\le t^2c(1)$ for $0\le t<1$ (a bound also
stated in \cite[Proposition~6.1(a), p.~18]{Li}). For $\abs s<1$ let
$K_s(x,z)=(1-s^2)^{-n/2}\exp\bigl((2s\ip xz-s^2(\abs x^2+\abs z^2))/(2(1-s^2))\bigr)$ be the
Mehler kernel, so that $\Tr sf(x)=\int f(z)K_s(x,z)\,d\gam n(z)$. Let $0\le s<1$ with
$2ns^2\le1$. As $r$ is orthogonal to constants and linear functions, $\Tr sr(x)=\int r(z)(K_s(x,z)-1-s\ip xz)\,d\gam n(z)$, and
completing the square gives
\[
\iint\bigl(K_s(x,z)-1-s\ip xz\bigr)^2\,d\gam n(z)\,d\gam n(x)=(1-s^2)^{-n}-1-ns^2\le2n^2s^4,
\]
the inequality by $(1-s^2)^n\ge1-ns^2\ge1/2$; so the Cauchy--Schwarz inequality gives
$\int(\Tr sr)^2\le2n^2s^4c(1)$. For $0\le t<1$ the Cauchy--Schwarz inequality and the semigroup
law give $c(t)^{2^m}\le c(1)^{2^m-1}c(t^{2^m})$, and
$c(t^{2^m})=\int(\Tr{t^{2^{m-1}}}r)^2\le2n^2t^{2^{m+1}}c(1)$ once $2nt^{2^m}\le1$. So $c(t)=0$ if
$tc(1)=0$, and otherwise $(c(t)/(t^2c(1)))^{2^m}\le2n^2$ for all large $m$ forces $c(t)\le t^2c(1)$.

(iii) With $q=\sqrt s$ and $\check g(x)=g(-x)$ one has $\Tr{-s}g=\Tr s\check g$ and
$\Tr q\check g=(\Tr q g)\circ(-\mathrm{id})$, so $\int g\,\Tr{-s}g=\int\Tr q\check g\,\Tr q g$, and
the Cauchy--Schwarz inequality bounds it by $\int(\Tr qg)^2=\int g\,\Tr sg$.

(iv) and (v). For $h=\ind E$, (i) at $t=1$ gives
$\int r^2=\gam n(E)-\gam n(E)^2-\abs{z(E)}^2\le\gam n(E)$, and (i) shows that the quantity inside
the absolute value in (iv) is $\int r\,\Tr\rho r$, which lies in $[0,\rho^2\int r^2]$ for $\rho\ge0$
by the proof of (ii) and, by (iii), has absolute value at most $\int r\,\Tr{-\rho}r\le\rho^2\int r^2$
for $\rho<0$. This gives (iv), and summing over $E=A_i$ with $\sum_ip_i=1$ gives the first bound of
(v), whose left side is $\abs\rho\,\abs{\Jr\rho(A)-F(A)}$ for $\rho\ne0$; this gives the second, and
for $\rho=0$ both sides vanish. As $\sum_ip_i^2+F(A)\ge0$, the left sides are at most $\rho^2$ and
$\abs\rho$, and $\Sr0(A)=\sum_ip_i^2$ then gives $\abs{\Sr\rho(A)-\Sr0(A)-\rho F(A)}\le\rho^2$, hence
the derivative.
\end{proof}

Heilman states the first bound of \cref{lem:firstchaos}\,(v) \cite[\S1.9, (7), p.~10]{HK}.

\begin{lemma}\label{lem:comparison}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item For all $k,n\in\N$, every real $k\times k$ matrix $B$, every partition $A$ of $\R^n$ into $k$
cells and every real $\varepsilon$ with $\abs{B_{ij}-\delta_{ij}}\le\varepsilon$ for all $i,j$,
$\abs{F_B(A)-F(A)}\le\varepsilon\sqrt{2n/\pi}$.
\item For all $k,n\in\N$, every real $k\times k$ matrix $B\succeq0$, every partition $A$ of $\R^n$
into $k$ cells and all real $\varepsilon,t$ with $\abs{B_{ij}-\delta_{ij}}\le\varepsilon$ for all
$i,j$ and $0<t\le1$, $\abs{F_B(A)-F(A)}\le\varepsilon/t+(1+\varepsilon)t^2$.
\item Suppose that the following hypothesis $\mathcal H$ holds: for every $d\in\N$ and every
measurable $E\subseteq\R^d$, $\int\ind E\,\Tr{1/2}\ind E\,d\gam d\le\gam d(E)^{4/3}$. Then for all
$k,n\in\N$, every partition $A$ of $\R^n$ into $k$ cells, every real $\varepsilon$ with
$0<\varepsilon\le1/8$ and every real $k\times k$ matrix $B\succeq0$ with
$\abs{B_{ij}-\delta_{ij}}\le\varepsilon$ for all $i,j$,
$\abs{F_B(A)-F(A)}\le4\sqrt{3/\pi}\,\varepsilon\sqrt{\log(1/\varepsilon)}+5\varepsilon$, where
$\log$ is the natural logarithm.
\item For every $n\ge1$ and every real $\varepsilon$ with $0<\varepsilon\le1/8$ there are $k\in\N$,
a real $k\times k$ matrix $B\succeq0$ with $\abs{B_{ij}-\delta_{ij}}\le\varepsilon$ for all $i,j$ and
a partition $A$ of $\R^n$ into $k$ cells with
$(\sqrt2/\pi)\,\varepsilon\sqrt{\min(n,m)}\le F_B(A)-F(A)$, where $m$ is the largest natural number
with $2^m\le\lfloor1/\varepsilon\rfloor$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $G_{ij}=\ip{z_i}{z_j}$ and write $M:N=\sum_{i,j}M_{ij}N_{ij}$ for $k\times k$ tables, so that
$F_B(A)-F(A)=(B-I):G$. A partition has at least one cell, so the entry bound at a diagonal entry
gives $\varepsilon\ge0$.

(i) For $w\in\R^n$, by the proof of \cref{lem:perimeter}\,(i),
$\sum_j\abs{\ip w{z_j}}\le\sum_j\int_{A_j}\abs{\ip wx}\,d\gam n=\int\abs{\ip wx}\,d\gam n
=2\phi(0)\abs w$. For $n\ge1$ the pointwise inequality $\abs x\le(\abs x^2/\sqrt n+\sqrt n)/2$ and
$\int\abs x^2\,d\gam n=n$ give $\sum_i\abs{z_i}\le\int\abs x\,d\gam n\le\sqrt n$, and for $n=0$ all
moments vanish. Hence
$\abs{(B-I):G}\le\varepsilon\sum_{i,j}\abs{G_{ij}}\le2\phi(0)\,\varepsilon\sum_i\abs{z_i}
\le\varepsilon\sqrt{2n/\pi}$, as $2\phi(0)=\sqrt{2/\pi}$.

(ii) Let $f$ be odd and
measurable with $\abs{f(x)}\le C(1+\abs x)$ and $\int f(x)\ip vx\,d\gam n(x)=0$ for every $v$, and
let $\abs s<1$ and $y=s^2$. By reflection $\Tr{-s}f=-\Tr sf$, and with the
Mehler kernel $K_s$ of the proof of \cref{lem:firstchaos}\,(ii),
$\Tr sf(x)=\int f(z)R_s(x,z)\,d\gam n(z)$ for $R_s=\frac12(K_s-K_{-s})-s\ip xz$. Completing the
square in $z$, and then integrating in $x$ with $\int e^{\beta\abs x^2}\,d\gam n=(1-2\beta)^{-n/2}$
for $\beta<1/2$, gives
\[
\iint R_s^2\,d\gam n\,d\gam n=\tfrac12(1-y)^{-n}-\tfrac12(1+y)^{-n}-ny .
\]
The half difference $\chi_m$ and the half sum $\vartheta_m$ of $(1-y)^{-m}$ and $(1+y)^{-m}$ satisfy
$(\chi_{m+1},\vartheta_{m+1})=(\chi_m+y\vartheta_m,\,\vartheta_m+y\chi_m)/(1-y^2)$ and $(\chi_0,\vartheta_0)=(0,1)$, and for $0\le y\le1/2$ and
$my\le1/2$ induction on $m$ gives
\[
\chi_m\le my+8m^3y^3,\qquad \vartheta_m\le1+8m^2y^2,
\]
the step using $1/(1-y^2)\le1+2y^2$. So if $(2n+2)s^2\le1$, the
Cauchy--Schwarz inequality gives $\int(\Tr sf)^2\le(\chi_n-ny)\int f^2\le8n^3s^6\int f^2$. For
$0\le t<1$ and $c(t)=\int f\,\Tr tf\ge0$, the iteration $c(t)^N\le c(1)^{N-1}\int(\Tr{t^{N/2}}f)^2$,
$N=2^{j+1}$, of the proof of \cref{lem:firstchaos}\,(ii) and this bound at $s=t^{N/2}$ give
$(c(t)/(t^3c(1)))^N\le8n^3$ for all large $N$ if $tc(1)\ne0$, and $c(t)=0$ otherwise; with $\Tr1f=f$ this proves
\[
0\le\int f\,\Tr tf\,d\gam n\le t^3\int f^2\,d\gam n\qquad(0\le t\le1).
\]

Let $G_0$ be measurable with $\abs{G_0(x)}\le C(1+\abs x)$ and $0\le t\le1$. By expansion and
reflection its odd part $g(x)=(G_0(x)-G_0(-x))/2$ has
$\int g\,\Tr tg=\frac12\int G_0(\Tr t-\Tr{-t})G_0$, the first moment of $G_0$ and
$\int g^2\le\int G_0^2$, and the residual of $g$ in \cref{lem:firstchaos} is odd, orthogonal to
constants and linear functions, with squared norm at most $\int g^2$. By \cref{lem:firstchaos}\,(i)
and the cubic estimate for this residual,
\[
\tfrac12\int G_0(\Tr t-\Tr{-t})G_0\,d\gam n-t\Bigl\lvert\int G_0(x)\,x\,d\gam n(x)\Bigr\rvert^2
\in\Bigl[0,\,t^3\int G_0^2\,d\gam n\Bigr].
\]
Now let $B\succeq0$ and $0<t<1$. Put $S_{ij}(t)=\int\ind{A_i}\,\Tr t\ind{A_j}\,d\gam n$ and
$H=(S(t)-S(-t))/2$, and write $B_{ij}=\sum_cX_{ci}X_{cj}$ with the positive semidefinite square root
$X$ of $B$. Applying the last display to $h_c=\sum_iX_{ci}\ind{A_i}$ and summing over $c$, and
applying it to each $\ind{A_i}$ and summing over $i$, we obtain, since
$\int\ind{A_i}\ind{A_j}\,d\gam n=\delta_{ij}p_i$, $B_{ii}\le1+\varepsilon$ and $\sum_ip_i=1$,
\begin{equation}\label{eq:uniform}
0\le B:(H-tG)\le t^3\sum_iB_{ii}p_i\le(1+\varepsilon)t^3,
\qquad
0\le I:(H-tG)\le t^3.
\end{equation}
The tables $S(\pm t)$ have nonnegative entries and total mass $1$, as $0\le\Tr{\pm t}\ind{A_j}\le1$
and $\sum_j\ind{A_j}=1$ almost everywhere, so $\abs{(B-I):H}\le\varepsilon$. Now
$t\bigl(F_B(A)-F(A)\bigr)=(B-I):H-B:(H-tG)+I:(H-tG)$, where the two cubic remainders enter with
opposite signs, so by \eqref{eq:uniform} the right side lies in
$[-\varepsilon-(1+\varepsilon)t^3,\,\varepsilon+t^3]$, and dividing by $t$ proves (ii) for $t<1$.
For $t=1$ the bound at $t=9/10$ is $10\varepsilon/9+(81/100)(1+\varepsilon)\le\varepsilon+(1+\varepsilon)$.

(iii) Bebel states in Lean the dual form of Gaussian hypercontractivity, the theorem of Nelson
\cite{Nelson}: for $0<s<1$ and every function $f$ in $L^2$ of the standard Gaussian measure on
$\R^d$, the expectation of $f(X)f(Y)$ for $s$-correlated standard Gaussian vectors $X,Y$ is at most
$(\int\abs f^{1+s}\,d\gam d)^{2/(1+s)}$
\cite[\texttt{gaussian\_bonami\_beckner}, lines~84--88]{BebelBB}. We use $\mathcal H$ as a
hypothesis. For $E\subseteq\R^n$ with
$p=\gam n(E)>0$ and $l>0$ we have $\abs{z(E)}\le p\bigl(l/2+\log(1/p)/l\bigr)$: if $z(E)\ne0$, put
$u=z(E)/\abs{z(E)}$ and $c=l^2/2+\log(1/p)$; integrating $l\ip ux\le e^{l\ip ux-c}+c-1$ over $E$
and using $\int e^{l\ip ux}\,d\gam n=e^{l^2/2}$ gives $l\abs{z(E)}\le e^{l^2/2-c}+p(c-1)=pc$. Let
$L=\log(1/\varepsilon)$ and $T=\{i:p_i<\varepsilon^3\}$; for $i\notin T$, $l=\sqrt{6L}$ gives
$\abs{z_i}\le p_i\sqrt{6L}$. By the row estimate $\sum_j\abs{G_{ij}}\le2\phi(0)\abs{z_i}$ of (i),
the symmetry of $G$ and $\sum_ip_i=1$, the entries of $(B-I):G$ with $i\notin T$ or $j\notin T$
contribute at most $2\varepsilon\cdot2\phi(0)\sum_{i\notin T}\abs{z_i}\le4\phi(0)\sqrt6\,\varepsilon
\sqrt L=4\sqrt{3/\pi}\,\varepsilon\sqrt L$. For the diagonal matrix $D$ with $D_{ii}=1$ for $i\in T$
and $D_{ii}=0$ otherwise, the other entries sum to $F_{DBD}(A)-F_D(A)$, and $DBD,D\succeq0$. For
$Q\succeq0$, written $Q_{ij}=\sum_cY_{ci}Y_{cj}$, and $S=S(1/2)$ we have
$0\le F_Q(A)=\sum_c\abs{\sum_iY_{ci}z_i}^2\le2\,Q:S$, by the lower bound of
\cref{lem:firstchaos}\,(ii) at $t=1/2$ for $\sum_iY_{ci}\ind{A_i}$, summed over $c$, and
$\sum_{i,j}Q_{ij}p_ip_j\ge0$. By $\mathcal H$, $S_{ii}\le p_i^{4/3}\le p_i\varepsilon$ for $i\in T$,
and as $S$ has nonnegative entries of total mass $1$, $B_{ii}\le1+\varepsilon$ and
$B_{ij}\le\varepsilon$ for $i\ne j$, we get $DBD:S\le(2+\varepsilon)\varepsilon$ and
$D:S\le\varepsilon$. So $F_{DBD}(A)$ and $F_D(A)$ lie in $[0,2(2+\varepsilon)\varepsilon]$ and differ
by at most $5\varepsilon$, as $\varepsilon\le1/8$. Adding the two contributions proves (iii).

(iv) For $d\in\N$ put $L_d=\sum_{j=0}^d\binom dj\abs{d-2j}$. Pascal's rule and
$\abs{r+1}+\abs{r-1}=2\abs r+2\cdot\ind{\{0\}}(r)$ for integers $r$ give
$L_{2m+1}=2L_{2m}+2\binom{2m}m$ and $L_{2m+2}=2L_{2m+1}$, so that
$L_{2m+3}/2^{2m+3}=L_{2m+1}/2^{2m+1}+b_{m+1}$ for $b_m=4^{-m}\binom{2m}m$. As $b_1=1/2$,
$b_{m+1}=b_m(2m+1)/(2m+2)$ and $(2m+1)^2\ge4m(m+1)$, we have $4mb_m^2\ge1$ for $m\ge1$, so
$b_{m+1}\ge1/(2\sqrt{m+1})\ge\sqrt{m+2}-\sqrt{m+1}$. From $L_1=2$ we get
$L_{2m+1}\ge2^{2m+1}\sqrt{m+1}$, and with $L_{2m+2}=2L_{2m+1}$ and $L_0=0$ this gives
$L_d\ge2^d\sqrt{d/2}$ for every $d\in\N$.
Now let $n\ge1$ and $0<\varepsilon\le1/8$, let $m$ be as in (iv), put $d=\min(n,m)$ and $k=2^d$, so
that $k\le\lfloor1/\varepsilon\rfloor\le1/\varepsilon$, and index the cells by the subsets $s$ of
$\nset d$ through a bijection with $\nset k$. Let $A_s$ be the set of $x$ with $x_q<0$ for $q\in s$
and $x_q>0$ for $q\in\nset d\setminus s$. The coordinate hyperplanes are null, so $A$ is a
partition, and the product structure of $\gam n$ gives $z_s(q)=(1-2\cdot\ind s(q))\,\phi(0)/2^{d-1}$
for $q<d$ and $z_s(q)=0$ for $q\ge d$, hence
\[
G_{sr}=\ip{z_s}{z_r}=\frac{\phi(0)^2}{4^{d-1}}\bigl(d-2\abs{s\sd r}\bigr),\qquad
\sum_{s,r}\abs{G_{sr}}=\frac{\phi(0)^2}{4^{d-1}}\,2^dL_d ,
\]
since for fixed $s$ the map $r\mapsto s\sd r$ permutes the subsets of $\nset d$. Let
$\Sigma_{sr}=1$ if $G_{sr}\ge0$ and $\Sigma_{sr}=-1$ otherwise, and $B=I+\varepsilon\Sigma$. Then
$B$ is symmetric with $\abs{B_{sr}-\delta_{sr}}=\varepsilon$, and
$x^{\mathsf T}Bx\ge\abs x^2-\varepsilon(\sum_s\abs{x_s})^2\ge(1-k\varepsilon)\abs x^2\ge0$ by the
Cauchy--Schwarz inequality, so $B\succeq0$. Therefore
\[
F_B(A)-F(A)=\varepsilon\sum_{s,r}\abs{G_{sr}}\ge\varepsilon\,\frac{\phi(0)^2}{4^{d-1}}\,
2^d\cdot2^d\sqrt{d/2}=4\phi(0)^2\varepsilon\sqrt{d/2}=\frac{\sqrt2}\pi\,\varepsilon\sqrt d .
\]
\end{proof}

\begin{corollary}\label{cor:modulus}
Let $k,n\in\N$, let $B$ be a real $k\times k$ matrix and $\varepsilon$ real with
$\abs{B_{ij}-\delta_{ij}}\le\varepsilon$ for all $i,j$, let $A$ maximise $F_B$ and $A'$ maximise $F$
among the partitions of $\R^n$ into $k$ cells, and put $\Delta=\abs{F_B(A)-F(A')}$. Then
$\Delta\le\varepsilon\sqrt{2n/\pi}$. If $B\succeq0$, then $\Delta\le\varepsilon/t+(1+\varepsilon)t^2$
for $0<t\le1$; if moreover $\varepsilon>0$, then $t_*=(\varepsilon/(2(1+\varepsilon)))^{1/3}$
satisfies $0<t_*<1$, and $\Delta$ and $\abs{F_B(A'')-F(A'')}$ for every partition $A''$ of $\R^n$
into $k$ cells are at most $3(1+\varepsilon)t_*^2=3\cdot2^{-2/3}\varepsilon^{2/3}(1+\varepsilon)^{1/3}$;
and if $B\succeq0$, $\mathcal H$ holds and $0<\varepsilon\le1/8$, then
$\Delta\le4\sqrt{3/\pi}\,\varepsilon\sqrt{\log(1/\varepsilon)}+5\varepsilon$. For $n\ge1$ and
$0<\varepsilon\le1/8$ let $W_n(\varepsilon)$ be the supremum of $\abs{F_B(A)-F(A)}$ over $k\in\N$,
real $k\times k$ matrices $B\succeq0$ with $\abs{B_{ij}-\delta_{ij}}\le\varepsilon$ for all $i,j$ and
partitions $A$ of $\R^n$ into $k$ cells, let $m$ be as in \cref{lem:comparison}\,(iv) and
$L=\log(1/\varepsilon)$. Then
\[
\frac{\sqrt2}\pi\,\varepsilon\sqrt{\min(n,m)}\le W_n(\varepsilon)\le\varepsilon\sqrt{2n/\pi},
\qquad
\frac{\sqrt2}\pi\,\varepsilon\sqrt{\min(n,L)}\le W_n(\varepsilon),
\]
if $2^n\varepsilon\le1$, then $(\sqrt2/\pi)\,\varepsilon\sqrt n\le W_n(\varepsilon)$, and if $\mathcal H$ holds, then $W_n(\varepsilon)\le(4\sqrt{3/\pi}+5)\,\varepsilon\sqrt{\min(n,L)}$.
\end{corollary}

\begin{proof}
As $0<t_*^3<1/2$ and $\varepsilon/t_*=2(1+\varepsilon)t_*^2$, \cref{lem:comparison}\,(ii) gives the
bound for $A''$. If $\delta$ bounds $\abs{F_B-F}$ on all partitions, then
$F_B(A)-F(A')\le F_B(A)-F(A)\le\delta$ and $F(A')-F_B(A)\le F(A')-F_B(A')\le\delta$, which with
\cref{lem:comparison}\,(i) to (iii) and the bound at $t_*$ bounds $\Delta$. The values defining
$W_n(\varepsilon)$ form a nonempty set by \cref{lem:comparison}\,(iv), bounded by
\cref{lem:comparison}\,(i); this gives the first two bounds on $W_n(\varepsilon)$. As
$\lfloor1/\varepsilon\rfloor\ge8$, $m\ge3$ and $L\ge\log8>1$, and
$1/\varepsilon<\lfloor1/\varepsilon\rfloor+1\le2^{m+1}$ with $\log2<0.7$ gives
$L<(m+1)\log2\le m$, so $\min(n,L)\le\min(n,m)$, which gives the third bound. If
$2^n\varepsilon\le1$, then $2^n\le\lfloor1/\varepsilon\rfloor$, so $n\le m$ and the first bound gives
the fourth. Under $\mathcal H$,
$W_n(\varepsilon)\le\varepsilon\sqrt{2n/\pi}\le5\varepsilon\sqrt n$ if $n\le L$, and
\cref{lem:comparison}\,(iii) with $\sqrt L\ge1$ gives
$W_n(\varepsilon)\le(4\sqrt{3/\pi}+5)\,\varepsilon\sqrt L$ if $L\le n$.
\end{proof}

\section{Compactness and concentration on three moments}\label{sec:compact}


Under the finite propeller inequality and its equality classification, Kang proves by a compactness
argument for Gram matrices that the excess of the expected maximum of norm-one score lists away from
the equilateral arrays has a positive lower bound \cite[(3.1) and Lemma~3.1, p.~4]{KZero}.

Throughout, $H_8=161280$ and $b_N=(H_8/(N+1)^3)^{1/4}$ for $N\in\N$. For a partition $A$ of
$\R^n$ with $k$ cells let $\sigma_A$ be the permutation of $\nset k$ listing the masses in
nonincreasing order, ties being broken by a fixed rule, and put $v_i=z_{\sigma_A(i)}$ for $i<k$
and $v_i=0$ for $i\ge k$; we call $(v_i)_{i\in\N}$ the \emph{ordered moments} of $A$.

\begin{lemma}\label{lem:tail}
Let $A$ be a partition of $\R^n$ with $k$ cells and ordered moments $(v_i)_{i\in\N}$.
\begin{enumerate}[label=(\roman*)]
\item $\int\ip vx^8\,d\gam n(x)\le H_8\abs v^8$ for $v\in\R^n$, and
$\abs{z(E)}^8\le H_8\,\gam n(E)^7$ for every measurable $E\subseteq\R^n$.
\item For every $N\in\N$,
\[
\sum_{i<N}\abs{v_i}^2\le F(A)\le\sum_{i<N}\abs{v_i}^2+b_N,\qquad
\sum_{i<N}\abs{v_i}^2\le W(0,v_0,\dots,v_{N-1}),
\]
and if $C\in\R$ and $F(A')\le C$ for every partition $A'$ of $\R^n$ with any number of cells,
then for all $i\ne j$ in $\N$
\[
\Bigl\lvert\sum_{\ell<N}v_\ell\Bigr\rvert^2\le C-\sum_{\ell<N}\abs{v_\ell}^2,\qquad
2\ip{v_i}{v_j}\le C-F(A).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $t^8\le8!\,(e^t+e^{-t})$ and $\E e^{\pm X}=e^{1/2}\le2$ give $\E X^8\le H_8$ for a standard
normal $X$. Three Cauchy--Schwarz steps give $(\int_E\abs{\ip vx}\,d\gam n)^8\le\gam n(E)^7H_8\abs
v^8$; take $v=z(E)\ne0$, as $\abs{z(E)}^2\le\int_E\abs{\ip{z(E)}x}\,d\gam n$; the case $z(E)=0$ is trivial.
(ii) A cell of rank at least $N$ has mass $p\le1/(N+1)$, so (i) gives $\abs z^2\le b_Np$; sum.
For the bound by $W$ apply \cref{lem:facts}\,(i) to the scores $z_\ell$ on cells of rank below $N$
and $0$ on the others. Merging the cells of rank at least $N$, or those of ranks $i,j<k$, gives by
\cref{lem:facts}\,(i) the value $\sum_{\ell<N}\abs{v_\ell}^2+\abs{\sum_{\ell<N}v_\ell}^2$, respectively
$F(A)+2\ip{v_i}{v_j}$, at most $C$; in the remaining cases the left side is $0\le C-F(A)$.
\end{proof}

A \emph{triangular array} is a family $c=(c_{ij})_{i,j\in\N}$ of real numbers with $c_{ij}=0$ for
$i<j$; its \emph{rows} are $c^N_i=(c_{i0},\dots,c_{i,N-1})\in\R^N$ for $i,N\in\N$. By
triangularity $\ip{c^N_i}{c^N_\ell}=\sum_{j\le i}c_{ij}c_{\ell j}$ does not depend on $N>i$.

\begin{proposition}\label{prop:concentration}
For every real $\eta>0$ there is $\delta>0$ such that for all $n,k\in\N$ and every partition $A$ of
$\R^n$ with $k$ cells and $F(A)\ge\Cst-\delta$ there are labels $a,b,e\in\nset k$ with $a\ne b$,
$b\ne e$, $a\ne e$,
\[
\abs{z_a}^2+\abs{z_b}^2+\abs{z_e}^2\ge\Cst-\eta,\qquad
\abs{z_a}^2\abs{z_b}^2-\ip{z_a}{z_b}^2\ge\frac{27}{256\pi^2}-\eta.
\]
\end{proposition}

\begin{proof}
If the claim fails for some $\eta>0$, then for every $\nu\in\N$ there is a partition $A^\nu$ of
some $\R^{n_\nu}$ with $k_\nu$ cells and $\delta_\nu=\Cst-F(A^\nu)\in[0,1/(\nu+1)]$
(\cref{lem:facts}\,(iii)) for which no three distinct labels satisfy both inequalities.

First step: a limit array. Let $A$ be a partition with ordered moments
$(v_i)$ and $\delta=\Cst-F(A)$. The Gram--Schmidt process applied to $(v_i)$ in this order gives
pairwise orthogonal vectors $f_j$, each $0$ or of norm $1$, with $v_i=\sum_{j\le i}c_{ij}f_j$ for
$c_{ij}=\ip{f_j}{v_i}$; so $c$ is a triangular array, $\abs{c_{ij}}\le\abs{v_i}\le F(A)^{1/2}\le1$
and $\ip{c^N_i}{c^N_\ell}=\ip{v_i}{v_\ell}$ for $i,\ell<N$. By the \emph{Gram law}, lists with equal Gram
matrices have the same $W$ in any dimensions, their scores being centred Gaussian with that
covariance. With it, \cref{lem:tail}\,(ii) for $C=\Cst$, admissible by \cref{lem:facts}\,(iii), gives
\begin{equation}\label{eq:prefix}
\sum_{i<N}\abs{c^N_i}^2\le\Cst,\quad
W(0,c^N_0,\dots,c^N_{N-1})\ge\Cst-b_N-\delta,\quad
\Bigl\lvert\sum_{i<N}c^N_i\Bigr\rvert^2\le b_N+\delta,\quad
\ip{c^N_i}{c^N_j}\le\frac\delta2,
\end{equation}
for every $N\in\N$, the last for distinct $i,j<N$. By compactness of $[-1,1]^{\N\times\N}$ the arrays of the $A^\nu$ have a
subsequence $(\varphi(m))_m$ converging entrywise to a triangular array $c$. Each condition in \eqref{eq:prefix} involves finitely many entries and $W$ is Lipschitz
on lists of fixed length, so $c$ satisfies \eqref{eq:prefix} with $\delta=0$.

Second step: finite support. We show that there is $L\in\N$ with
\begin{equation}\label{eq:finite}
c_{ij}=0\qquad\text{for all }i\ge L\text{ and all }j\in\N .
\end{equation}
Suppose that the set $S$ of indices of nonzero rows is infinite. The column indices of nonzero
entries in rows of $S$ are unbounded: otherwise, for some $N_0$, the rows $c^{N_0}_i$, $i\in S$,
would be infinitely many nonzero vectors of $\R^{N_0}$ whose inner products equal those at every
larger $N$ and are therefore nonpositive by \eqref{eq:prefix}; their normalisations would be
infinitely many points of the unit sphere at pairwise distance at least $\sqrt2$, which compactness
of the sphere excludes.

(a) Pivots. Choose inductively $i_0<i_1<\cdots$ in $S$ and columns $p_r$ with $c_{i_rp_r}\ne0$ and
$i_r<p_s$ for $r<s$, and let $N_1=i_{32}$. For $N\ge N_1$ the Gram matrix $G$ of
$c^N_{i_0},\dots,c^N_{i_{31}}$ is independent of $N$ and positive definite: if
$s$ is the largest index with $t_s\ne0$, the coordinate $p_s$ of $\sum_rt_rc^N_{i_r}$ is
$t_sc_{i_sp_s}\ne0$, as $c_{i_rp_s}=0$ for $r<s$. Writing $G=X^\top X$ with $X$ invertible, the Gram law, the change of
variables $y\mapsto X^\top y$ and the bound $(2\pi)^{-16}$ on the density of $\gam{32}$ give $K\ge0$ such
that for every $N$, all $u_0,\dots,u_{31}\in\R^N$ with Gram matrix $G$, all $\beta\in\R^{32}$ and
$\lambda\ge0$,
\[
\gam N\{x:\beta_r\le\ip{u_r}x\le\beta_r+\lambda\text{ for all }r\}\le K\lambda^{32}.
\]

(b) Parameters. Put $Q=H_8+H_8^2+4^{32}K$ and $\tau=\min\{1/2,\,1/(256H_8Q^7+1),\,1/(N_1+1)\}$.
Since the squared row norms $\abs{c^{i+1}_i}^2$ have sum at most $\Cst$ by \eqref{eq:prefix}, some $i\in S$ has $\theta=\abs{c^{i+1}_i}\in(0,\tau^{40}]$. Let $t=\theta^{1/40}\le\tau$
and $m=\lceil t^{-28}\rceil$, so that $mt^{28}\ge1$ and $i_r<N_1<t^{-1}\le m$ for $r<32$, and fix
$N\ge\max\{m,i+1,N_1\}$ with $b_N\le\theta^2/8$.

(c) Lower bound for a winning set. Let $w=(0,c^N_0,\dots,c^N_{N-1})$, so $\abs{w_{i+1}}=\theta$, and let $\zeta_\ell$ be the moments of $\Win(w)$. By
\cref{lem:facts}\,(i) and (iii), $\sum_\ell\ip{w_\ell}{\zeta_\ell}=W(w)$ and $F(\Win(w))\le\Cst$, so
\eqref{eq:prefix} gives
\[
\sum_\ell\abs{\zeta_\ell-w_\ell}^2=F(\Win(w))-2W(w)+\sum_\ell\abs{w_\ell}^2\le2b_N\le\theta^2/4 .
\]
Hence $\abs{\zeta_{i+1}}\ge\theta/2$, and \cref{lem:tail}\,(i) gives $(t^{40}/2)^8\le H_8p^7$ for
$p=\gam N(\Win_{i+1}(w))$.

(d) Upper bound for $p$. Let $M$ be the set of the labels of $c^N_0,\dots,c^N_{m-1}$, $s=t^{30}$
and $\xi=t^4$; note $w_{j+1}=c^N_j$. A point of $\Win_{i+1}(w)$ outside the events $\abs{\ip{w_{i+1}}x}\ge s$ and
$\abs{\sum_{j\in M}\ip{w_j}x}\ge\xi$ has every score below $s$, so every score in $M$ exceeds
$-\xi-ms$, and the $32$ pivot scores lie in a box of side $\xi+(m+1)s$. The sum over $M$ has the
norm of $\sum_{j<m}c^m_j$, at most $b_m^{1/2}$ by \eqref{eq:prefix}. Markov's inequality for
eighth moments with \cref{lem:tail}\,(i), and the box bound, give
\[
p\le\frac{H_8\theta^8}{s^8}+\frac{H_8b_m^4}{\xi^8}+K\bigl(\xi+(m+1)s\bigr)^{32}
\le H_8t^{52}+H_8^2t^{52}+4^{32}Kt^{64}\le Qt^{52},
\]
since $\theta^8/s^8=t^{80}$, $b_m^4/\xi^8=H_8/((m+1)^3t^{32})\le H_8t^{52}$ and $\xi+(m+1)s\le t^4+t^2+2t^{30}\le
4t^2$. With (c), $t^{320}/256\le H_8Q^7t^{364}$, that is $1\le256H_8Q^7t^{44}\le256H_8Q^7t$, against
$t\le\tau$. This proves \eqref{eq:finite}.

Third step: identification. Let $w=(0,c^L_0,\dots,c^L_{L-1})$ with $L$ as in \eqref{eq:finite}.
As the rows $c^N_i$, $i\ge L$, vanish, the Gram law and \eqref{eq:prefix} give $W(w)\ge\Cst-b_N$
for all $N\ge L$, so $W(w)\ge\Cst$, and (c) with $0$ in place of $b_N$ gives $\zeta_\ell=w_\ell$ and
$F(\Win(w))=\Cst$. By the equality clause of \cref{lem:facts}\,(iii), for some injection
$\sigma\colon\nset3\to\nset{L+1}$ the cells $\Win_{\sigma(j)}(w)$, $j\in\nset3$, form a partition
with $F=\Cst$ and moments $y_j=w_{\sigma(j)}$. For the side lengths
$r_{jj'}=\abs{y_j-y_{j'}}$, \cref{lem:facts}\,(i) and \cref{lem:perimeter}\,(i) give
$\Cst\le\frac{\phi(0)}2\sum r$, while $\sum_jy_j=0$ gives $\sum r^2=3\Cst$; as $\Cst=9\phi(0)^2/4$,
the Cauchy--Schwarz inequality $(\sum r)^2\le3\sum r^2$ is an equality, so every $r_{jj'}^2=\Cst$,
and $\sum_jy_j=0$ gives $\abs{y_j}^2=3/(8\pi)$ and $\ip{y_0}{y_1}=-3/(16\pi)$. Hence $y_j\ne0=w_0$,
and the rows $a,b,e<L$ with $(a+1,b+1,e+1)=(\sigma(0),\sigma(1),\sigma(2))$ have
$\abs{c^L_a}^2=\abs{c^L_b}^2=\abs{c^L_e}^2=3/(8\pi)$ and $\ip{c^L_a}{c^L_b}=-3/(16\pi)$.

Conclusion. Along $\varphi$ the Gram matrix of the ordered moments $v^\nu_a,v^\nu_b,v^\nu_e$ of
$A^\nu$ converges to that of $c^L_a,c^L_b,c^L_e$ (first step). So for some $\nu$ these three
moments are nonzero, hence moments of distinct cells, and satisfy both inequalities, against the
choice of $A^\nu$.
\end{proof}

\section{Sharp moment alignment}\label{sec:align}


This section fits a labelled propeller to the moments of a partition, with the sharp factor $5$
when at most three cells carry mass (\cref{lem:prescribed,lem:nullframe}) and, with an error that
tends to zero with the deficit, near optimality (\cref{prop:nearest}).

For a three-cell Gaussian partition of $\R^d$, $d\ge2$, whose moments form the rows of a matrix
$Y$, van Rijn aligns a regular three-sector moment matrix $Y_*$ with $Y$ by a singular value
decomposition and states $\nrm{Y-Y_*}_F^2\le18\bigl(\Cst-\nrm Y_F^2\bigr)$, an estimate that needs
no prescribed masses of the three cells \cite[``Regret from the first moment'', lines~54--67,
preceding (HM2)]{VRFirst}.

\begin{lemma}\label{lem:prescribed}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item Let $n\ge2$, let $b_0,b_1\in\R^n$ and $b_2=-b_0-b_1$, and suppose that
\[
\sum_{j\in\nset3}\abs{b_j}^2\le\frac{\phi(0)}2\bigl(\abs{b_0-b_1}+\abs{b_1-b_2}+\abs{b_2-b_0}\bigr).
\]
Then there is an orthonormal pair $(u,v)$ in $\R^n$ such that, with $e_j$ as in \cref{sec:defs},
\[
\sum_{j\in\nset3}\Bigl\lvert b_j-\frac{\sqrt3\,\phi(0)}2\,e_j\Bigr\rvert^2
\le5\Bigl(\Cst-\sum_{j\in\nset3}\abs{b_j}^2\Bigr).
\]
\item For every $n\ge2$ there are $b_0,b_1\in\R^n$ which, with $b_2=-b_0-b_1$, satisfy the
hypothesis of (i) and $\sum_j\abs{b_j}^2<\Cst$, and such that
\[
5\Bigl(\Cst-\sum_{j\in\nset3}\abs{b_j}^2\Bigr)\le
\sum_{j\in\nset3}\Bigl\lvert b_j-\frac{\sqrt3\,\phi(0)}2\,e_j\Bigr\rvert^2
\]
for every orthonormal pair $(u,v)$ in $\R^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $h=\phi(0)$, $\kappa=\sqrt3\,h/2$ and $q=\sum_j\abs{b_j}^2$; as $h^2=1/(2\pi)$, $3\kappa^2=\Cst$.
For an orthonormal pair $(u,v)$ we have $e_0=u$ and $e_{1,2}=-u/2\pm(\sqrt3/2)v$, so $\abs{e_j}=1$
and, since $b_2=-b_0-b_1$,
\[
\sum_j\abs{b_j-\kappa e_j}^2=q+3\kappa^2-2\kappa\bigl(\ip Pu+\ip Qv\bigr),\qquad
P=\tfrac32b_0,\quad Q=\tfrac{\sqrt3}2(b_0+2b_1).
\]

(i) Put $\alpha=\abs P^2$, $\beta=\abs Q^2$, $g=\ip PQ$, $\delta=\sqrt{\alpha\beta-g^2}$ (real by the Cauchy--Schwarz inequality) and
$N=\sqrt{\alpha+\beta+2\delta}$. We first choose an orthonormal pair with $\ip Pu+\ip Qv=N$. If
$\delta>0$, the vectors $u'=(\beta+\delta)P-gQ$ and $v'=(\alpha+\delta)Q-gP$ satisfy
$\abs{u'}^2=\abs{v'}^2=\delta^2N^2$, $\ip{u'}{v'}=0$ and $\ip P{u'}+\ip Q{v'}=\delta N^2$, by
$g^2=\alpha\beta-\delta^2$, so $(u,v)=(u',v')/(\delta N)$ works. If $\delta=0$, then $P$ and $Q$ are
linearly dependent, and as $n\ge2$ some unit vector $f$ is orthogonal to both. If $P=Q=0$, every
pair works; if $P=0\ne Q$, take $(u,v)=(f,Q/\abs Q)$. If $P\ne0$, then $Q=(g/\alpha)P$, and with
$p=\sqrt\alpha$ the vectors $u=(P-(g/p)f)/N$ and $v=(Q+pf)/N$ are orthonormal, because both
numerators have squared norm $\alpha+g^2/\alpha=\alpha+\beta=N^2$ and their inner product is
$g-g=0$, while $\ip Pu+\ip Qv=(\alpha+\beta)/N=N$.

For this pair the expansion gives $\sum_j\abs{b_j-\kappa e_j}^2=q+3\kappa^2-2\kappa N$. Expanding
$\alpha=\frac94\abs{b_0}^2$, $\beta=\frac34\abs{b_0+2b_1}^2$ and
$q=2(\abs{b_0}^2+\abs{b_1}^2+\ip{b_0}{b_1})$ gives $\alpha+\beta=\frac32q$, so it suffices to show
\[
2(\alpha+\beta)\le\kappa N+6\kappa^2,
\]
since then $q+3\kappa^2-2\kappa N\le q+15\kappa^2-6q=5(\Cst-q)$.

Put $A_0=(\alpha+\beta)/2$ and $B_0=\sqrt{(\alpha-\beta)^2+4g^2}/2$. Then $A_0^2-B_0^2=\delta^2$,
so $0\le B_0\le A_0$, and $s=\sqrt{A_0+B_0}$, $t=\sqrt{A_0-B_0}$, $w=\sqrt{A_0-B_0/2}$ satisfy
$0\le t\le s$, $st=\delta$, $s+t=N$ and $s^2+t^2=\alpha+\beta$. Let $x_0,x_1,x_2$ be $\sqrt3/2$
times $\abs{b_1-b_2}$, $\abs{b_0-b_1}$, $\abs{b_2-b_0}$. As $b_1-b_2=b_0+2b_1$,
$b_2-b_0=-(2b_0+b_1)$ and $g=\frac{3\sqrt3}4(\abs{b_0}^2+2\ip{b_0}{b_1})$,
\[
x_0^2=\beta,\qquad x_1^2=\frac{3\alpha+\beta}4-\frac{\sqrt3}2g,\qquad
x_2^2=\frac{3\alpha+\beta}4+\frac{\sqrt3}2g,
\]
and, multiplied by $\frac32$, the hypothesis reads $\alpha+\beta\le\kappa(x_0+x_1+x_2)$. The
squared coordinates of $x$ and $y=(s,w,w)$ have the same first two elementary symmetric
functions: $\sum_jx_j^2=3A_0=\sum_jy_j^2$ and
$\sum_{i<j}x_i^2x_j^2=3A_0^2-\frac34B_0^2=\sum_{i<j}y_i^2y_j^2$. With $K=A_0^3-\frac34A_0B_0^2-(x_0x_1x_2)^2$, a direct expansion gives
$32K=(\alpha-\beta)\bigl((\alpha-\beta)^2-12g^2\bigr)$ and
\[
\frac{B_0^6}{16}-K^2=\frac{(2g)^2\bigl(3(\alpha-\beta)^2-(2g)^2\bigr)^2}{1024}\ge0,
\]
so $-K\le B_0^3/4$ and $(x_0x_1x_2)^2\le A_0^3-\frac34A_0B_0^2+\frac14B_0^3
=(A_0+B_0)(A_0-B_0/2)^2=(sw^2)^2$, that is, $x_0x_1x_2\le sw^2$.

Let now $x,y$ be real triples with $y_i\ge0$, equal $E=\sum_ix_i^2=\sum_iy_i^2$, equal
$H=\sum_{i<j}x_i^2x_j^2=\sum_{i<j}y_i^2y_j^2$ and $r=x_0x_1x_2\le r'=y_0y_1y_2$; we show
$\sum_ix_i\le\sum_iy_i$. Let $\sigma=\sum_ix_i$, $\tau=\sum_iy_i$ and $p,p'$ be the second
elementary symmetric functions, so that $\sigma^2=E+2p$, $\tau^2=E+2p'$ and
$H=p^2-2\sigma r=p'^2-2\tau r'$. Suppose that $\sigma>\tau$. If $\tau=0$, then $y=0$, so $E=0$,
$x=0$ and $\sigma=0$, which is impossible. If $\tau>0$, then $E\le\tau^2<\sigma\tau<\sigma^2$
because $p'\ge0$, and
\[
2\sigma\tau(r-r')=\tau(p^2-H)-\sigma(p'^2-H)
=(\sigma-\tau)\Bigl(H+\tfrac14\bigl(\sigma\tau(\sigma^2+\sigma\tau+\tau^2-2E)-E^2\bigr)\Bigr)>0,
\]
since $H\ge0$, $\sigma^2+\sigma\tau+\tau^2-2E>E\ge0$ and $\sigma\tau>E$; this contradicts
$r\le r'$.

Applied to $x$ and $(s,w,w)$, this gives $x_0+x_1+x_2\le s+S$ with $S=2w$, where
$S^2=s^2+3t^2\ge s^2$. Both $S(3s-t)$ and $s(3s+t)$ are nonnegative, and
$s^2(3s+t)^2-S^2(3s-t)^2=3t(s-t)^2(4s-t)\ge0$, so $S(3s-t)\le s(3s+t)$; with $2S^2=2s^2+6t^2$
this gives
\[
(s+S)(s+2S-t)=3s^2+6t^2-st+S(3s-t)\le6(s^2+t^2).
\]
If $s=0$, then $\alpha=\beta=0$ and the claim is trivial. Otherwise $s+2S-t>0$, and
$s^2+t^2=\alpha+\beta\le\kappa(s+S)$ gives
$(s^2+t^2)(s+2S-t)\le\kappa(s+S)(s+2S-t)\le6\kappa(s^2+t^2)$, hence $s+2S-t\le6\kappa$ and
$2(\alpha+\beta)\le2\kappa(s+S)=\kappa(s+t)+\kappa(s+2S-t)\le\kappa N+6\kappa^2$.

(ii) Let $e\in\R^n$ be a unit vector, $b_0=he$ and $b_1=-he$, so $b_2=0$. The three distances are
$2h,h,h$, so the hypothesis of (i) holds with equality, and $q=2h^2=1/\pi<\Cst$. For every
orthonormal pair, $P=\frac32he$ and $Q=-\frac{\sqrt3}2he$, so
$\ip Pu+\ip Qv=h\ip e{\frac32u-\frac{\sqrt3}2v}\le\sqrt3\,h$, as the last vector has norm
$\sqrt3$. The expansion gives
$\sum_j\abs{b_j-\kappa e_j}^2\ge2h^2+3\kappa^2-2\sqrt3\,\kappa h
=\frac1\pi+\frac9{8\pi}-\frac3{2\pi}=\frac5{8\pi}=5(\Cst-q)$.
\end{proof}

\begin{corollary}\label{lem:nullframe}
Let $d\ge2$, $k\ge3$ and let $\sigma\colon\nset3\to\nset k$ be an injection. For a partition $A$
of $\R^d$ into $k$ cells and an orthonormal pair $(u,v)$ in $\R^d$ write $P=\Prop uv\sigma$ and
$\Ls0(x)=\sum_{m\in\nset k}\bigl(\ind{P_m}(x)-\ind{A_m}(x)\bigr)\ip{z_m(P)}x$.
\begin{enumerate}[label=(\roman*)]
\item If $\gam d(A_m)=0$ for every $m\notin\sigma(\nset3)$, then there is an orthonormal pair
$(u,v)$ in $\R^d$ with
\[
\nrm{Z_A-Z_P}^2\le5\bigl(\Cst-F(A)\bigr),\qquad\int\Ls0\,d\gam d\le3\bigl(\Cst-F(A)\bigr).
\]
\item There is a partition $A$ of $\R^d$ into $k$ cells with $A_m=\emptyset$ for every
$m\notin\sigma(\nset3)$ and $F(A)<\Cst$ such that for every orthonormal pair $(u,v)$ in $\R^d$
\[
5\bigl(\Cst-F(A)\bigr)\le\nrm{Z_A-Z_P}^2,\qquad3\bigl(\Cst-F(A)\bigr)\le\int\Ls0\,d\gam d.
\]
\end{enumerate}
\end{corollary}

\begin{proof}
By definition $P_m=\emptyset$ for $m\notin\sigma(\nset3)$, and by \cref{lem:facts}\,(ii) $F(P)=\Cst$ and
$z_{\sigma(j)}(P)=\frac{\sqrt3\,\phi(0)}2e_j$; so for every family $A$ whose moments off
$\sigma(\nset3)$ vanish, $\nrm{Z_A-Z_P}^2$ and $F(A)$ are the two sums of \cref{lem:prescribed} for
$b_j=z_{\sigma(j)}(A)$. For every partition $A$, $\int\Ls0\,d\gam d=\sum_m\ip{z_m(P)}{z_m(P)-z_m(A)}$,
and summing $\abs{z_m(A)}^2-\abs{z_m(P)}^2=\abs{z_m(A)-z_m(P)}^2-2\ip{z_m(P)}{z_m(P)-z_m(A)}$
over $m$ gives
\[
2\int\Ls0\,d\gam d=\Cst-F(A)+\nrm{Z_A-Z_P}^2,
\]
so in (i) and (ii) the bound for $\int\Ls0$ follows from the bound for $\nrm{Z_A-Z_P}^2$.

(i) Null cells have moment $0$, and almost every point lies in exactly one cell and in no null
cell, so $(A_{\sigma(j)})_{j\in\nset3}$ is a partition of $\R^d$. Its moments $b_j$ satisfy
$b_2=-b_0-b_1$ and, by \cref{lem:facts}\,(i) with $w=b$ and the value of $W$ for three scores in
\cref{lem:perimeter}\,(i), the hypothesis of \cref{lem:prescribed}\,(i), which yields $(u,v)$.

(ii) Let $e\in\R^d$ be a unit vector, $H=\{x:\ip ex>0\}$, $A_{\sigma(0)}=H$,
$A_{\sigma(1)}=\R^d\setminus H$ and $A_m=\emptyset$ otherwise. As in the proof of
\cref{thm:B}\,(2), $\ip e{z(H)}=\phi(0)\ge\abs{z(H)}$, so $z(H)=\phi(0)e$ and
$z(\R^d\setminus H)=-\phi(0)e$. These are the moments $b_0,b_1,b_2$ of the proof of
\cref{lem:prescribed}\,(ii), which gives $F(A)=1/\pi<\Cst$ and the first inequality for every
orthonormal pair.
\end{proof}

\begin{proposition}\label{prop:nearest}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item For $n\ge2$, $k\ge3$ and $\zeta_m\in\R^n$, $m\in\nset k$, some labelled propeller $P$ with $k$
cells minimises $\sum_m\abs{\zeta_m-z_m(P)}^2$ over all labelled propellers with $k$ cells.
\item For every $\varepsilon>0$ there is $\delta>0$ such that for all $n,k\in\N$ and every partition
$A$ of $\R^n$ with $k$ cells, if $n\ge2$ and $F(A)\ge\Cst-\delta$, then there are an orthonormal
pair $(u,v)$ and an injection $\sigma$ with $\nrm{Z_A-Z_{\Prop uv\sigma}}^2\le\varepsilon$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The orthonormal pairs form a nonempty compact set on which, by \cref{lem:facts}\,(ii), the
moments of $\Prop uv\sigma$ are continuous; minimise for each of the finitely many $\sigma$ and
then over $\sigma$.

(2) Put $t=\min(1,\varepsilon/33)$ and take $\delta$ from \cref{prop:concentration} with
$\eta=t^2$; it gives distinct $a,b,e$ with $F_3=\abs{z_a}^2+\abs{z_b}^2+\abs{z_e}^2\ge\Cst-t^2$. By
\cref{lem:facts}\,(iii) for $A$ and for the four cells obtained by merging all others,
$w=z_a+z_b+z_e$ has $F_3+\abs w^2\le\Cst$, so $\abs w\le t$, $\abs{z_a}\le1$, and the other squared
moments sum to at most $t^2$. Merging all cells but $A_b,A_e$ gives three cells with
moments $z_a-w$, $z_b$, $z_e$ and deficit at most $t^2+2t\le3t$, since
$\abs{z_a-w}^2\ge\abs{z_a}^2-2t$; \cref{lem:prescribed}\,(i) applies to them as in the proof of
\cref{lem:nullframe}\,(i) and bounds their error by $5\cdot3t$. Replacing $z_a-w$ by $z_a$ at most
doubles this error and adds at most $2\abs w^2\le2t^2$, and the discarded rows cost at most $t^2$,
so by \cref{lem:facts}\,(ii), for $\sigma=(a,b,e)$, the total is at most
$30t+3t^2\le33t\le\varepsilon$.
\end{proof}

\section{Uniform kernel stability, reduction and sharpness}\label{sec:uniform}


We prove \cref{thm:uniform}\,(ii) to (iv); (i) follows from \cref{thm:C} at the end of
\cref{sec:finish}, where \cref{thm:A} is proved as well. We use the notation of
\cref{sec:intro,sec:defs,sec:triple}. For a real $k\times k$
matrix $B$ and $\varepsilon\in\R$ we write $\mathcal E_\varepsilon(B)$ for the condition
$\abs{B_{ij}-\delta_{ij}}\le\varepsilon$ for all $i,j$, and for a partition $A$ we put
$\Delta=M(B)-F_B(A)$. For an injection $\sigma\colon\nset3\to\nset k$ let
$B_\sigma=(B_{\sigma(i)\sigma(j)})_{i,j\in\nset3}$ and $A\circ\sigma=(A_{\sigma(j)})_{j\in\nset3}$. For
families $x,y\colon\nset k\to\R^n$ we use the pairing $[x,y]_B=\sum_{i,j}B_{ij}\ip{x_i}{y_j}$ of
\cref{sec:triple} with $\nset k$ in place of $\nset3$, so that $F_B(A)=[Z_A,Z_A]_B$; if $B\succeq0$,
then $[x,x]_B\ge0$ for every $x$, by applying $B\succeq0$ in each coordinate of $\R^n$.

Two elementary facts are used below. First, all real numbers $t_1,t_2,t_3$ satisfy
$\frac16\bigl(\abs{t_1}+\abs{t_2}+\abs{t_3}-3\abs{t_1+t_2+t_3}\bigr)\le\max(t_1,t_2,t_3)$. Second, if
$b_1,b_2\in\R^n$ have $G=\abs{b_1}^2\abs{b_2}^2-\ip{b_1}{b_2}^2>0$ and $r\ge0$, then
$\gam n\{x:\ip{b_1}x^2+\ip{b_2}x^2\le r^2\}\le2r^2/(\pi\sqrt G)$: writing $b_1=\abs{b_1}f_1$ and
$b_2=\ip{f_1}{b_2}f_1+\beta f_2$ with $(f_1,f_2)$ orthonormal, $\beta\ge0$ and $\abs{b_1}\beta=\sqrt G$,
the set lies over a parallelogram of area $4r^2/\sqrt G$ in the coordinates
$(\ip{f_1}x,\ip{f_2}x)$, whose law is $\gam2$ with density at most $1/(2\pi)$.

\paragraph{Three labels.} Let $B$ be a real $3\times3$ matrix with $B\succeq0$ and
$\mathcal E_{2^{-10}}(B)$, and use $s_m$, $h_m$, $\Dsc$, $\lambda_{ij}$ and $a=\phi(0)/2$ of
\cref{sec:triple}. By \eqref{eq:sij} every $s_m$ lies in $[2-4/1024,\,2+4/1024]$, hence every
$h_m=S-2s_m$ lies in $[2-12/1024,\,2+12/1024]$ and $\Dsc=h_1h_2+h_2h_3+h_3h_1\in[11.85,\,12.15]$.
Since $\phi(0)^2=1/(2\pi)$ gives $0.3984\le\phi(0)\le0.3991$, the weights $\lambda_{ij}=2h_m/\Dsc$
satisfy $0.327\le\lambda_{ij}\le0.34$, and the \emph{target lengths} $r^*_{ij}=a/\lambda_{ij}$
satisfy $0.58\le r^*_{ij}\le0.62$. In particular every $s_m$ lies in $[12/7,16/7]$, so $B$ satisfies
\eqref{eq:H} by \cref{thm:B}\,(1). For a partition $A$ of $\R^n$ into three cells let
$y_i=\sum_\ell B_{i\ell}z_\ell$ and $r_{ij}=\abs{y_i-y_j}$. The gap identity in the proof of \cref{thm:B}\,(2),
which rests on \eqref{eq:tri}, \cref{lem:perimeter} and \cref{lem:facts}\,(i), reads
\begin{equation}\label{eq:triloss}
\tri{s_1}{s_2}{s_3}-F_B(A)=\sum_{ij}\lambda_{ij}\bigl(r_{ij}-r^*_{ij}\bigr)^2+2\Psi,\qquad
\Psi=W(y)-F_B(A)\ge0 .
\end{equation}
Let $n\ge2$. As $0.58+0.58>0.62$, the target lengths satisfy strict triangle inequalities, so there
are points $w_0,w_1,w_2\in\R^n$ with $\abs{w_i-w_j}=r^*_{ij}$; they are distinct, so
$\Cell(w,\nset3)$ is a partition by \cref{lem:facts}\,(i), and the attainment argument in the proof of
\cref{thm:B}\,(2), applied to $w/a$, which has the same score cells, gives
$F_B(\Cell(w,\nset3))=\tri{s_1}{s_2}{s_3}$. Every partition into three cells is a partition on
$\nset3$. Hence $C_{\nset3}(B)=\tri{s_1}{s_2}{s_3}$, and this value is attained by the closed score
cells of every triangle $w$ with $\abs{w_i-w_j}=r^*_{ij}$.

\begin{proof}[Proof of \cref{thm:uniform}\,(iii) for $k=3$ and $\sigma$ the identity]
Let $A$ be a partition of $\R^n$ into three cells, let $y$, $r_{ij}$, $r^*_{ij}$ and $\Psi$
be as above, $g=C_{\nset3}(B)-F_B(A)$, $\rho=\max_{ij}\abs{r_{ij}-r^*_{ij}}$ and
$D'=D_{B,\nset3}(A)$. By \eqref{eq:triloss}, $0.327\rho^2\le g$ and $2\Psi\le g$. Comparing with a
partition that attains $C_{\nset3}(B)$ gives $0\le D'\le\sum_i\gam n(A_i)=1$. If $\rho>1/64$, then
$g\ge0.327/4096>2^{-14}\ge2^{-14}D'^2$. Assume from now on that $\rho\le1/64$, so that every
$r_{ij}$ lies in $[0.56,0.64]$.

Alignment. Let $f_1=(y_1-y_0)/r_{01}$ and choose, as $n\ge2$, a unit vector $f_2\perp f_1$ with
$y_2-y_0=pf_1+qf_2$ and $q\ge0$, so that $p=(r_{01}^2+r_{02}^2-r_{12}^2)/(2r_{01})$ is the foot and
$q$ the height. Let $p'$ and $q'\ge0$ be the foot and height formed from the target lengths, and
$y'_0=y_0$, $y'_1=y_0+r^*_{01}f_1$, $y'_2=y_0+p'f_1+q'f_2$, a triangle with the target side
lengths. On the ranges above, $\abs{p-p'}\le3.5\rho$, and then $\abs p\le0.41$,
$0.2486\le p'\le0.3515$ and $q'\ge0.46$ give $\abs{q-q'}\le9\rho$. Hence
\[
\abs{(y_1-y_0)-(y'_1-y'_0)}\le\rho,\qquad\abs{(y_2-y_0)-(y'_2-y'_0)}\le10\rho,\qquad
\abs{(y_2-y_1)-(y'_2-y'_1)}\le11\rho .
\]

Misassigned points. Let $\eta_i(x)=\max_j\ip{y_j}x-\ip{y_i}x\ge0$. By the three-label paragraph,
$P'=\Cell(y',\nset3)$ attains $C_{\nset3}(B)$, so $D'\le\sum_i\gam n(A_i\setminus P'_i)$. If
$x\in A_i\setminus P'_i$, then $\ip{y'_j-y'_i}x>0$ for some $j$, and either $\eta_i(x)>0$ or $x$
lies in the wedge $W_{ij}=\{x:\ip{y'_j-y'_i}x>0\ge\ip{y_j-y_i}x\}$. Therefore
$D'\le m+\sum_{i\ne j}\gam n(W_{ij})$ with $m=\sum_i\gam n(A_i\cap\{\eta_i>0\})$.

Wedge bound. Let $u,u'\in\R^n$ with $\delta=\abs{u-u'}<\abs{u'}$. Then
$\gam n\{x:\ip{u'}x>0\ge\ip ux\}\le\delta/(\pi(\abs{u'}-\delta))$. Indeed, writing
$u=\alpha u'/\abs{u'}+h$ with $h\perp u'$, so that $\alpha\ge\abs{u'}-\delta>0$ and $\abs h\le\delta$,
the event lies in $\{0<X\le t\abs Y\}$ for independent standard normal variables $X$, $Y$ and
$t=\delta/(\abs{u'}-\delta)$, which has mass at most $\phi(0)t\,\E\abs Y=t/\pi$. For $u=y_j-y_i$
and $u'=y'_j-y'_i$ we have $\abs{u'}\ge0.58$ and $\delta\le K\rho\le K/64$ with $K=1$, $10$, $11$
for the pairs $\{0,1\}$, $\{0,2\}$, $\{1,2\}$, and summing over both orientations of each pair gives
$\sum_{i\ne j}\gam n(W_{ij})\le33.54\rho$.

Strip bound. Let $b=2\phi(0)\sum_{i<j}1/r_{ij}$, so $b\le2\cdot0.3991\cdot3/0.56\le4.28$, and let
$t>0$. A point with $0<\eta_i(x)\le t$ lies in one of the three strips
$\{x:\abs{\ip{y_j-y_\ell}x}\le t\}$. Projecting onto the unit vector $(y_j-y_\ell)/r_{j\ell}$ gives a
standard normal variable, so such a strip has half-width $t/r_{j\ell}$ and Gaussian mass at most
$2\phi(0)t/r_{j\ell}$; summing over the three unoriented edges gives $bt$. Hence
$\gam n(A_i\cap\{\eta_i>0\})\le t^{-1}\int_{A_i}\eta_i\,d\gam n+bt$. By \cref{lem:facts}\,(i) and
the identity before \cref{lem:perimeter},
$\sum_i\int_{A_i}\eta_i\,d\gam n=W(y)-F_B(A)=\Psi$. Summing over $i$ gives
$tm\le\Psi+3bt^2$, and $t=m/(6b)$ gives $m^2\le12b\Psi\le51.36\Psi$ (the case $m=0$ is
trivial).

Conclusion. With $(x+y)^2\le2x^2+2y^2$,
\[
D'^2\le(m+33.54\rho)^2\le102.72\Psi+2250\rho^2\le\Bigl(51.36+\frac{2250}{0.327}\Bigr)g
\le6933g\le2^{14}g. \qedhere
\]
\end{proof}

\paragraph{Restriction and lifting.}

\begin{lemma}\label{lem:lift}
Let $\sigma\colon\nset3\to\nset k$ be an injection, $J=\sigma(\nset3)$ and $B$ a real $k\times k$
matrix.
\begin{enumerate}[label=(\roman*)]
\item If $A$ is a family of $k$ subsets of $\R^n$ with $A_m=\emptyset$ for every $m\notin J$, then
$F_B(A)=F_{B_\sigma}(A\circ\sigma)$; if moreover $n\ge2$, $B\succeq0$ and $\mathcal E_{2^{-10}}(B)$, then
$D_{B,J}(A)\le D_{B_\sigma,\nset3}(A\circ\sigma)$, with equality if $A$ is a partition of $\R^n$ on
$J$.
\item If some partition $P$ of $\R^n$ on $J$ has $F_B(P)=C_J(B)$, and $A$, $A'$ are families of $k$
subsets of $\R^n$ with $A_i\subseteq A'_i$ for every $i\in J$ and $A'_m=\emptyset$ for every
$m\notin J$, then $D_{B,J}(A)\le D_{B,J}(A')+\mu_J(A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The moments $z(A_m)$, $m\notin J$, vanish, so $F_B(A)$ keeps only the terms with both labels in
$J$, which are those of $F_{B_\sigma}(A\circ\sigma)$. The map $P\mapsto P\circ\sigma$ is a bijection
from the partitions on $J$ onto the partitions into three cells, inverse to the lift with cells $Q_j$
at $\sigma(j)$ and empty cells off $J$, and it preserves the value and $\sum_i\gam n(A_i\setminus P_i)$
for $A$ empty off $J$; so $C_J(B)=C_{\nset3}(B_\sigma)$, the attaining partitions correspond (those of
$B_\sigma$ exist by the three-label paragraph, as $B_\sigma\succeq0$ and $\mathcal E_{2^{-10}}(B_\sigma)$), and
taking infima gives the inequality, with equality if $A$ is a partition on $J$. (ii) For $P$ on $J$ with
$F_B(P)=C_J(B)$, $P_m=A'_m=\emptyset$ off $J$ gives $\sum_i\gam n(A_i\setminus P_i)\le\sum_i\gam n(A'_i\setminus P_i)+\mu_J(A)$; take
infima over the nonempty set of such $P$.
\end{proof}

Let $n\ge2$, let $B$ be a real $k\times k$ matrix with $B\succeq0$ and $\mathcal E_{2^{-10}}(B)$, and let
$\sigma\colon\nset3\to\nset k$ be an injection with $J=\sigma(\nset3)$. By the proof of
\cref{lem:lift}\,(i) and the three-label paragraph applied to $B_\sigma$, $C_J(B)=C_{\nset3}(B_\sigma)$
and some partition of $\R^n$ on $J$ attains $C_J(B)$.

\begin{proof}[Proof of \cref{thm:uniform}\,(iii)]
Let $A$ be a partition of $\R^n$ on $J$. Then $A\circ\sigma$ is a partition into three cells, and
\cref{lem:lift}\,(i), the preceding paragraph and the case already proved, applied to $B_\sigma$, give
$2^{-14}D_{B,J}(A)^2\le2^{-14}D_{B_\sigma,\nset3}(A\circ\sigma)^2\le C_{\nset3}(B_\sigma)-F_{B_\sigma}(A\circ\sigma)=C_J(B)-F_B(A)$.
\end{proof}

\paragraph{Reassignment of outside cells.}

\begin{lemma}\label{lem:reassign}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item Let $E\subseteq\R^n$ with $p=\gam n(E)>0$. For every $v\in\R^n$,
$\int_E\ip vx^2\,d\gam n(x)\le4p\bigl(\log(1/p)+0.35\bigr)\abs v^2$.
\item Let $B$ be a real $k\times k$ matrix with $B\succeq0$, $E\subseteq\R^n$ measurable with
$p=\gam n(E)>0$, and $c_i\colon\R^n\to\R$, $i\in\nset k$, measurable functions with
$\abs{c_i(x)}\le K$ for all $i$ and $x$ for some $K\in\R$, $c_i(x)=0$ for all $i$ and $x\notin E$,
and $\sum_{i,j}B_{ij}c_i(x)c_j(x)\le R^2$ for almost every $x$. Then
$\zeta_i=\int c_i(x)\,x\,d\gam n(x)$ satisfies
$[\zeta,\zeta]_B\le4p\bigl(\log(1/p)+0.35\bigr)R^2p$.
\item Let $B$ be a real $k\times k$ matrix with $B\succeq0$ and $\mathcal E_\varepsilon(B)$ for some
$\varepsilon\le2^{-10}$, $A$ a partition of $\R^n$ into $k$ cells, $\sigma\colon\nset3\to\nset k$
an injection, $J=\sigma(\nset3)$, $E=\bigcup_{\ell\notin J}A_\ell$ and $a_j=z_{\sigma(j)}+z(E)/3$ for
$j\in\nset3$. If $\abs{a_0}^2\abs{a_1}^2-\ip{a_0}{a_1}^2\ge1/100$ and $\mu_J(A)\le2^{-33}$, there is a
partition $A'$ of $\R^n$ on $J$ with $A_i\subseteq A'_i$ for every $i\in J$ and
$\mu_J(A)^{3/2}/32\le F_B(A')-F_B(A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) It suffices to take $\abs v=1$, the case $v=0$ being trivial. Then $X=\ip vx$ is a standard
normal variable and $\int e^{X^2/4}\,d\gam n=\int\phi(t)e^{t^2/4}\,dt=\sqrt2$. With
$c=\log(\sqrt2/p)$, the inequality $e^t\ge1+t$ at $t=X^2/4-c$ gives
$X^2/4\le e^{-c}e^{X^2/4}+c-1$. Integrating over $E$, where the restricted measure has total mass
$p$, and using $\int_Ee^{X^2/4}\le\sqrt2$ gives $\frac14\int_EX^2\le e^{-c}\sqrt2+(c-1)p=cp$, that
is, $\int_EX^2\le4p\log(\sqrt2/p)$; finally $\log\sqrt2\le0.35$.

(ii) Put $K_p=4p(\log(1/p)+0.35)$, which is positive. Let $f$ be a bounded measurable function
vanishing off $E$ and $v=\int f(x)\,x\,d\gam n(x)$. Then
$\abs v^2=\int_Ef\ip vx\le\int_E\bigl(\tfrac{K_p}2f^2+\tfrac1{2K_p}\ip vx^2\bigr)
\le\tfrac{K_p}2\int f^2+\tfrac12\abs v^2$ by (i), so $\abs v^2\le K_p\int f^2$; the products are
integrable by boundedness and the Gaussian moments. Factor $B=X^\top X$ with a real matrix $X$ and
apply this to $f_c=\sum_iX_{ci}c_i$: then
$[\zeta,\zeta]_B=\sum_c\abs{\int f_c(x)\,x\,d\gam n}^2\le K_p\int\sum_{i,j}B_{ij}c_ic_j\,d\gam n\le
K_pR^2p$, because the last integrand vanishes off $E$ and is at most $R^2$ almost everywhere.

(iii) Write $\mu=\mu_J(A)$, so that $\gam n(E)=\mu$ and $a_0+a_1+a_2=0$ by \cref{lem:facts}\,(i).
Let $Z^0$ be the family with
$Z^0_{\sigma(j)}=a_j$ and $Z^0_m=0$ for $m\notin J$, and let $w_i=\sum_jB_{\sigma(j)i}a_j$ for
$i\in\nset k$. Let $R_j$ be the set of $x$ with $\ip{w_{\sigma(m)}}x\le\ip{w_{\sigma(j)}}x$ for all
$m$ and $\ip{w_{\sigma(m)}}x<\ip{w_{\sigma(j)}}x$ for all $m<j$, the first winner among the three
scores; these finitely many weak and strict comparisons make $R_0,R_1,R_2$ measurable, and every $x$
lies in exactly one of them. Put $A'_{\sigma(j)}=A_{\sigma(j)}\cup(E\cap R_j)$ and
$A'_m=\emptyset$ for $m\notin J$. Almost every point lies in exactly one $A_i$; if $i\in J$ it lies
in $A'_i$ only, and if $i\notin J$ it lies in $E$ and in exactly one $E\cap R_j$. So $A'$ is a
partition on $J$ with $A_i\subseteq A'_i$ for $i\in J$, and it differs from $A$ only on $E$. If
$\mu=0$, all moments agree and the claim holds. Let now $\mu>0$ and $\beta=\mu^{1/8}$, so that
$0<\beta\le1/16$ and $\mu^{3/2}=\beta^{12}$.

Quadratic error. Let $c_i=-\ind E/3$ for $i\in J$ and $c_i=\ind{A_i}$ for $i\notin J$, and
$\zeta_i=\int c_i(x)\,x\,d\gam n(x)$. Then $Z_A=Z^0+\zeta$. Almost every $x\in E$ lies in exactly one
$A_\ell$, $\ell\notin J$, so the vector $c(x)$ has three entries $-1/3$ and one entry $1$, with
$\sum_ic_i^2=4/3$ and $\sum_i\abs{c_i}=2$, while $c(x)=0$ off $E$. By $\mathcal E_\varepsilon(B)$,
$\sum_{i,j}B_{ij}c_ic_j\le\sum_ic_i^2+\varepsilon(\sum_i\abs{c_i})^2\le4/3+4\cdot2^{-10}\le1.16^2$,
and (ii) with $K=1$ and $R=1.16$ gives $[\zeta,\zeta]_B\le4\mu(\log(1/\mu)+0.35)\,1.16^2\mu$. For
$V=Z_{A'}-Z_A$, the symmetry of $B$ and $[\zeta+V,\zeta+V]_B\ge0$ give
\[
F_B(A')-F_B(A)=[Z^0+\zeta+V,Z^0+\zeta+V]_B-[Z^0+\zeta,Z^0+\zeta]_B\ge2[Z^0,V]_B-[\zeta,\zeta]_B .
\]

Linear gain. Since $Z^0$ vanishes off $J$, $[Z^0,V]_B=\sum_i\ip{w_i}{V_i}$. For almost every
$x\in E$ with $x\in A_\ell$, $\ell\notin J$, and $x\in R_m$, the indicator vector of $A'$ minus that of
$A$ is $+1$ at $\sigma(m)$ and $-1$ at $\ell$, so
$[Z^0,V]_B=\int_E\bigl(\ip{w_{\sigma(m)}}x-\ip{w_\ell}x\bigr)\,d\gam n(x)$ with $m$ and $\ell$ depending on
$x$. Let $Y=\sum_j\abs{\ip{a_j}x}$. By $\mathcal E_\varepsilon(B)$, every score differs from the score of the
identity matrix by at most $\varepsilon Y$: $\ip{w_{\sigma(j)}}x\ge\ip{a_j}x-\varepsilon Y$ for every
$j$ and $\ip{w_\ell}x\le\varepsilon Y$ for $\ell\notin J$. As $x\in R_m$ and $\sum_j\ip{a_j}x=0$, the
first elementary fact at $t_j=\ip{a_j}x$ gives
$\ip{w_{\sigma(m)}}x\ge\max_j\ip{a_j}x-\varepsilon Y\ge Y/6-\varepsilon Y$, so the integrand is at
least $(1/6-2\varepsilon)Y$. Since $\{Y\le r\}\subseteq\{\ip{a_0}x^2+\ip{a_1}x^2\le r^2\}$, the
second elementary fact with $b_1=a_0$ and $b_2=a_1$ gives
$\gam n\{Y\le r\}\le2r^2/(\pi\sqrt{1/100})\le7r^2$; with $r=\beta^4/4$,
$\int_EY\,d\gam n\ge r(\beta^8-7r^2)=\frac9{64}\beta^{12}$.

Balance. Using $\log(1/\beta^8)\le8/\beta$, $\beta\le1/16$ and $\varepsilon\le2^{-10}$,
\[
\frac{F_B(A')-F_B(A)}{\beta^{12}}\ge2\Bigl(\frac16-\frac2{1024}\Bigr)\frac9{64}
-4\cdot1.16^2\bigl(8\beta^3+0.35\beta^4\bigr)\ge0.0463-0.0106\ge\frac1{32}. \qedhere
\]
\end{proof}

Centring the three retained moments separates the linear advantage of assigning an outside point
to a winning score from a quadratic error supported entirely on the outside set: in the proof of
(iii) the former is at least $2(1/6-2\varepsilon)\frac9{64}\mu^{3/2}$ and the latter at most
$4\cdot1.16^2\mu^2(\log(1/\mu)+0.35)$. The shift by $z(E)/3$ makes $a_0+a_1+a_2=0$, so that the
winning score is at least $Y/6$, and makes $Z_A-Z^0$ a moment family of bounded functions supported
on $E$, to which (ii) applies.

\begin{proof}[Proof of \cref{thm:uniform}\,(ii)]
Let $c_4$ be as in (ii), $\varepsilon=\min(2^{-10},c_4^2/2^{144})$,
$c=\min(2^{-15},c_4/2^{71})$, $k\ge3$, $n\ge2$, $B\succeq0$ with $\mathcal E_\varepsilon(B)$ and $A$ a
partition of $\R^n$ into $k$ cells. Then $0<\varepsilon\le2^{-10}$ and
$\sqrt\varepsilon\le\min(2^{-5},c_4/2^{72})$. We first find one set $J$ of three labels with
$c(g_J+D_{B,J}(A)^2+\mu_J(A)^{3/2})\le\Delta$.

Bounds on the value. For every partition $A'$ of $\R^n$ into $k$ cells, \cref{lem:comparison}\,(ii)
with $t=\sqrt\varepsilon$ gives $\abs{F_B(A')-F(A')}\le\sqrt\varepsilon+(1+\varepsilon)\varepsilon
\le4\sqrt\varepsilon$. With \cref{lem:facts}\,(iii), $F_B(A')\le\Cst+4\sqrt\varepsilon\le1$, since
$\Cst\le0.36$ and $4\sqrt\varepsilon\le1/8$; so $M(B)$ is a real number with $F_B(A')\le M(B)\le1$
for every such $A'$, and $C_J(B)\le M(B)$ whenever $C_J(B)$ is attained. A labelled propeller $P$,
which exists as $n\ge2$ and $k\ge3$, has $F(P)=\Cst$ by \cref{lem:facts}\,(ii), so
$M(B)\ge\Cst-4\sqrt\varepsilon$. As $B\succeq0$, $F_B\ge0$.

Far from the maximum. Suppose $\Delta>c_4/2^{69}$, and let $J=\{0,1,2\}$. By the paragraph after
\cref{lem:lift} some partition $P$ on $J$ attains $C_J(B)$, so $0\le C_J(B)$ and
$0\le g_J\le M(B)\le1$; comparing with $P$ gives $0\le D_{B,J}(A)\le1$, and $0\le\mu_J(A)\le1$ by
\cref{lem:facts}\,(i). The bracket is therefore at most $3$, and
$3c\le3c_4/2^{71}<c_4/2^{69}<\Delta$.

Near the maximum. Suppose $\Delta\le c_4/2^{69}$. Then
$F(A)\ge F_B(A)-4\sqrt\varepsilon=M(B)-\Delta-4\sqrt\varepsilon\ge\Cst-\Delta-8\sqrt\varepsilon$, and
the hypothesis on $c_4$ gives
$c_4D(A)^2\le\Cst-F(A)\le c_4/2^{69}+8c_4/2^{72}=c_4/2^{68}<c_4/2^{66}$, so $D(A)<2^{-33}$.

Locating three labels. As the infima defining $D(A)$ run over nonempty sets, there is a labelled
propeller $P=\Prop uv\sigma$ with $\sum_i\gam n(A_i\setminus P_i)<2^{-33}$. Let $J=\sigma(\nset3)$
and $E=\bigcup_{\ell\notin J}A_\ell$. As $P_m=\emptyset$ for $m\notin J$, $\mu_J(A)<2^{-33}$. Almost every
point of $P_m\setminus A_m$ lies in some $A_i\setminus P_i$ with $i\ne m$, so
$\gam n(P_m\setminus A_m)<2^{-33}$ as well. For a measurable set $S$ with $\gam n(S)\le2^{-32}$,
\cref{lem:tail}\,(i) and $H_8\le5^8$ give $\abs{z(S)}\le5\,\gam n(S)^{7/8}\le5/2^{28}$. Subtracting
the moments of $P_{\sigma(j)}\setminus A_{\sigma(j)}$ from those of $A_{\sigma(j)}\setminus P_{\sigma(j)}$
and using $z_{\sigma(j)}(P)=\kappa e_j$ with $\kappa=\sqrt3\,\phi(0)/2$ (\cref{lem:facts}\,(ii))
gives $\abs{z_{\sigma(j)}-\kappa e_j}\le10/2^{28}$, and $\abs{z(E)}\le5/2^{28}$, so
$a_j=z_{\sigma(j)}+z(E)/3$ satisfies $\abs{a_j-\kappa e_j}\le2^{-20}$. Since
$\kappa^2=3/(8\pi)\in[0.119,0.1195]$, $\kappa\le0.35$ and $\ip{e_0}{e_1}=-1/2$, expanding gives
$\abs{a_j}^2\ge\kappa^2-2^{-19}$ for $j=0,1$ and $\abs{\ip{a_0}{a_1}}\le\kappa^2/2+2^{-19}$, hence
\[
\abs{a_0}^2\abs{a_1}^2-\ip{a_0}{a_1}^2\ge\bigl(\kappa^2/2-2^{-18}\bigr)\tfrac32\kappa^2>1/100 .
\]

Reassignment and the fixed triple. By \cref{lem:reassign}\,(iii) there is a partition $A'$ on $J$
with $A_i\subseteq A'_i$ for $i\in J$ and $\mu^{3/2}/32\le F_B(A')-F_B(A)$, where $\mu=\mu_J(A)$,
and \cref{thm:uniform}\,(iii) gives $2^{-14}D_{B,J}(A')^2\le C_J(B)-F_B(A')$.

Splitting. The exact decomposition
\[
\Delta=g_J+\bigl(C_J(B)-F_B(A')\bigr)+\bigl(F_B(A')-F_B(A)\bigr)
\ge g_J+2^{-14}D_{B,J}(A')^2+\mu^{3/2}/32
\]
holds with $g_J\ge0$. By \cref{lem:lift}\,(ii), $D_{B,J}(A)\le D_{B,J}(A')+\mu$, so
$D_{B,J}(A)^2\le2D_{B,J}(A')^2+2\mu^2$, and $\mu\le2^{-32}$ gives
$\mu^2=\mu^{1/2}\mu^{3/2}\le2^{-16}\mu^{3/2}$. As $c\le2^{-15}$,
\[
c\bigl(g_J+D_{B,J}(A)^2+\mu^{3/2}\bigr)\le2^{-15}g_J+2^{-14}D_{B,J}(A')^2+(2^{-30}+2^{-15})\mu^{3/2}
\le\Delta .
\]

Minimising over triples. By the paragraph after \cref{lem:lift}, every $J'\subseteq\nset k$ with
$\abs{J'}=3$ carries a partition $P$ on $J'$ with $F_B(P)=C_{J'}(B)$. On this finite nonempty
family the bracket is least at some $J_0$, and as $c\ge0$, $c$ times it at $J_0$ is at most $\Delta$.
\end{proof}

\begin{proof}[Proof of \cref{thm:uniform}\,(iv)]
Let $a_1,a_2,a_3>0$ and suppose that $\varepsilon>0$ and $c>0$ have the stated property. In each of
the three cases below we give a real $4\times4$ matrix $B\succeq0$ with $\mathcal E_\varepsilon(B)$ and a
partition $A$ of $\R^2$ into four cells such that
$\Delta<c\bigl(g_J^{a_1}+D_{B,J}(A)^{a_2}+\mu_J(A)^{a_3}\bigr)$ for every $J\subseteq\nset4$ with
$\abs J=3$, which contradicts the property at $(k,n)=(4,2)$. In all cases $F_B$ is bounded above,
so $g_J\ge0$, as partitions on $J$ are partitions, and $D_{B,J}(A),\mu_J(A)\ge0$; it therefore
suffices to bound one of the three terms from below for each $J$. Let $J_0=\{0,1,2\}$ in the second
and third case and $J_0=\{0,1,3\}$ in the first. We use the following facts. If $J\ne J_0$ and
$\abs J=3$, then some $m\in J_0$ is not in $J$, and $\mu_J(A)\ge\gam2(A_m)$. For measurable $E$,
$\abs{z(E)}^2\le\gam2(E)$ by the Cauchy--Schwarz inequality applied to $\ip{z(E)/\abs{z(E)}}x$.
For $C>0$, $b>a$ and $0<x<C^{1/(b-a)}$ we have $x^b<Cx^a$. For $B=I$, $F\le\Cst$ by
\cref{lem:facts}\,(iii), with equality for the propeller lifted onto any triple, so
$M(I)=C_J(I)=\Cst$ for every $J$ with $\abs J=3$; and a partition on $J$ with $F(P)=\Cst$ agrees
almost everywhere with a labelled propeller by \cref{lem:facts}\,(iii), so each of its cells has
mass at most $1/3$ by \cref{lem:facts}\,(ii).

Triple gap, $a_1<1$. Let $\tau=\min(\varepsilon,2^{-10},c^{1/(1-a_1)},c(1/32)^{a_3})$ and
$B=\diag(1,1,1,1-\tau)$, which satisfies $B\succeq0$ and $\mathcal E_\tau(B)$, hence $\mathcal E_\varepsilon(B)$. Here
$F_B(A')=F(A')-\tau\abs{z_3(A')}^2\le\Cst$, with equality for the propeller on $\{0,1,2\}$, so
$M(B)=\Cst$. On $J_0=\{0,1,3\}$ the submatrix is $\diag(1,1,1-\tau)$, with squared distances
$2$, $2-\tau$, $2-\tau$; by the paragraph after \cref{lem:lift} and the three-label paragraph,
$C_{J_0}(B)=\tri2{2-\tau}{2-\tau}=(3-2\tau)^2/(8\pi(1-\tau))$, attained by a partition $A$ on $J_0$,
since $\Dsc=4(3-2\tau)$ and the three reciprocals sum to $(3-2\tau)/(2(1-\tau))$. Then
\[
0<\Delta=g_{J_0}=\frac{\tau(3-4\tau)}{8\pi(1-\tau)}\le\frac\tau2,
\]
the last inequality because $4\pi(1-\tau)\ge3$. For $J=J_0$, $\Delta=g_{J_0}<cg_{J_0}^{a_1}$ because
$g_{J_0}<\tau\le c^{1/(1-a_1)}$. For $J\ne J_0$: every moment of a cell satisfies
$\abs{z_m}^2\le\phi(0)^2=1/(2\pi)$ by the half-space bound in the proof of \cref{thm:B}\,(2), the cell
$A_2$ is empty, and $F_B(A)\le\abs{z_0}^2+\abs{z_1}^2+\abs{z_3}^2$; so for $m\in J_0$,
$\gam2(A_m)\ge\abs{z_m}^2\ge F_B(A)-1/\pi=1/(8\pi)-\Delta\ge1/(8\pi)-2^{-11}\ge1/32$, and
$\Delta\le\tau/2<\tau\le c(1/32)^{a_3}\le c\mu_J(A)^{a_3}$.

Sector, $a_2<2$. Let $B=I$, $T=(c/272)^{1/(2-a_2)}$ and $s=\min(1/6,T,c(1/6)^{a_3}/2)$. Let $(u,v)$ be
orthonormal in $\R^2$, $P$ the propeller with the labels $0,1,2$, and $e=(e_1-e_2)/\sqrt3$, $f=-e_0$,
an orthonormal pair, with coordinates $X=\ip ex$ and $Y=\ip fx$. The sector
$W=\{x:0<X\le sY\}$ lies in $P_1$ and misses $P_2$: there $\ip{e_1-e_2}x=\sqrt3X>0$ and
$\ip{e_1-e_0}x=\frac32Y+\frac{\sqrt3}2X>0$. Let $A$ move $W$ from the cell $1$ to the cell $2$,
that is $A_1=P_1\setminus W$, $A_2=P_2\cup W$ and $A_m=P_m$ otherwise; this is a partition with
$\gam2(A_2)=1/3+w$ and $\gam2(A_0),\gam2(A_1)\ge1/3-w$, where $w=\gam2(W)$. The rectangle
$[s/4,s/2]\times[1/2,1]$ in the coordinates $(X,Y)$ lies in $W$, has area $s/8$ and carries density
at least $e^{-5/8}/(2\pi)\ge(3/8)/(2\pi)$, and the wedge bound in the proof of (iii) gives
$\gam2\{0<X\le s\abs Y\}\le s/\pi$; hence $s/136\le3s/(128\pi)\le w\le s/\pi\le s/3$. Every partition on $J_0$
attaining $C_{J_0}(I)=\Cst$, for instance $P$, has a cell $2$ of mass at most $1/3$, so
$D_{I,J_0}(A)\ge\gam2(A_2)-1/3=w$. With
$z_j(P)=\kappa e_j$ and $z_1(P)-z_2(P)=\frac32\phi(0)e$,
\[
\Delta\le\Cst-F(A)=2\ip{z_1(P)-z_2(P)}{z(W)}-2\abs{z(W)}^2\le3\phi(0)\int_WX\,d\gam2 .
\]
On $W$, $X\le sY\le s\abs x$, and as $W$ is a cone, $\int_W\abs x\,d\gam2=w\int\abs x\,d\gam2\le\frac32w$,
using $\abs x\le(1+\abs x^2)/2$ and $\int\abs x^2\,d\gam2=2$. Thus $\Delta\le\frac92\phi(0)sw\le2sw$,
and $s\le136w$ gives $\Delta\le272w^2$. For $J=J_0$, $w<s\le T$ gives
$\Delta\le272w^2<cw^{a_2}\le cD_{I,J_0}(A)^{a_2}$. For $J\ne J_0$, $\mu_J(A)\ge1/3-w\ge1/6$ and
$\Delta\le2sw<2s\le c(1/6)^{a_3}\le c\mu_J(A)^{a_3}$.

Central square, $a_3<3/2$. Let $B=I$, $T=(c/12)^{1/(3/2-a_3)}$, $s=\min(1/5,T,c(1/6)^{a_3}/36)$,
$P$ as before and $E=\{x:\abs{\ip ux}\le s,\ \abs{\ip vx}\le s\}$. Give $E$ to the empty label $3$:
$A_3=E$ and $A_m=P_m\setminus E$ for $m\in J_0$; this is a partition. Let $\mu=\gam2(E)$. The square
has area $4s^2$ and density at least $e^{-s^2}/(2\pi)\ge(3/4)/(2\pi)$ on it, so $\mu\ge3s^2/(2\pi)\ge s^2/4$; it
lies in the disc of radius $2s$, so the second elementary fact with $b_1=u$, $b_2=v$ ($G=1$) and
$r=2s$ gives $\mu\le8s^2/\pi\le3s^2$. On $E$, $\ip{e_j}x\le\abs{\ip ux}+\abs{\ip vx}\le2s$.
Dropping the nonpositive terms $-\abs{z(P_m\cap E)}^2$ and $-\abs{z(E)}^2$,
\[
\Delta\le\Cst-F(A)\le\sum_{m\in J_0}2\ip{z_m(P)}{z(P_m\cap E)}\le2\kappa\cdot2s\mu\le6s\mu
\le12\mu^{3/2},
\]
where $\kappa\le0.35$ and $s\le2\sqrt\mu$. For $J=J_0$, $\mu_{J_0}(A)=\mu$ and $\mu\le3s^2<s\le T$, so
$\Delta\le12\mu^{3/2}<c\mu^{a_3}$. For $J\ne J_0$, $\mu_J(A)\ge1/3-\mu\ge1/6$ and
$\Delta\le6s\mu<36s\le c(1/6)^{a_3}\le c\mu_J(A)^{a_3}$.

Since one of $a_1<1$, $a_2<2$, $a_3<3/2$ holds, one of the three cases applies, and the strict
inequalities hold for all sets of three labels, including every competing triple.

The last two witnesses also show that in \cref{thm:C} neither the power $2$ of $D(A)$ nor the power
$3/2$ of $\alpha(A)$ can be replaced by a smaller positive power, already when only $\rho=0$ is
admitted: for real $a_2,a_3>0$ with $a_2<2$ or $a_3<3/2$ there is no real $c>0$ with
$c(D(A)^{a_2}+\alpha(A)^{a_3})\le\Cst-F(A)$ for every partition $A$ of $\R^2$ into four cells, and
$\Jr0(P)-\Jr0(A)=\Cst-F(A)$ for a labelled propeller $P$ by \cref{sec:defs} and
\cref{lem:facts}\,(ii). Indeed, given $c>0$, take the sector with $s=\min(1/6,T)$ if $a_2<2$: every
labelled propeller has a cell $2$ of mass at most $1/3$, so $D(A)\ge w$, and
$\Cst-F(A)\le272w^2<cw^{a_2}\le c(D(A)^{a_2}+\alpha(A)^{a_3})$ as $0<w\le s/\pi<T$. If $a_3<3/2$, take the square with
$s=\min(1/5,T)$: its fourth cell has mass $\mu<1/6$ and every other cell mass at least
$1/3-\mu\ge\mu$, so every set of three labels misses a cell of mass at least $\mu$, $\alpha(A)\ge\mu$,
and $\Cst-F(A)\le12\mu^{3/2}<c\mu^{a_3}\le c(D(A)^{a_2}+\alpha(A)^{a_3})$ as $0<\mu<T$.
\end{proof}

\section{Signed noise loss and slice estimates}\label{sec:loss}


This section writes $\Jr\rho(P)-\Jr\rho(A)$ for a labelled propeller $P$ through the integrated
loss, the moment error and a remainder, and bounds the mismatch, the outside mass and the
remainder by the integrated loss. At zero and
positive correlation the arguments of this section and \cref{sec:finish} (smoothing, reflection,
truncation and alignment) follow those of Kang \cite[\texttt{proof.md}, \S\S2--5, Lemmas~2.1,
3.1 and~4.1, (20)--(26)]{KPos}.

For a measurable $E\subseteq\R^n$ and $\rho\in\R$ define the smoothed score
$g^\rho_E(x)=\ip{z(E)}x$ if $\rho=0$ and $g^\rho_E(x)=\rho^{-1}\bigl(\Tr\rho\ind E(x)-\gam n(E)\bigr)$
if $\rho\ne0$. For families $A,P$ of $k$ measurable sets put
$R_m=\ind{A_m}-\ind{P_m}-\bigl(\gam n(A_m)-\gam n(P_m)\bigr)-\ip{z_m(A)-z_m(P)}x$ and
$Q_\rho(A,P)=\rho^{-1}\sum_m\int R_m\,\Tr\rho R_m\,d\gam n$ for $\rho\ne0$, $Q_0(A,P)=0$. For a
propeller $P$ the \emph{loss} is $\Ls\rho(x)=\sum_m\bigl(\ind{P_m}(x)-\ind{A_m}(x)\bigr)
g^\rho_{P_m}(x)$; at $\rho=0$ it is the function $\Ls0$ of \cref{lem:nullframe}.

\begin{lemma}\label{lem:lossidentity}
Let $(u,v)$ be an orthonormal pair in $\R^n$, $\sigma\colon\nset3\to\nset k$ an injection,
$P=\Prop uv\sigma$, $A=(A_m)_{m\in\nset k}$ a family of measurable sets and $\abs\rho\le1$. Then
$\Ls\rho$ is integrable and
\[
\Jr\rho(P)-\Jr\rho(A)=2\int\Ls\rho\,d\gam n-\nrm{Z_A-Z_P}^2-Q_\rho(A,P).
\]
\end{lemma}

\begin{proof}
All integrands below grow at most linearly, so they and $\Ls\rho$ are integrable. Fix $m$ and put
$f=\ind{A_m}-\ind{P_m}$, $b=\gam n(A_m)-\gam n(P_m)$ and $y=z_m(A)-z_m(P)$, so that $\int f=b$ and
$\int fx=y$. For $\rho\ne0$ expand the quadratic form $\int h\,\Tr\rho h$ at $h=\ind{P_m}+f$, using
the self-adjointness of $\Tr\rho$, \cref{lem:firstchaos}\,(i) in the form
$\int f\,\Tr\rho f=b^2+\rho\abs y^2+\int R_m\Tr\rho R_m$, the identity
$\int f\,\Tr\rho\ind{P_m}=\rho\int fg^\rho_{P_m}+\gam n(P_m)\,b$ and
$\gam n(A_m)^2-\gam n(P_m)^2=2\gam n(P_m)b+b^2$:
\[
\Bigl(\int\ind{A_m}\Tr\rho\ind{A_m}-\gam n(A_m)^2\Bigr)
-\Bigl(\int\ind{P_m}\Tr\rho\ind{P_m}-\gam n(P_m)^2\Bigr)
=\rho\Bigl(2\int fg^\rho_{P_m}+\abs y^2\Bigr)+\int R_m\Tr\rho R_m .
\]
Divide by $\rho$ and sum over $m$. At $\rho=0$ the same identity holds with $Q_0=0$, since
$\int fg^0_{P_m}=\ip{z_m(P)}y$ and $\abs{z_m(A)}^2-\abs{z_m(P)}^2=2\int fg^0_{P_m}+\abs y^2$. In
both cases $\Jr\rho(A)-\Jr\rho(P)=\sum_m\bigl(2\int(\ind{A_m}-\ind{P_m})g^\rho_{P_m}
+\abs{z_m(A)-z_m(P)}^2\bigr)+Q_\rho(A,P)$, and the sum of the first terms is $-2\int\Ls\rho$.
\end{proof}

From now on fix an orthonormal pair $(u,v)$ in $\R^n$, let
$C_j=\{x:\ip{e_\ell}x\le\ip{e_j}x\text{ for all }\ell\in\nset3\}$, so that
$\Prop uv\sigma_{\sigma(j)}=C_j$ for every injection $\sigma$, and put $Y(x)=\ip ux^2+\ip vx^2$,
$h(x)=\min_{i<j}\abs{\ip{e_i-e_j}x}$ over $i,j\in\nset3$, $\kappa=e^{-5}/(4\pi)$, and, for
$i\ne j$ in $\nset3$, $N_{ij}=(e_i-e_j)/\sqrt3$ and $E_{ij}=e_i+e_j$. These two vectors are
orthonormal and $Y(x)=\ip{N_{ij}}x^2+\ip{E_{ij}}x^2$.

\begin{proposition}\label{prop:pointwise}
Let $\sigma\colon\nset3\to\nset k$ be an injection, $P=\Prop uv\sigma$, $A$ a partition of $\R^n$
with $k$ cells and $\abs\rho\le1/2$.
\begin{enumerate}[label=(\arabic*)]
\item For almost every $x$: $\Ls\rho(x)\ge0$; if $x\in\bigcup_m(A_m\sd P_m)$, then
$\Ls\rho(x)\ge\frac\kappa8\,h(x)\,e^{-5\rho^2Y(x)}$; and if $x\in A_m$ for some
$m\notin\sigma(\nset3)$ or $x\notin\bigcup_jA_{\sigma(j)}$, then
$\Ls\rho(x)\ge\frac\kappa4\sqrt{Y(x)}\,e^{-5\rho^2Y(x)}$.
\item If $R\ge0$ and $\abs\rho R\le1$, then for almost every $x\in\bigcup_jA_{\sigma(j)}$ with
$Y(x)\le R^2$, $\Ls0(x)\bigl(1-16\abs\rho R/\phi(0)\bigr)\le\Ls\rho(x)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $D_{ij}(x)=\Tr\rho\ind{C_i}(x)-\Tr\rho\ind{C_j}(x)$ and $s=\sqrt{1-\rho^2}$, so $s^2\ge3/4$.

First step: reflected integral. Let $i\ne j$, $N=N_{ij}$ and $\abs\rho<1$. The reflection
$\Theta$ in $N^\perp$ exchanges $e_i$ and $e_j$, fixes the third direction, hence maps $C_j$ onto
$C_i$, and preserves $\gam n$; so $\Tr\rho\ind{C_j}(x)=\Tr\rho\ind{C_i}(\Theta x)$. Since
$\rho\Theta x+sy=\rho x+s(y+w)$ with $w=-(2\rho\ip Nx/s)N$, the translation formula
$\int F(y+w)\,d\gam n(y)=\int F(y)e^{\ip wy-\abs w^2/2}\,d\gam n(y)$ gives
\begin{equation}\label{eq:reflected}
D_{ij}(x)=\int\ind{C_i}(\rho x+sy)\Bigl(1-\exp\Bigl(-\frac{2\rho\ip Nx}{s^2}\,
\ip N{\rho x+sy}\Bigr)\Bigr)\,d\gam n(y).
\end{equation}
As $\ip Nz\ge0$ on $C_i$, the integrand lies in $[0,1]$ when $\tau=\rho\ip Nx\ge0$.

Second step: signed differences. We show that for $i\ne j$, $x\in C_i$ and $N=N_{ij}$,
\begin{equation}\label{eq:signed}
g^\rho_{C_i}(x)-g^\rho_{C_j}(x)\ge\kappa\ip Nx\,e^{-5\rho^2Y(x)},\qquad
g^\rho_{C_i}(x)-g^\rho_{C_j}(x)\ge\ip Nx\Bigl(\frac{3\phi(0)}2-24\abs\rho R\Bigr),
\end{equation}
the second under the hypotheses $R\ge0$, $\abs\rho R\le1$, $Y(x)\le R^2$ of (2). First let $x$ be
any point with $\tau=\rho\ip Nx\ge0$, and put $r=\rho^2Y(x)$ and $\tau'=\rho\ip{E_{ij}}x$. On the
rectangle $B$ of points $y$ with $\ip Ny\in[(1/2-\tau)/s,(1-\tau)/s]$ and
$\ip{E_{ij}}y\in[-\tau'/s,(1-\tau')/s]$ the point $z=\rho x+sy$ lies in $C_i$ with
$\ip Nz\ge1/2$, so the factor in \eqref{eq:reflected} is at least
$1-e^{-\tau}\ge\tau e^{-(1+r)/2}$; the planar coordinates of $B$ satisfy $t^2\le3(1+r)$ and its
area is at least $1/2$, so $\gam n(B)\ge(4\pi)^{-1}e^{-3(1+r)}$ and
$D_{ij}(x)\ge\kappa\tau e^{-5r}$.

For the local bound let $q=\abs\rho R$, so $0\le\tau\le q$. With $\lambda=2\tau/s^2$ and
$1-e^{-a}\ge a-a^2$, \eqref{eq:reflected} gives
$D_{ij}(x)\ge\lambda\int\ind{C_i}(z)\ip Nz\,d\gam n(y)-\lambda^2(\tau^2+s^2)$. As $C_i$ depends
only on the plane of $u,v$, this integral is $s\int f(y+w)\,d\gam n(y)$ with
$f=\ind{C_i}\ip N\cdot$ and $\abs w\le4q/3$; by \cref{lem:facts}\,(ii) $\int f\,d\gam n=3\phi(0)/4$,
and the translation formula with the Cauchy--Schwarz inequality gives
$\int f(y+w)\,d\gam n\ge3\phi(0)/4-3q$. As $s^2\in[3/4,1]$, $D_{ij}(x)\ge\tau\bigl(3\phi(0)/2-24q\bigr)$.

Now let $x\in C_i$. The masses $\gam n(C_i)=\gam n(C_j)$ cancel, so
$g^\rho_{C_i}-g^\rho_{C_j}=\rho^{-1}D_{ij}$ for $\rho\ne0$. If $\rho>0$, then $\tau\ge0$ and we
divide by $\rho$. If $\rho<0$, we apply the bounds at $\Theta x$, where
$\rho\ip N{\Theta x}=-\tau\ge0$, $Y(\Theta x)=Y(x)$ and $D_{ij}(\Theta x)=-D_{ij}(x)$, and divide
by $-\rho>0$. If $\rho=0$, then by \cref{lem:facts}\,(ii)
$g^0_{C_i}-g^0_{C_j}=(3\phi(0)/2)\ip Nx$, which gives both bounds since $\kappa\le3\phi(0)/2$.

Third step: the loss. The scores of labels outside $\sigma(\nset3)$ vanish, as
$g^\rho_\emptyset=0$, and $\sum_jg^\rho_{C_j}=0$, as the cells $C_j$ partition $\R^n$ up to a null
set. On $C_i$ the scores $\ip{e_\ell}x$ have sum $0$, sum of squares $3Y(x)/2$ and
maximum $\ip{e_i}x$, whence $\sqrt{Y(x)}\le2\ip{e_i}x$. Let $j,\ell$ be the other two indices.
Adding the first bounds of \eqref{eq:signed} for $j$ and $\ell$ and using
$N_{ij}+N_{i\ell}=\sqrt3\,e_i$ gives $3g^\rho_{C_i}(x)\ge\kappa\sqrt3\,\ip{e_i}x\,e^{-5\rho^2Y(x)}$,
hence $g^\rho_{C_i}(x)\ge\frac\kappa4\sqrt{Y(x)}\,e^{-5\rho^2Y(x)}$ on $C_i$. Moreover
$h\le\sqrt3\sqrt Y$ everywhere and $h\le\sqrt3\ip{N_{ij}}x$ on $C_i$.

Almost every $x$ lies in exactly one cell $A_a$ and in exactly one cell $P_{\sigma(i)}=C_i$, and
then $\Ls\rho(x)=g^\rho_{C_i}(x)-g^\rho_{P_a}(x)$. If $a=\sigma(i)$, then
$\Ls\rho(x)=0$ and $x$ lies in no $A_m\sd P_m$ and in no inactive cell. If $a=\sigma(j)$
with $j\ne i$, then \eqref{eq:signed} gives
$\Ls\rho(x)\ge\kappa\ip{N_{ij}}x\,e^{-5\rho^2Y(x)}\ge\frac\kappa8h(x)e^{-5\rho^2Y(x)}\ge0$.
If $a\notin\sigma(\nset3)$, then $\Ls\rho(x)=g^\rho_{C_i}(x)\ge\frac\kappa4\sqrt{Y(x)}
e^{-5\rho^2Y(x)}\ge\frac\kappa8h(x)e^{-5\rho^2Y(x)}$. This proves (1), since almost every
$x\notin\bigcup_jA_{\sigma(j)}$ lies in an inactive cell. For (2), let
$x\in A_{\sigma(j)}\cap C_i$ with $j\ne i$ (for $j=i$ both sides vanish). Then
$\Ls0(x)=(3\phi(0)/2)\ip{N_{ij}}x$, and the second bound of \eqref{eq:signed} reads
$\Ls\rho(x)\ge\ip{N_{ij}}x\bigl(3\phi(0)/2-24\abs\rho R\bigr)
=\Ls0(x)\bigl(1-16\abs\rho R/\phi(0)\bigr)$.
\end{proof}


In the rest of this section $\sigma\colon\nset3\to\nset k$ is an injection and $P=\Prop uv\sigma$.
For a partition $A$ of $\R^n$ with $k$ cells put $L_\rho=\int\Ls\rho\,d\gam n$,
$Q_\rho=Q_\rho(A,P)$, $\Delta_A=\bigcup_m(A_m\sd P_m)$, $E=\R^n\setminus\bigcup_jA_{\sigma(j)}$ and
$\mu=\gam n(E)$, and let $c_s=e^{-5}/(4\pi)$ (the constant $\kappa$ of \cref{prop:pointwise}),
$\kappa_M=c_s/8$ and $\kappa_E=c_s/4$. Reflected score
differences and exponentially weighted strip estimates also occur in the simplex stability proofs
of van Rijn at positive correlation \cite[Lemmas~4.1--4.3 and Corollary~4.4, pp.~5--6]{VR} and of
Kravatskiy at negative correlation, where the remainder is charged to the loss \cite[Lemmas~3
and~4, (2)--(3), p.~3]{Kr}.

\begin{lemma}\label{lem:strips}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item Let $S\subseteq\R^n$ be measurable, let $f$ be $\gam n$-integrable with $f\ge0$ almost
everywhere, and let $\kappa>0$ and $b,c\ge0$ with $2b+c\le1/8$. If
$\kappa\,h(x)\,e^{-cY(x)}\le f(x)$ for almost every $x\in S$, then
\[
\Bigl(\int_Se^{bY}\,d\gam n\Bigr)^2\le\frac{63}{\kappa}\int f\,d\gam n .
\]
\item Let $A$ be a partition of $\R^n$ with $k$ cells and $\abs\rho\le1/16$. Then
\[
\gam n(\Delta_A)^2\le K_ML_\rho,\qquad \mu^3\le40\,(L_\rho/\kappa_E)^2,\qquad K_M=63/\kappa_M .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $0<\theta\le1$ and $d=b+c$. For $i\ne j$ in $\nset3$ the vectors $N=(e_i-e_j)/\sqrt3$ and
$e_i+e_j$ are orthonormal, so $y=\ip{e_i+e_j}x$ and $z=\ip Nx$ are independent standard
coordinates with $Y=y^2+z^2$. On the strip $\sqrt3\abs z<\theta e^{dY}$, the part with
$\abs z\le1$ has weight $e^{bY}\le e^be^{by^2}$ and lies in $\abs z<\theta e^de^{dy^2}$;
bounding the planar density by $(2\pi)^{-1}e^{-y^2/2}$ gives at most
$2\theta(2\pi)^{-1}e^{b+d}\sqrt{\pi/(1/2-b-d)}\le3\theta$, since $b+d\le1/8$. On the part with
$\abs z>1$ we have $1<\theta e^{dY}$, so $e^{bY}\le\theta e^{(b+d)Y}$, of integral
$\theta/(1-2(b+d))\le4\theta/3$. The set $\{h<\theta e^{dY}\}$ is the union of the three strips,
of weighted mass at most $15\theta$, and off it $\kappa\theta e^{bY}\le f$ almost everywhere on
$S$. Hence $a=\int_Se^{bY}$ satisfies $a\le\Lambda/\theta+15\theta$ with
$\Lambda=\kappa^{-1}\int f$, and $a\le\int e^{bY}=(1-2b)^{-1}\le4/3$. If $a>0$, then
$\theta=a/30\le1$ gives $a^2\le60\Lambda\le63\Lambda$.

(ii) By \cref{prop:pointwise}\,(1) and \cref{lem:lossidentity}, $\Ls\rho\ge0$ is
integrable, $\Ls\rho\ge\kappa_Mh\,e^{-cY}$ almost everywhere on $\Delta_A$ and
$\Ls\rho\ge\kappa_E\sqrt Y\,e^{-cY}$ almost everywhere on $E$, where
$c=5\rho^2\le5/256$. The first bound is (i) with $S=\Delta_A$ and $b=0$. For the second we may
assume $\mu>0$. Put $g=\sqrt Ye^{-cY}$ and $t=\sqrt{\mu/10}$. If $g(x)\le t$ and $Y(x)\le1$, then
$e^{-cY}\ge e^{-1/8}\ge1/2$, so $Y\le4t^2$; if $g(x)\le t$ and $Y(x)>1$, then $e^{-cY}\le t$, so
$1\le t^2e^{2cY}$. The disk $Y\le4t^2$ lies in a square of side $4t$ in the plane of $u,v$, of
mass at most $8t^2/\pi\le3t^2$, and $\int t^2e^{2cY}=t^2/(1-4c)\le2t^2$; hence
$\gam n(g\le t)\le5t^2$. Pointwise $t\ind E-t\ind{\{g\le t\}}\le\ind Eg\le\Ls\rho/\kappa_E$
almost everywhere, and integration gives $t(\mu-5t^2)\le L_\rho/\kappa_E$, that is
$t\mu/2\le L_\rho/\kappa_E$; squaring, $\mu^3/40\le(L_\rho/\kappa_E)^2$.
\end{proof}

For $x\in\R^n$ and $y\in\R^2$ put $O(x,y)=y_0u+y_1v+x-\ip uxu-\ip vxv$, and for measurable
$M\subseteq\R^n$ let
\[
V_M(x)=\int\ind M\bigl(O(x,y)\bigr)\,e^{8\abs y^2/255}\,d\gam2(y).
\]

\begin{proposition}\label{lem:slices}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item For every measurable $M\subseteq\R^n$,
$\int\ind M\,\Tr{1/16}\ind M\,d\gam n\le\frac{256}{255}\int V_M^2\,d\gam n$.
\item If $A$ is a partition of $\R^n$ with $k$ cells and $\abs\rho\le1/16$, then
$\int V_{\Delta_A}^2\,d\gam n\le K_ML_\rho$ and $\abs{Q_\rho}\le C_Q\abs\rho L_\rho$, where
$C_Q=2\cdot16^2\cdot\frac{256}{255}\,K_M$.
\end{enumerate}
\end{proposition}

\begin{proof}
The image of $\gam n\otimes\gam2$ under $O$ is $\gam n$, as both have the characteristic
function $e^{-\abs a^2/2}$ (the variance of $\ip a{O(x,y)}$ is
$\ip au^2+\ip av^2+\abs{a-\ip auu-\ip avv}^2=\abs a^2$); hence
$\int f\,d\gam n=\iint f(O(x,y))\,d\gam2(y)\,d\gam n(x)$ for integrable $f$ (the slice formula), and
a property of almost every point holds at $O(x,y)$ for almost every $y$, for almost every $x$.

(i) Let $s_0=1/16$ and $s=\sqrt{1-s_0^2}$. Since $O$ is linear,
$s_0O(x_0,y_0)+sO(x',y)=O(s_0x_0+sx',s_0y_0+sy)$, and the slice formula and Mehler's formula give
$\Tr{s_0}\ind M(O(x_0,y_0))=\iint\ind M(O(s_0x_0+sx',y))K(y_0,y)\,d\gam2(y)\,d\gam n(x')$ with
$K(y_0,y)=(1-s_0^2)^{-1}\exp\bigl((2s_0\ip{y_0}y-s_0^2(\abs{y_0}^2+\abs y^2))/(2(1-s_0^2))\bigr)
\le\frac{256}{255}e^{8(\abs{y_0}^2+\abs y^2)/255}$, by $2\ip{y_0}y\le\abs{y_0}^2+\abs y^2$. Hence
$\Tr{s_0}\ind M(O(x_0,y_0))\le\frac{256}{255}e^{8\abs{y_0}^2/255}\,\Tr{s_0}V_M(x_0)$; multiplying by
$\ind M(O(x_0,y_0))$, integrating in $y_0$ and then in $x_0$, the slice formula gives
$\int\ind M\Tr{s_0}\ind M\le\frac{256}{255}\int V_M\Tr{s_0}V_M$. The function $V_M$ is measurable
with $0\le V_M\le(1-16/255)^{-1}$; with $w_V$ and $r_V$ its first moment and residual,
\cref{lem:firstchaos}\,(i) at $t=s_0$ and at $t=1$, where $\Tr1$ is the identity, and
\cref{lem:firstchaos}\,(ii) for $r_V$, whose mean and first moment vanish, give
$\int V_M\Tr{s_0}V_M-\int V_M^2=(s_0-1)\abs{w_V}^2+\int r_V\Tr{s_0}r_V-\int r_V^2\le0$.

(ii) As in the proof of \cref{lem:strips}\,(ii), $\Ls\rho\ge0$ is integrable and
$\Ls\rho\ge\kappa_Mhe^{-cY}$ almost everywhere on $\Delta_A$, with $c=5\rho^2\le5/256$.
Since $\ip u{O(x,y)}=y_0$ and $\ip v{O(x,y)}=y_1$, $Y(O(x,y))=\abs y^2$ and $h(O(x,y))$ is the
function $h$ of the standard basis of $\R^2$ at $y$. For almost every $x$ the function
$y\mapsto\Ls\rho(O(x,y))$ is $\gam2$-integrable and these bounds hold for almost every $y$,
so \cref{lem:strips}\,(i) in $\R^2$ with the standard basis, $S=\{y:O(x,y)\in\Delta_A\}$,
$b=8/255$ and $2b+c\le16/255+5/256\le1/8$ gives
$V_{\Delta_A}(x)^2\le K_M\int\Ls\rho(O(x,y))\,d\gam2(y)$. Integrating in $x$, which is
allowed as $V_{\Delta_A}$ is bounded, and using the slice formula gives the first bound.

For the second bound let $\rho\ne0$ (at $\rho=0$ both sides vanish), with $s_0=1/16$ as in (i),
$f_m=\ind{A_m}-\ind{P_m}$ and $r_m$ its residual in the sense of \cref{lem:firstchaos}. For a
measurable $r$ of linear growth with mean $0$ and first moment $0$ and for $0\le\tau\le s_0$,
\cref{lem:firstchaos}\,(ii) applied to $\Tr{\sqrt{s_0}}r$ at $t=\tau/s_0$, with the semigroup law
$\Tr t\Tr{t'}=\Tr{tt'}$, gives $0\le\int r\,\Tr\tau r\le(\tau/s_0)^2\int r\,\Tr{s_0}r$; for
$\rho<0$, \cref{lem:firstchaos}\,(iii) gives $\abs{\int r_m\Tr\rho r_m}\le\int r_m\Tr{-\rho}r_m$.
By \cref{lem:firstchaos}\,(i) and the monotonicity of $\Tr{s_0}$,
$\int r_m\Tr{s_0}r_m\le\int f_m\Tr{s_0}f_m\le\int\ind{A_m\sd P_m}\Tr{s_0}\ind{\Delta_A}$, and
$\sum_m\ind{A_m\sd P_m}\le2\ind{\Delta_A}$ almost everywhere, as $P$ is a partition by
\cref{lem:facts}\,(ii). Hence $\abs{Q_\rho}\le(2\abs\rho/s_0^2)\int\ind{\Delta_A}\Tr{s_0}\ind{\Delta_A}$,
and (i) with the first bound gives the claim.
\end{proof}

\section{Truncation and noise stability}\label{sec:finish}


Throughout, $n\ge2$, $k\ge3$, $A$ is a partition of $\R^n$ into $k$ cells, $(u,v)$ is an
orthonormal pair, $\sigma\colon\nset3\to\nset k$ is an injection and $P=\Prop uv\sigma$. We use
$\Ls\rho$ and $Q_\rho$ of \cref{lem:lossidentity}, the function $Y$ of \cref{prop:pointwise},
$L=L_\rho=\int\Ls\rho\,d\gam n$, the sets $E=\R^n\setminus\bigcup_jA_{\sigma(j)}$ and
$\Delta_A=\bigcup_i(A_i\sd P_i)$, $\mu=\gam n(E)$, the constants $\kappa_M$, $\kappa_E$ of
\cref{sec:loss} and $K_M=63/\kappa_M$ of \cref{lem:strips}\,(ii), the map $O$, the weighted slice mass
$V_M$ and the constant $C_Q$ of \cref{lem:slices}, and $H_8$ of \cref{lem:tail}, so that
$\abs{z(S)}^8\le H_8\,\gam n(S)^7$ for measurable $S$. Put $N_0=2^{26}$ and $\lambda=1/(N_0+2)$.

\begin{proof}[Proof of \cref{thm:C}]
First step: truncation. Let $R\in\R$, put
$G=\{Y\le R^2\}\cap\bigcup_{j}A_{\sigma(j)}$ and $A^R_i=(A_i\cap G)\cup(P_i\setminus G)$. As the
labels of $A$ and of $P$ are unique almost everywhere, $A^R$ is a partition with
$\gam n(A^R_m)=0$ for $m\notin\sigma(\nset3)$. If $w\ge0$ and $H_8\mu^3\le w^4$, then
\begin{equation}\label{eq:trunc}
E_R:=\nrm{Z_A-Z_{A^R}}^2\le 8w\mu+800\,e^{-8R^2/255}\int V_{\Delta_A}^2\,d\gam n .
\end{equation}
Indeed $z(A_m)-z(A^R_m)=z((A_m\setminus P_m)\setminus G)-z((P_m\setminus A_m)\setminus G)$, and
splitting both sets along $E$ gives four almost disjoint families $(S_m)_m$, which cost a factor $4$.
For the two inside $E$, $\abs{z(S)}^8\le H_8\gam n(S)^7$ gives $\sum_m\abs{z(S_m)}^2\le w\mu$. The
two others lie in $T=\Delta_A\cap\{Y>R^2\}$; integrating over the slices of \cref{lem:slices} gives
$\sum_m\abs{z(S_m)}^2\le4\int N_T^2$ with $N_T(x)=\int\ind T(O(x,y))(1+\abs y)\,d\gam2(y)$, and
$1+r\le5e^{-4R^2/255}e^{8r^2/255}$ for $r\ge0$ with $r^2>R^2$ gives
$N_T\le5e^{-4R^2/255}V_{\Delta_A}$, so each contributes at most $100e^{-8R^2/255}\int V_{\Delta_A}^2$.

Second step: a second frame. Let $\abs\rho\le1/2$, $R\ge0$ and $\abs\rho R\le1$, and write
$\Ls0(A^R)$ for the loss at $\rho=0$ of $A^R$ with respect to $P$. Put
$q=\nrm{Z_{A^R}-Z_P}^2$, $\Lambda=\int\Ls0(A^R)\,d\gam n$ and $\tau_R=16\abs\rho R/\phi(0)$.
There is an orthonormal pair $(u',v')$ such that $P'=\Prop{u'}{v'}\sigma$ satisfies
\begin{equation}\label{eq:second}
\nrm{Z_{A^R}-Z_{P'}}^2\le5(2\Lambda-q),\qquad(1-\tau_R)\Lambda\le L .
\end{equation}
Indeed, $A^R$ is a partition whose cells off $\sigma(\nset3)$ are null, so \cref{lem:nullframe}\,(i)
gives $P'$ with the bound $5(\Cst-F(A^R))$, and \cref{lem:lossidentity} at $\rho=0$ for
$A^R$ and $P$, with $F(P)=\Cst$ (\cref{lem:facts}\,(ii)), gives $\Cst-F(A^R)=2\Lambda-q$. The second inequality does not involve $P'$.
Pointwise $\Ls0(A^R)=\ind G\,\Ls0$; on $G$ the
local estimate of \cref{prop:pointwise} gives $(1-\tau_R)\Ls0\le\Ls\rho$, and off $G$ we use
$\Ls\rho\ge0$.

Third step: absorption. Suppose that $\nrm{Z_A-Z_P}^2\le\nrm{Z_A-Z_{\tilde P}}^2$ for every
labelled propeller $\tilde P$ with $k$ cells, and that $\abs\rho\le1/16$, $R\ge0$,
$\abs\rho R\le1$, $\tau_R\le\lambda/2$, $w\ge0$, $H_8\mu^3\le w^4$ and
\[
8(1+N_0)w\mu\le\tfrac\lambda8L,\qquad 800(1+N_0)e^{-8R^2/255}K_M\le\tfrac\lambda8,\qquad
C_Q\abs\rho\le\tfrac\lambda4 .
\]
Then
\begin{equation}\label{eq:absorb}
\tfrac\lambda2L\le\Jr\rho(P)-\Jr\rho(A).
\end{equation}
With $E_R$ of \eqref{eq:trunc}, \cref{lem:slices}\,(ii) ($\int V_{\Delta_A}^2\le K_ML$ and
$\abs{Q_\rho}\le C_Q\abs\rho L$) and the hypotheses give $(1+N_0)E_R\le\lambda L/4$ and
$\abs{Q_\rho}\le\lambda L/4$. Take $P'$, $q$, $\Lambda$ from \eqref{eq:second} and put
$p=\nrm{Z_A-Z_P}^2$, $p_2=\nrm{Z_A-Z_{P'}}^2$, $r=\nrm{Z_{A^R}-Z_{P'}}^2$. The two frames play
different parts: $P$ minimises the distance of $Z_A$ over all labelled propellers, while $P'$ is
adapted to $A^R$ on the labels $\sigma$ of $P$, and the two are compared only through $p\le p_2$.
Applying $\abs{x+y}^2\le(1+1/N_0)\abs x^2+(1+N_0)\abs y^2$ cell by cell to
$z_m(A)-z_m(\tilde P)=(z_m(A^R)-z_m(\tilde P))+(z_m(A)-z_m(A^R))$ for $\tilde P=P',P$, and using
$p\le p_2$,
\[
p\le(1+\tfrac1{N_0})r+(1+N_0)E_R,\qquad p\le(1+\tfrac1{N_0})q+(1+N_0)E_R,\qquad
r\le\tfrac{N_0}2(2\Lambda-q).
\]
Here \eqref{eq:second} and $2\Lambda-q=\Cst-F(A^R)\ge0$ give $r\le5(2\Lambda-q)\le\frac{N_0}2(2\Lambda-q)$.
The two affine bounds $q$ and $\tfrac{N_0}2(2\Lambda-q)$ meet at $q=2N_0\Lambda/(N_0+2)$, so
the smaller of them is at most this value, and
$p\le2\frac{N_0+1}{N_0+2}\Lambda+(1+N_0)E_R=2(1-\lambda)\Lambda+(1+N_0)E_R$. Since
$1-\lambda\le(1-\lambda/2)^2\le(1-\lambda/2)(1-\tau_R)$ and $\Lambda\ge0$, \eqref{eq:second}
gives $(1-\lambda)\Lambda\le(1-\lambda/2)L$. By \cref{lem:lossidentity},
\[
\Jr\rho(P)-\Jr\rho(A)=2L-p-Q_\rho\ge2L-(2-\lambda)L-\tfrac\lambda4L-\tfrac\lambda4L
=\tfrac\lambda2L .
\]

Fourth step: near equality. There are real numbers $\delta>0$, $c_1>0$ and $\rho_1>0$ such that
for all $n\ge2$, $k\ge3$, partitions $A$, orthonormal $(u,v)$, injections $\sigma$ and
$\abs\rho\le\rho_1$ with $\Cst-\delta<F(A)$,
\begin{equation}\label{eq:neareq}
c_1\bigl(D(A)^2+\alpha(A)^{3/2}\bigr)\le\Jr\rho(\Prop uv\sigma)-\Jr\rho(A).
\end{equation}
To see this, put $X=K_M+7/\kappa_E$ and $c_1=\lambda/(2X)$, and choose positive numbers in turn: $t_E$ with $64(1+N_0)t_E\le\lambda$; $a_1\le1$ with
$1600H_8a_1\le(t_E\kappa_E)^4$; $L_1$ with $7L_1\le\kappa_Ea_1^2$; $\delta=\min(\delta',L_1/3)$,
where $\delta'>0$ is given by \cref{prop:nearest} for the tolerance $L_1/3$; $R$ with
$800(1+N_0)e^{-8R^2/255}K_M\le\lambda/8$; and $\rho_1\le1/16$ with $6\rho_1\le L_1$,
$4C_Q\rho_1\le\lambda$ and $32\rho_1R\le\lambda\phi(0)$. Let $n$, $k$, $A$, $(u,v)$, $\sigma$ and
$\rho$ be as in the claim. The conditions of the third step that do not involve $A$ hold by these choices, since
$\abs\rho R\le\lambda\phi(0)/32\le1$ and $\tau_R\le\lambda/2$. By \cref{prop:nearest}
take a labelled $P$ on labels $\sigma'$ minimising $\nrm{Z_A-Z_P}^2$; since
$F(A)\ge\Cst-\delta'$, its value $p$ is at most $L_1/3$. With $L$, $E$, $\mu$ formed for this $P$,
\cref{lem:lossidentity}, \cref{lem:firstchaos} for $A$ and $P$, $F(P)=\Cst$ and $\abs{Q_\rho}\le
\lambda L/4\le L$ give
\[
2L=\Jr\rho(P)-\Jr\rho(A)+p+Q_\rho\le(\Cst-F(A)+2\abs\rho)+\tfrac{L_1}3+L<L_1+L,
\]
because $\Cst-F(A)<\delta\le L_1/3$ and $2\abs\rho\le L_1/3$; so $L\le L_1$. Now \cref{lem:strips}\,(ii) gives
$\mu^3\le40(L/\kappa_E)^2\le40a_1^4/49\le a_1^3$, so $\mu\le a_1$, and with
$w=(H_8\mu^3)^{1/4}$,
\[
(w\mu)^4=H_8\,\mu\,(\mu^3)^2\le H_8a_1\cdot1600(L/\kappa_E)^4\le(t_EL)^4 .
\]
Hence $8(1+N_0)w\mu\le8(1+N_0)t_EL\le\lambda L/8$, and the third step gives
$\lambda L/2\le\Jr\rho(P)-\Jr\rho(A)$. The sets $A_i\setminus P_i$ are almost everywhere
disjoint subsets of $\Delta_A$, so $D(A)\le\gam n(\Delta_A)$, and the cells $A_m$ with
$m\notin\sigma'(\nset3)$ lie in $E$ up to null sets, so $\alpha(A)\le\mu$. By
\cref{lem:strips}\,(ii), $D(A)^2\le K_ML$, and $\alpha^3\le\mu^3\le40(L/\kappa_E)^2$ gives
$\alpha^{3/2}\le7L/\kappa_E$. Thus $c_1(D^2+\alpha^{3/2})\le c_1XL=\lambda L/2$, and
$\Jr\rho(P)=\Jr\rho(\Prop uv\sigma)$ by \cref{lem:facts}\,(ii).

Conclusion. Put $c=\min(c_1,\delta/4)$ and $\rho_0=\min(\rho_1,\delta/4,1/2)$. Let
$\abs\rho\le\rho_0$. We have $0\le D(A)\le1$ and $0\le\alpha(A)\le1$ by nonnegativity and
\cref{lem:facts}\,(i), so $0\le D^2+\alpha^{3/2}\le2$. If $\Cst-\delta<F(A)$, then
\eqref{eq:neareq} and $c\le c_1$ give the claim. Otherwise $F(A)\le\Cst-\delta$, and
\cref{lem:firstchaos} for $P$ and $A$ gives
\[
\Jr\rho(P)-\Jr\rho(A)\ge(\Cst-\abs\rho)-(F(A)+\abs\rho)\ge\delta-2\abs\rho\ge\tfrac\delta2
\ge\tfrac\delta4\bigl(D^2+\alpha^{3/2}\bigr)\ge c\bigl(D^2+\alpha^{3/2}\bigr).
\]
\end{proof}

We end with the uncentred noise stability and the equality case. For a partition $A$ we write
$p_i=\gam n(A_i)$ and $U=D(A)^2+\alpha(A)^{3/2}$.

\begin{corollary}\label{cor:raw}
Below $n\ge2$, $k\ge3$, $A$ is a partition of $\R^n$ into $k$ cells and $P$ is a labelled
propeller with $k$ cells.
\begin{enumerate}[label=(\roman*)]
\item There are real numbers $c>0$ and $\rho_0>0$ such that for all such $n,k,A,P$ and every
$r$ with $0<r\le\min(1,\rho_0)$,
\[
\Sr r(P)-\Sr r(A)\ge c\,r\,U+\tfrac13-\sum_ip_i^2,\qquad
\Sr{-r}(A)-\Sr{-r}(P)\ge c\,r\,U+\sum_ip_i^2-\tfrac13 .
\]
\item The number $2D(A)$ is the infimum of $\sum_i\gam n(A_i\sd\Prop uv\sigma_i)$ over
orthonormal pairs $(u,v)$ and injections $\sigma$; $\alpha(A)\le D(A)$; and $D(A)=0$ if and only
if $A_i=\Prop uv\sigma_i$ almost everywhere for every $i$, for some orthonormal pair $(u,v)$ and
injection $\sigma$. For $\abs\rho\le1$, $\abs{\Sr\rho(A)-\sum_ip_i^2-\rho F(A)}\le\rho^2$, and
$\rho\mapsto\Sr\rho(A)$ has derivative $F(A)$ at $0$. If $k=3$, then $\alpha(A)=0$ and
$\sum_ip_i^2-\frac13=\sum_i(p_i-\frac13)^2$.
\item There are real numbers $c>0$ and $\rho_0>0$ such that for all such $n,k,A,P$: for
$\abs\rho\le\min(\rho_0,1/2)$, $\Jr\rho(A)=\Jr\rho(P)$ if and only if $A$ is of the form in (ii);
and for $\abs\rho\le\rho_0$ and $g=\Jr\rho(P)-\Jr\rho(A)$, $D(A)\le\sqrt{g/c}$ and
$\alpha(A)\le(g/c)^{2/3}$.
\end{enumerate}
\end{corollary}

\begin{proof}
In (i) and (iii) let $c,\rho_0$ be as in \cref{thm:C}. (i) For $\rho\ne0$ and every partition $A'$,
$\rho\Jr\rho(A')=\Sr\rho(A')-\sum_i\gam n(A'_i)^2$, and $\sum_i\gam n(P_i)^2=\frac13$
(\cref{lem:facts}\,(ii)); multiplying $\Jr{\pm r}(P)-\Jr{\pm r}(A)\ge cU$ by $r$ gives both
inequalities.

(ii) If $k=3$, then $\nset3$ is the only set of three labels, so $\alpha(A)=0$, and the identity
follows from $\sum_ip_i=1$. The expansion and the derivative are \cref{lem:firstchaos}. Both $A$
and $P=\Prop uv\sigma$ have total mass $1$, so $\sum_i\gam n(P_i\setminus A_i)=\sum_i\gam n(A_i\setminus P_i)$
and $\sum_i\gam n(A_i\sd P_i)=2\sum_i\gam n(A_i\setminus P_i)$; taking infima gives the formula for
$2D(A)$, and $\alpha(A)\le D(A)$ because $P_m=\emptyset$ for $m\notin\sigma(\nset3)$. If $A$
agrees with $P$ almost everywhere, then $D(A)=0$. If $D(A)=0$, then for every $b>0$ some $P$ has
$\sum_i\gam n(A_i\setminus P_i)\le\min(1,b^8/H_8)$, so $\abs{z_i(P)-z_i(A)}\le2b$ by
$\abs{z(S)}^8\le H_8\gam n(S)^7$, and moments of length at most $\phi(0)\le1/2$ give
$F(A)\ge\Cst-2kb$; hence $F(A)=\Cst$, and \cref{lem:facts}\,(iii) gives $(u,v)$ and $\sigma$.

(iii) For $\abs\rho\le\rho_0$, \cref{thm:C} gives $cU\le g$, hence the two bounds; if $g=0$, then
$D(A)=0$ and $A$ has the form in (ii). Conversely, if $A_i=P'_i$ almost everywhere for a labelled
propeller $P'$, then $\Jr\rho(A)=\Jr\rho(P')$, as $\Jr\rho$ depends on the cells only up to null
sets (by Mehler's formula for $\rho\ne0$), and $\Jr\rho(P')=\Jr\rho(P)$ by \cref{lem:facts}\,(ii).
\end{proof}

\begin{proof}[Proof of \cref{thm:uniform}\,(i)]
Let $c$ and $\rho_0$ be as in \cref{thm:C}. For $d\ge2$, $k\ge3$, a partition $A$ of $\R^d$ into
$k$ cells and a labelled propeller $P$, \cref{thm:C} at $\rho=0$, $\Jr0=F$ and $F(P)=\Cst$ give
$c(D(A)^2+\alpha(A)^{3/2})\le\Cst-F(A)$, and $\alpha(A)\ge0$. So $c_4=c$ satisfies the hypothesis of
\cref{thm:uniform}\,(ii), and (ii) gives (i) with the positive numbers $\min(2^{-10},c^2/2^{144})$
and $\min(2^{-15},c/2^{71})$.
\end{proof}

We prove \cref{thm:A}\,(1) and (2) in the following form. Let $c>0$ be a real number with
$c(D(A)^2+\alpha(A)^{3/2})\le\Cst-F(A)$ for all $d\ge2$, $k\ge3$ and every partition $A$ of $\R^d$
into $k$ cells, and put $\varepsilon_0=\min(2^{-10},c^2/2^{144})$. Then $0<\varepsilon_0\le1/14$, and
for all $k\ge3$, $n\ge2$ and $B\succeq0$ with $\mathcal E_{\varepsilon_0}(B)$: every triple value
$\tri{s_{ij}}{s_{j\ell}}{s_{\ell i}}$ is unchanged under every permutation of $(i,j,\ell)$ and equals
$M(B)$ for some pairwise distinct $i,j,\ell$; $F_B(A)\le M(B)$ for every partition $A$ of $\R^n$ into
$k$ cells, with equality for some $A$; every partition $A$ with $F_B(A)=M(B)$ has a set $J$ as in
\cref{thm:A}\,(1) and exactly three cells of positive mass; and for pairwise distinct $i,j,\ell$ some
partition $A$ with $F_B(A)=M(B)$ has $\gam n(A_m)>0$ exactly for $m\in\{i,j,\ell\}$ if and only if
$\tri{s_{ij}}{s_{j\ell}}{s_{\ell i}}=M(B)$. By the proof of \cref{thm:uniform}\,(i) the constant $c$
of \cref{thm:C} is such a number.

\begin{proof}[Proof of \cref{thm:A}]
Let $c$ and $\varepsilon_0$ be as above. As $\alpha(A)\ge0$, $c_4=c$ satisfies the hypothesis of
\cref{thm:uniform}\,(ii). We have $0<\varepsilon_0\le2^{-10}<1/14$; put $c'=\min(2^{-15},c/2^{71})>0$.

(3) Let $\sigma=(i,j,\ell)$ and $J=\{i,j,\ell\}$. Then $B_\sigma\succeq0$ and
$\mathcal E_{2^{-10}}(B_\sigma)$, and the squared distances of $B_\sigma$ are $(s_{ij},s_{j\ell},s_{\ell i})$.
By the paragraph after \cref{lem:lift}, $C_J(B)=C_{\nset3}(B_\sigma)$ and some partition on $J$
attains $C_J(B)$; by the three-label paragraph, $C_{\nset3}(B_\sigma)=\tri{s_{ij}}{s_{j\ell}}{s_{\ell i}}$.

(1) Let $k\ge3$, $n\ge2$ and $B\succeq0$ with $\mathcal E_{\varepsilon_0}(B)$. By \cref{prop:attain} some
partition $A^0$ maximises $F_B$, so $M(B)=F_B(A^0)$. By (3) every triple value $\tri{s_{ij}}{s_{j\ell}}{s_{\ell i}}$ is $C_J(B)$ for
$J=\{i,j,\ell\}$ and is attained, so it is at most $M(B)$ and $g_J\ge0$. \Cref{thm:uniform}\,(ii)
for $A^0$ gives $J$ with $c'(g_J+D_{B,J}(A^0)^2+\mu_J(A^0)^{3/2})\le M(B)-F_B(A^0)=0$, so $g_J=0$:
the triple value of $J$ equals $M(B)$. Hence the supremum $M$ is attained and equals $M(B)$, so
$F_B\le M$ on partitions with equality at $A^0$. The function $\tri\cdot\cdot\cdot$ is unchanged by
a cyclic shift of its arguments and by exchanging the last two, and $s_{pq}=s_{qp}$ as $B$ is
symmetric; so the triple value is invariant under every permutation of $(i,j,\ell)$, and $M$ is a
maximum over the $\binom k3$ unordered triples.

Now let $A$ be a partition with $F_B(A)=M$, that is, a maximiser of $F_B$. The proof of
\cref{thm:uniform}\,(ii) near the maximum, with $\Delta=0$, gives $D(A)<2^{-33}$, and the paragraph
on locating three labels gives an injection $\sigma$ with $J=\sigma(\nset3)$, $\mu_J(A)<2^{-33}$
and $\abs{a_0}^2\abs{a_1}^2-\ip{a_0}{a_1}^2>1/100$ for $a_j=z_{\sigma(j)}+z(E)/3$,
$E=\bigcup_{\ell\notin J}A_\ell$. \Cref{lem:reassign}\,(iii) gives a partition $A'$ with
$\mu_J(A)^{3/2}/32\le F_B(A')-F_B(A)\le0$, so $\mu_J(A)=0$: the cells off $J$ are null, $z(E)=0$
and $a_j=z_{\sigma(j)}$. Write $(a,b,e)=(\sigma(0),\sigma(1),\sigma(2))$,
$w_m=\sum_\ell B_{m\ell}z_\ell$ and $G_{ab}=\abs{z_a}^2\abs{z_b}^2-\ip{z_a}{z_b}^2$; thus
$G_{ab}\ge1/100$, and the entry errors are at most $2^{-10}\le1/24$.

The winning inequality. Factor $B=X^{\top}X$ with a real $k\times k$ matrix $X$, so that
$F_B(A)=\sum_t\abs{\sum_\ell X_{t\ell}z_\ell}^2$. If $E'\subseteq A_i$ is measurable and $j\ne i$,
moving $E'$ from $A_i$ to $A_j$ changes every $\sum_\ell X_{t\ell}z_\ell$ by
$(X_{tj}-X_{ti})z(E')$; expanding the squares and dropping a nonnegative quadratic term, the new
partition has value at least $F_B(A)+2\ip{w_j-w_i}{z(E')}$. For
$E'=A_i\cap\{\ip{w_j-w_i}x>0\}$ the last term is $2\int_{E'}\ip{w_j-w_i}x\,d\gam n$, positive if
$\gam n(E')>0$. Maximality therefore gives $\ip{w_j}x\le\ip{w_i}x$ for all $i,j$ and almost every
$x\in A_i$.

The scores. The cells off $J$ are null, so $z_e=-z_a-z_b$ by \cref{lem:facts}\,(i) and
$w_m=(B_{ma}-B_{me})z_a+(B_{mb}-B_{me})z_b$ for every $m$. Thus $w_b-w_a=c_{11}z_a+c_{12}z_b$ and
$w_e-w_a=c_{21}z_a+c_{22}z_b$, where the entry bound $1/24$ gives $c_{11},c_{22}\le-5/6$,
$c_{12}\ge5/6$ and $c_{21}\le-11/6$, hence $c_{11}c_{22}-c_{12}c_{21}\ge25/36+55/36\ge2$. The
identity $\abs{px+qy}^2\abs{rx+sy}^2-\ip{px+qy}{rx+sy}^2=(ps-qr)^2(\abs x^2\abs y^2-\ip xy^2)$ shows
that the Gram determinant of $w_b-w_a$ and $w_e-w_a$ is at least $4G_{ab}>0$. So $(w_j)_{j\in J}$
is affinely independent, and $w_\ell\ne w_m$ for $\ell\ne m$ in $J$. By the winning inequality
almost every point of $A_m$ lies in $\Cell_m(w,J)$. Conversely, almost every
$x\in\Cell_m(w,J)$ lies in exactly one cell $A_\ell$, with $\ell\in J$ as the other cells are null,
and then $x\in\Cell_\ell(w,J)$; if $\ell\ne m$ this forces $\ip{w_\ell-w_m}x=0$, an event of measure
zero. Hence $A_m=\Cell_m(w,J)$ almost everywhere for $m\in J$, and $\gam n(A_m)=0$ for $m\notin J$.
This completes (1).

(2) Let $\iota=(i,j,\ell)$ and $J'=\{i,j,\ell\}$. If $F_B(A)=M$ and the cells of positive mass are
exactly $A_i,A_j,A_\ell$, the other cells have moment $0$, so $A\circ\iota$ is a partition into
three cells and, by the three-label paragraph and (1),
$M=F_B(A)=F_{B_\iota}(A\circ\iota)\le C_{\nset3}(B_\iota)=\tri{s_{ij}}{s_{j\ell}}{s_{\ell i}}\le M$.
Conversely, if $\tri{s_{ij}}{s_{j\ell}}{s_{\ell i}}=M$, then (3) gives a partition $A$ on $J'$ with
$F_B(A)=M$; take $J$ and $w$ from (1). For $m\in J$ and $p,q$ the other labels of $J$, affine
independence makes the Gram determinant $G$ of $a'=w_p-w_m$ and $b'=w_q-w_m$ positive, and
$y=-(\abs{b'}^2a'-\ip{a'}{b'}b')-(\abs{a'}^2b'-\ip{a'}{b'}a')$ has $\ip{a'}y=\ip{b'}y=-G<0$. So the
nonempty open set $\{x:\ip{w_p}x<\ip{w_m}x,\ \ip{w_q}x<\ip{w_m}x\}$ lies in $\Cell_m(w,J)$, which
equals $A_m$ almost everywhere, and $\gam n(A_m)>0$. As the cells off $J'$ are empty and
$\abs J=3$, we get $J=J'$, and the cells of positive mass are exactly $A_i,A_j,A_\ell$. The same
argument shows for every maximiser $A$, with $J$ from (1), that the cells in $J$ have positive mass;
the cells off $J$ are null, so $A$ has exactly three cells of positive mass.
\end{proof}

Some real number $\varepsilon_3$ with $0<\varepsilon_3\le1/14$ has the property that for $k\ge3$,
$n\ge2$ and $B\succeq0$ with $\mathcal E_{\varepsilon_3}(B)$ every partition $A$ of $\R^n$ into $k$ cells
with $F_B(A)=M$, $M$ as in \cref{thm:A}\,(1), satisfies $A_m=\{x:(\ip ux,\ip vx)\in T_m\}$ almost
everywhere for every $m$, with orthonormal $u,v\in\R^n$ and measurable $T_m\subseteq\R^2$. Indeed,
for $J=\{a,b,e\}$ and $w$ as in \cref{thm:A}\,(1) each $\Cell_m(w,J)$, $m\in J$, depends on $x$ only
through its projection onto the span of $w_b-w_a$ and $w_e-w_a$, with orthonormal basis $u,v$, and
$T_m=\emptyset$ for $m\notin J$.

\begin{corollary}\label{cor:value}
Let $M$ be as in \cref{thm:A}\,(1).
\begin{enumerate}[label=(\roman*)]
\item Some real number $\varepsilon_1$ with $0<\varepsilon_1\le1/14$ has the following property. Let
$k\ge3$, $n\ge2$, $0\le\varepsilon\le\varepsilon_1$ and $B\succeq0$ with
$\abs{B_{ij}-\delta_{ij}}\le\varepsilon$ for all $i,j$. Then $F_B(A)\le M$ for every partition $A$ of $\R^n$ into $k$ cells, with equality for some $A$, so
that $C(n,B)=M$, and $\abs{M-\Cst}\le2\Cst\varepsilon$. For the matrix with diagonal entries
$1-\varepsilon$ and all other entries $\varepsilon$, which has all entry errors at most
$\varepsilon$ and is positive semidefinite as the sum of $(1-2\varepsilon)I$ and $\varepsilon$ times
the all-ones matrix, $\abs{M-\Cst}=2\Cst\varepsilon$.
\item Some real number $\varepsilon'_1$ with $0<\varepsilon'_1\le1/14$ has the following property.
Let $k\ge3$ and $0\le\varepsilon\le\varepsilon'_1$, and let $B$ be the $k\times k$ matrix with
$B_{ii}=1+\varepsilon$ and $B_{ij}=-\varepsilon$ for $i\ne j$ in $\{0,1,2\}$ and $B_{ij}=\delta_{ij}$
for all other $i,j$. Then $B\succeq0$, $\abs{B_{ij}-\delta_{ij}}\le\varepsilon$ for all $i,j$,
$M=\Cst(1+2\varepsilon)$, and for every $n\ge2$, $F_B(A)\le\Cst(1+2\varepsilon)$ for every partition
$A$ of $\R^n$ into $k$ cells, with equality for some $A$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) For $\varepsilon_1=\varepsilon_0$ the first two assertions are \cref{thm:A}\,(1). Each $s_{ij}$,
$i\ne j$, lies in $[L,U]=[2-4\varepsilon,2+4\varepsilon]$, where $3U\le4L$. For
$(s_1,s_2,s_3)\in[L,U]^3$ put $x_m=S-2s_m$; then $\Dsc=x_1x_2+x_2x_3+x_3x_1$ and
$\tri{s_1}{s_2}{s_3}=\Dsc^2/(16\pi x_1x_2x_3)$. Here
$3x_1x_2x_3(x_1+x_2+x_3)\le\Dsc^2$, the difference being half the sum of the squares of
$x_1x_2-x_2x_3$ and its cyclic shifts, and $\Dsc^2\le9Ux_1x_2x_3$, since
$9Ux_1x_2x_3-\Dsc^2$ is a linear combination with nonnegative coefficients of products of the
nonnegative numbers $s_m-L$, $U-s_m$, $4L-3U$ and powers of $L$. With $x_1+x_2+x_3=S\ge3L$ this
gives $9L/(16\pi)\le\tri{s_1}{s_2}{s_3}\le9U/(16\pi)$, that is, every triple value lies in
$[\Cst-2\Cst\varepsilon,\Cst+2\Cst\varepsilon]$; for the displayed matrix every $s_{ij}$, $i\ne j$,
equals $L$ and every triple value equals $9L/(16\pi)$.

(ii) Let $\varepsilon'_1=\varepsilon_0$. The matrix $B$ is the sum of the diagonal matrix with
entries $1-\varepsilon$ on the labels $0,1,2$ and $1$ elsewhere and of $\varepsilon\sum vv^{\top}$
over the three vectors $v\in\R^k$ with $v_i=1$, $v_j=-1$ and all other entries $0$ for
$(i,j)=(0,1),(1,2),(0,2)$, so $B\succeq0$ for $0\le\varepsilon\le1$, and its entry errors are
$\varepsilon$ or $0$. Every $s_{ij}$, $i\ne j$, lies in $[2,2+4\varepsilon]$, and equals
$U=2+4\varepsilon$ for $i\ne j$ in $\{0,1,2\}$; as $3U\le8$, the bounds of (i) give every triple
value at most $9U/(16\pi)$, with equality for the triple $(0,1,2)$, so $M=9U/(16\pi)=\Cst(1+2\varepsilon)$,
and \cref{thm:A}\,(1) gives the rest.
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts or where its proof
contains steps without a number of their own, and the files that contain them. For
\cref{thm:A}, \cref{thm:B} and \cref{thm:C} they are declarations of batch \texttt{B0172} of
\cite{clarelab2026math} at commit \href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}
and of the Lake project \texttt{papers/P0059/lean} of \cite{li2026math}, which restates the three
results \texttt{R0433}, \texttt{R0432} and \texttt{R0434} of the batch and proves the clauses of
\cref{thm:A}\,(1), (2) and of \cref{thm:B} that are not among them; for \cref{prop:attain}, \cref{rem:radius},
\cref{lem:firstchaos}, \cref{cor:value} and \cref{cor:raw} they are declarations of that Lake
project together with the declarations of batch \texttt{B0172} from which they are proved. For
\cref{thm:uniform}, \cref{lem:comparison}, \cref{cor:modulus}, \cref{lem:prescribed},
\cref{lem:nullframe}, \cref{lem:lift} and \cref{lem:reassign} they are declarations of batch
\texttt{B0210} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revb/batches/B0210}{\texttt{\StrLeft{\revb}{8}}},
whose results \texttt{R0571}, \texttt{R0572} and \texttt{R0573} are those from which
\cref{thm:uniform}, \cref{lem:prescribed} and its corollary \cref{lem:nullframe}, and
\cref{lem:comparison} are proved, and of the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0059/lean-uniform}{\texttt{papers/P0059/lean-uniform}}
of \cite{li2026math}, which requires only batch \texttt{B0210}, restates these three results and
proves the statements derived from them; the rows of \cref{thm:A}, \cref{thm:C} and
\cref{prop:nearest} also list declarations of batch \texttt{B0210} and of this second project, for
\cref{thm:A}\,(3) and for steps of their proofs. For all other numbered statements they are declarations of batch
\texttt{B0172}. The table covers the numbered results; the declarations for the unnumbered
statements and for individual proof steps are named in comment lines of the \LaTeX{} source of
this paper in \cite{li2026math}.

A path such as \texttt{B0172/Statements/Main.lean} denotes the file
\path{batches/B0172/B0172/Statements/Main.lean} of \cite{clarelab2026math} at commit \texttt{\rev},
the commit of the tag \texttt{B0172}, and the names in it are relative to the namespace
\texttt{B0172}. The batch contains, in its directory \texttt{batches/B0172/B0070}, unchanged copies
of eleven files of batch \texttt{B0070} of \cite{clarelab2026math}, among them the definition of the
Ornstein--Uhlenbeck operator of \cref{sec:defs}; a path such as
\texttt{B0070/Statements/Main.lean} denotes the file \path{batches/B0172/B0070/Statements/Main.lean}
at the same commit, and the names in it are relative to the namespace \texttt{B0070}. The batch
also contains, in its directory \texttt{batches/B0172/vendor/OAI}, 44 of the 47 Lean files of the
directory \path{lean/OAI/Probability/GaussianPropeller} of \cite{OAILib} at revision
\texttt{25d68c071b4859f800ddbe07a3d51f37830104d2}, under the Apache License~2.0 with its licence,
notice, provenance record and change notices; in these copies the hypothesis
\path{MinimalOptimal} is replaced by \path{NondegenerateOptimal} in eight files, which asks for
optimality and nonzero inner products of distinct active moments, and eight lemmas are proved
with the non-strict endpoint included. The proof of \cref{lem:facts}\,(iii) in batch \texttt{B0172} uses these
files. A path such as \texttt{OAI/FourCells.lean} denotes the file
\path{batches/B0172/vendor/OAI/OAI/Probability/GaussianPropeller/FourCells.lean} at the same
commit. A path such as \texttt{P0059/Theorems.lean} denotes the file
\path{papers/P0059/lean/P0059/Theorems.lean} of \cite{li2026math}, and the names in it are relative
to the namespace \texttt{P0059}.

A path such as \texttt{B0210/Statements/Main.lean} denotes the file
\path{batches/B0210/B0210/Statements/Main.lean} of \cite{clarelab2026math} at commit
\texttt{\revb}, the commit of the tag \texttt{B0210}, and the names in it, those of the form
\texttt{Statements.}\dots{} included, are relative to the namespace \texttt{B0210}. By its notice,
batch \texttt{B0210} contains, in its directories \texttt{batches/B0210/B0172},
\texttt{batches/B0210/B0070} and \texttt{batches/B0210/vendor/OAI}, unchanged copies of those files
of batch \texttt{B0172}, of its copies of \texttt{B0070} and of its vendored \texttt{OAI} files
that \texttt{B0210} imports; a path such as \texttt{B0172/Main.lean} or
\texttt{B0070/Normal/Basic.lean} in a row that lists declarations of \texttt{B0210} therefore names
the same declarations in either copy that contains the file. The Lake project \texttt{papers/P0059/lean-uniform} uses the
copies shipped with \texttt{B0210}, and the two projects are never built together. A path such as
\texttt{P0059Uniform/Theorems.lean} denotes the file
\path{papers/P0059/lean-uniform/P0059Uniform/Theorems.lean} of \cite{li2026math}, and the names in
it are relative to the namespace \texttt{P0059Uniform}. A declaration marked private is private to
the file named with it.

\input{leanmap}

\end{document}